%% file: paper.tex
\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{ae1c4ba11e060dc5d4deb0eb6b4600759dd29d2afdd32d9eca416bc5f13354f4}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\nset}[1]{[#1]}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\wl}[1]{\lvert #1\rvert}
\newcommand{\inv}[1]{#1^{-1}}
\newcommand{\lin}[2]{#1[#2]}
\newcommand{\bas}[1]{[#1]}
\newcommand{\idx}[2]{[#1:#2]}
\newcommand{\lorb}[2]{#1\backslash #2}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Aut}{Aut}

\newcommand{\Fr}[1]{F_{#1}}
\newcommand{\wball}[2]{B(#1,#2)}
\DeclareMathOperator{\edgespan}{E}
\newcommand{\fox}{D}
\newcommand{\oc}[1]{\mathrm c(#1)}
\newcommand{\orep}[1]{\rho(#1)}

\newcommand{\cyc}[2]{Z_{#2}(#1)}
\newcommand{\bt}[2]{b_{#2}(#1)}
\newcommand{\gb}[3]{b_{#1}(#2;#3)}
\newcommand{\Hgr}[3]{H_{#1}(#2;#3)}
\DeclareMathOperator{\desc}{desc}
\newcommand{\descend}[2]{\desc_{#1}#2}
\newcommand{\act}[1]{#1_{\ast}}
\newcommand{\proj}[1]{\pi_{#1}}
\DeclareMathOperator{\aug}{\varepsilon}
\DeclareMathOperator{\piece}{piece}

\newcommand{\fc}[2]{d_{#1}^{#2}}
\DeclareMathOperator{\edgeat}{edge}
\DeclareMathOperator{\germ}{germ}
\DeclareMathOperator{\gv}{gvert}
\DeclareMathOperator{\vat}{vert}
\newcommand{\Par}{\parallel}
\newcommand{\pio}[2]{\pi_1(#1,#2)}
\newcommand{\fgd}[1]{\Pi(#1)}

\newcommand{\faces}[1]{\mathcal F(#1)}
\newcommand{\Ord}[2]{\Delta_{#2}(#1)}
\newcommand{\ChS}[2]{\mathcal C_{#2}(#1)}
\newcommand{\qb}[4]{\beta_{#4}(#1;#2;#3)}
\newcommand{\sdg}[1]{#1'}
\newcommand{\raag}[1]{A(#1)}
\newcommand{\ag}[1]{\langle #1\rangle}
\newcommand{\Asd}{A(L')}
\newcommand{\sdp}{\rtimes}
\DeclareMathOperator{\inl}{inl}
\DeclareMathOperator{\inr}{inr}
\newcommand{\LF}[1]{#1_{F}}
\newcommand{\qgr}[1]{Q_{#1}}
\newcommand{\qmap}[1]{\theta_{#1}}

\newcommand{\tree}[2]{T_{#1}(#2)}
\newcommand{\Rz}{R_0}
\newcommand{\Sal}{\mathcal Y}
\newcommand{\Cub}[1]{\mathcal Z_{#1}}
\newcommand{\Xq}[2]{X_{#1}(#2)}
\newcommand{\errC}[1]{C_{#1}}
\newcommand{\gen}{\mathrm{gen}}
\newcommand{\twist}[1]{T_{#1}}
\newcommand{\shift}[1]{S_{#1}}
\newcommand{\bdz}{\partial^{0}}
\DeclareMathOperator{\collapse}{col}
\DeclareMathOperator{\liftc}{lift}
\DeclareMathOperator{\chainbase}{base}
\DeclareMathOperator{\lrank}{rk}

\DeclareMathOperator{\nul}{\nu}
\newcommand{\nnul}{\bar\nu}
\newcommand{\Mind}[2]{#1_{#2}}
\newcommand{\GA}[2]{#1[#2]}

\DeclareMathOperator{\Map}{Map}

\title{Chain-dependent mod~$p$ homology growth of compact special groups}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Chain-dependent mod~$p$ homology growth}

\hypersetup{
  pdftitle={Chain-dependent mod p homology growth of compact special groups},
  pdfauthor={Yifeng Li},
  pdfsubject={For every prime p we construct a compact connected special cube complex of dimension five whose fundamental group G has two residual chains of normal subgroups of p-power index, one termwise contained in the other, along which the normalised mod p Betti numbers have different limits in degrees three and four. In degree four one limit is positive and the other is zero. Fisher, Hughes and Leary conjectured that such limits do not depend on the chain, and Kirstein, Kremer and Lueck asked whether they are independent of the chain. The construction applies to a simplicial complex L with an action of a free group F that is free on the vertices, has finitely many vertex orbits and leaves every vertex in finitely many faces. For every normal subgroup Gamma of finite index of F the semidirect product G of the right-angled Artin group of the subdivision graph of L with Gamma is the fundamental group of a compact connected nonpositively curved cube complex, which is special if Gamma avoids a certain finite set of nontrivial elements of F. Along every residual chain (G\_j) of G, over every field k and in every degree q >= 3, b\_q(G\_j;k)/[G:G\_j] minus the normalised quotient Betti number of L modulo the intersection of G\_j with Gamma in degree q-1 tends to 0. Residual chains of F contained in Gamma lift to residual chains of G with prescribed intersections with Gamma, and with p-power indices if theirs are. We apply this construction to the matrix counterexample of Claude. The results are formalised in Lean 4},
  pdfkeywords={homology growth, residual chains, positive characteristic, special cube complexes, right-angled Artin groups, Lück approximation, formal verification}
}

\DeclareFieldFormat{doi}{\mkbibacro{DOI}\addcolon\space\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
For every prime $p$ we construct a compact connected special cube complex of dimension five whose
fundamental group $G$ has two residual chains of normal subgroups of $p$-power index, one termwise
contained in the other, along which the normalised mod~$p$ Betti numbers have different limits in
degrees three and four. In degree four one limit is positive and the other is zero. Fisher, Hughes
and Leary conjectured that such limits do not depend on the chain, and Kirstein, Kremer and L\"uck
asked whether they are independent of the chain.

The construction applies to a simplicial complex $L$ with an action of a free group $F_r$ that is free
on the vertices, has finitely many vertex orbits and leaves every vertex in finitely many faces. For
every normal subgroup $\Gamma$ of finite index of $F_r$ the semidirect product $G=A(L')\rtimes\Gamma$
of the right-angled Artin group of the subdivision graph $L'$ of $L$ with $\Gamma$ is the fundamental
group of a compact connected nonpositively curved cube complex, which is special if $\Gamma$ avoids a
certain finite set of nontrivial elements of $F_r$. Along every residual chain $(G_j)$ of $G$, over
every field $k$ and in every degree $q\ge3$,
\[
\frac{b_q(G_j;k)}{[G:G_j]}-\frac{\beta_{q-1}(L;G_j\cap\Gamma;k)}{[\Gamma:G_j\cap\Gamma]}\longrightarrow0,
\]
where $\beta_{q-1}(L;G_j\cap\Gamma;k)$ is the quotient Betti number of $L$ modulo $G_j\cap\Gamma$.
Residual chains of $F_r$ contained in $\Gamma$ lift to residual chains of $G$ with prescribed
intersections with $\Gamma$, and with $p$-power indices if theirs are. We apply this construction to
the matrix counterexample of Claude. The results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\input{sections/intro}

\section{Conventions and definitions}\label{sec:defs}

\input{sections/defs}

\section{Linear algebra of graded complexes}\label{sec:complexes}

\input{sections/complexes}

\section{Permutation modules, descent and acyclic carriers}\label{sec:carriers}

\input{sections/carriers}

\section{Right-angled Artin groups}\label{sec:raag}

\input{sections/raag}

\section{Free groups}\label{sec:free}

\input{sections/freegroups}

\section{Precubical sets}\label{sec:precubical}

\input{sections/precubical}

\section{The free group acting on the faces}\label{sec:faces}

\input{sections/faces}

\section{The cube complex \texorpdfstring{$\Cub R$}{Z\_R} and its quotients}\label{sec:cubes}

\input{sections/cubes}

\section{Lifting residual chains}\label{sec:lifting}

\input{sections/lifting}

\section{The Salvetti cover and the collapse of \texorpdfstring{$\Cub R$}{Z\_R}}\label{sec:salvetti}

\input{sections/salvetti}

\section{The growth formula and the proof of \texorpdfstring{\cref{thm:special}}{Theorem 1.2}}\label{sec:growth}

\input{sections/growth}

\section{Realising a matrix by a periodic complex}\label{sec:realisation}

\input{sections/realisation}

\section{Proof of \texorpdfstring{\cref{thm:chain}}{Theorem 1.1}}\label{sec:chain}

\input{sections/chain}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Let $G$ be the group of \cref{thm:chain} and $q\in\{3,4\}$. Does
  $\gb q{G_j}{\Fp}/\idx G{G_j}$ converge along every residual chain $(G_j)$ of $G$, not necessarily of
  $p$-power index? For a compact connected CW-complex and a residual $p$-chain of its fundamental
  group, Bergeron, Linnell, L\"uck and Sauer \cite[Theorem~1.6]{BLLS2014} show that the normalised
  mod~$p$ Betti numbers of the corresponding covers decrease monotonically and converge.
\item Are there a prime $p$, a compact special cube complex $X$ with fundamental group $G$ and two
  residual chains $(G_j)$ and $(G'_j)$ of $G$ of $p$-power index such that the sequences
  $\gb1{G_j}{\Fp}/\idx G{G_j}$ and $\gb1{G'_j}{\Fp}/\idx G{G'_j}$ converge to different limits?
  The note of Claude asks whether the growth of the first $\Fp$-Betti number of a finitely presented
  group can depend on the chain \cite[Open Problem~6.4, p.~9]{Claude2026}. Ershov and L\"uck
  \cite[Question~1.14]{ErshovLueck2014} ask for which finitely generated residually finite groups and
  fields the normalised first Betti numbers converge along every normal chain of finite index with
  trivial intersection to a limit independent of the chain, and \cite[Question~1.15]{ErshovLueck2014}
  the same in every degree for free CW-complexes of finite type with an action of the group. Kionke
  \cite[Question~2.1]{Kionke2017} asks whether the normalised mod~$p$ Betti numbers converge along a
  finite index normal tower and whether the limit depends on the tower.
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:special,thm:chain} they are declarations of batch \texttt{B0096} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}} and of the Lake project
\texttt{papers/P0037/lean} of \cite{li2026math}. For the corollaries and the remark
of \cref{sec:intro} and for \cref{prop:perturbation,lem:normalisation,thm:growth} they are declarations of that Lake project and, where the row names them, of
batch \texttt{B0096}. For \cref{def:nullity,def:lueck-chains,def:counterexample,thm:lueck,lem:lueck-monotone}
they are declarations of the library \texttt{Lueck} that batch \texttt{B0096} contains in its
directory \texttt{batches/B0096/vendor/Lueck}, and, where the row names them, of batch
\texttt{B0096}. In the rows of \cref{def:simplicial-complex,def:betti} they are also declarations of
Mathlib. For all other numbered statements they are declarations of batch \texttt{B0096}.

A path such as \texttt{B0096/Statements/Main.lean} denotes the file
\path{batches/B0096/B0096/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0096}, and the names in it are relative to the namespace \texttt{B0096}. A path such as
\texttt{Lueck/Theorem.lean} denotes the file \path{batches/B0096/vendor/Lueck/Lueck/Theorem.lean} of
\cite{clarelab2026math} at the same commit, and the names in it are relative to the namespace
\texttt{Lueck}; this library and the library \texttt{Shared} that it requires, in
\path{batches/B0096/vendor/Shared}, are the eighteen and twenty-six files in the import closure of the
batch of the libraries \texttt{Lueck} and \texttt{Shared} of the repository
\texttt{anthropics/crypto-notes} at commit \texttt{a9d52cd5}, converted to Lean modules with no
statement changed; proofs are adjusted in two files of \texttt{Lueck} and six of \texttt{Shared}, and
in \path{Shared/Algebra/Groups/Index.lean} one theorem is renamed and two are removed whose names
Mathlib declares, as the provenance files of the two directories list. A path such as \path{Mathlib/RepresentationTheory/Homological/GroupHomology/Basic.lean}
denotes that file of Mathlib at the commit \texttt{fc4f59e5} recorded in
\path{batches/B0096/lake-manifest.json}. A path such as \texttt{P0037/Theorems.lean} denotes the
file \path{papers/P0037/lean/P0037/Theorems.lean} of \cite{li2026math}, and the names in it are
relative to the namespace \texttt{P0037}.

\input{leanmap}

\end{document}

%% file: sections/intro.tex

Let $G$ be a group, $k$ a field and $(G_j)_{j\in\N}$ a residual chain of $G$, that is, a decreasing
sequence of normal subgroups of finite index with trivial intersection (\cref{def:residual-chain}).
The homology growth of $G$ along the chain in degree $q$ is the behaviour of the normalised Betti
numbers $\gb q{G_j}k/\idx G{G_j}$, where $\gb qHk$ is the dimension of the group homology
$\Hgr qHk$ with trivial coefficients (\cref{def:betti}), the dimension of an infinite-dimensional
space being $0$ by the convention of \cref{sec:conventions}. This paper concerns the question
whether, for $k=\Fp$, the limit of these numbers can depend on the chain when $G$ is the fundamental
group of a compact special cube complex, a notion introduced by Haglund and Wise
\cite{HaglundWise2008}; our results are stated for the combinatorial definitions of
\cref{sec:defs-precubical}. Page numbers in citations are the printed page numbers of the version
identified in the bibliography by its arXiv version or by its commit.

\subsection{Main results}\label{sec:intro-results}

Precubical sets and the combinatorial notions of nonpositive curvature, specialness, compactness,
dimension, fundamental group and connectedness used below are those of
\cref{def:precubical,def:npc,def:special,def:compact,def:fundamental-group}. Conditions (N1) to (N3)
of \cref{def:npc} are conditions on the germs of edges at the corners of cubes, and conditions (S1)
to (S3) of \cref{def:special} are conditions on the parallelism classes of edges and on the edges at
a vertex. The first main result is chain dependence of mod~$p$ homology growth for the fundamental
group of a compact special cube complex.

\begin{theorem}\label{thm:chain}
For every prime $p$ there are a precubical set $X$ and a vertex $v\in X_0$ such that $X$ is special,
compact, connected and of dimension $5$, a group $G$ with $G\cong\pio Xv$, and residual chains $(c_j)$
and $(c'_j)$ of $G$ such that $c'_j\le c_j$ and $\idx G{c_j}$ and $\idx G{c'_j}$ are powers of $p$ for
every $j\in\N$, and
\begin{enumerate}[label=(\arabic*)]
\item there is a real number $L>0$ with $\gb4{c_j}\Fp/\idx G{c_j}\to L$, and
  $\gb4{c'_j}\Fp/\idx G{c'_j}\to0$;
\item there are real numbers $L\ne L'$ with $\gb3{c_j}\Fp/\idx G{c_j}\to L$ and
  $\gb3{c'_j}\Fp/\idx G{c'_j}\to L'$.
\end{enumerate}
\end{theorem}

\Cref{thm:chain} is proved in \cref{sec:chain} from the second main result, which transfers homology
growth from a simplicial complex with an action of a free group to a semidirect product of a
right-angled Artin group with that free group. Let $r\in\N$ and let $\Fr r$ be the free group on
$x_0,\dots,x_{r-1}$. For an action of $\Fr r$ on a set $V$ and an $\Fr r$-invariant simplicial
complex $L$ on $V$ (\cref{def:simplicial-complex}), $\sdg L$ is the subdivision graph of $L$, the
comparability graph of its faces, $\Asd$ its right-angled Artin group, on which $\Fr r$ acts through
its action on the faces (\cref{def:subdivision-graph}), and for a subgroup $\Gamma'\le\Fr r$ the group
$\Asd\sdp\Gamma'$ is the semidirect product of \cref{def:semidirect}, with
$\inr\colon\Gamma'\to\Asd\sdp\Gamma'$, $\inr(\gamma)=(1,\gamma)$. For a subgroup $c$ of
$\Asd\sdp\Gamma'$, $\LF c$ is the subgroup $\inv\inr(c)$ of $\Gamma'$ regarded as a subgroup of
$\Fr r$, and $\qb L\Lambda kn$ is the quotient Betti number of $L$ in degree $n$ modulo a subgroup
$\Lambda\le\Fr r$, the Betti number of the complex of ordered simplices of $L$ modulo $\Lambda$
(\cref{def:quotient-betti}).

\begin{theorem}\label{thm:special}
Let $r\in\N$, let $\Fr r$ act on a set $V$ and let $L$ be an $\Fr r$-invariant simplicial complex on
$V$ that satisfies \textup{(H1)}, \textup{(H2)} and \textup{(H3)} of \cref{def:simplicial-complex}.
There is a finite set $S\subseteq\Fr r$ with $1\notin S$ such that for every normal subgroup $\Gamma'$
of finite index in $\Fr r$, with $G=\Asd\sdp\Gamma'$, the following hold.
\begin{enumerate}[label=(\arabic*)]
\item There are a precubical set $X$ and a vertex $v\in X_0$ such that $X$ is nonpositively curved,
  compact and connected, $G\cong\pio Xv$, $X$ is special if $S\cap\Gamma'=\emptyset$, and, if $r>0$,
  $X$ has dimension $d+2$ for every $d\in\N$ such that $d+1$ is the largest cardinality of a face of
  $L$.
\item For every residual chain $(\Lambda_j)$ of $\Fr r$ with $\Lambda_j\le\Gamma'$ for every $j$ there
  is a residual chain $(c_j)$ of $G$ such that $\inv\inr(c_j)=\Lambda_j$, as subgroups of $\Gamma'$,
  for every $j$.
\item For every prime $p$ and every residual chain $(\Lambda_j)$ of $\Fr r$ such that
  $\Lambda_j\le\Gamma'$ and $\idx{\Fr r}{\Lambda_j}$ is a power of $p$ for every $j$, there is a
  residual chain $(c_j)$ of $G$ such that $\inv\inr(c_j)=\Lambda_j$, as subgroups of $\Gamma'$, and
  $\idx G{c_j}$ is a power of $p$ for every $j$.
\item For every residual chain $(c_j)$ of $G$, every field $k$ and every integer $q\ge3$,
  \[
  \frac{\gb q{c_j}k}{\idx G{c_j}}-\frac{\qb L{\LF{(c_j)}}k{q-1}}{\idx{\Gamma'}{\inv\inr(c_j)}}
  \longrightarrow0\qquad(j\to\infty).
  \]
\end{enumerate}
\end{theorem}

\Cref{thm:special} is proved in \cref{sec:growth}, with $X$ the quotient $\Xq R{\Gamma'}$ of the cube
complex $\Cub R$ of \cref{def:cube-complex}. If $r=0$, or
if the cardinalities of the faces of $L$ have no largest element, the dimension clause of~(1) is empty.

Under the hypotheses of \cref{thm:special} on $L$, for every subgroup $\Gamma'$ of finite index in
$\Fr r$, normal or not, every subgroup $\Lambda$ of finite index in $\Asd\sdp\Gamma'$, every field $k$
and every $q\in\N$, the space $\Hgr q\Lambda k$ is finite-dimensional. This is proved in
\cref{sec:growth-proof}.

The group $\Asd\sdp\Gamma'$ is the graph-wreath product of $\Z$ by the action of $\Gamma'$ on $\sdg L$
in the sense of Kropholler and Martino \cite[Definition~2.1]{KrophollerMartino2016}, whose Theorem~A
\cite[Theorem~A, p.~5]{KrophollerMartino2016} gives sufficient conditions for graph-wreath products to
be of type $\mathrm F_n$. Okun and Schreve \cite[Theorem~5.1]{OkunSchreve2024} compute the mod~$p$ homology
growth of a residually finite group acting on a contractible complex with a strict fundamental domain
$(Q,\partial Q)$ and $\Fp$-$L^2$-acyclic nontrivial stabilisers as the relative Betti numbers
$b_i(Q,\partial Q;\Fp)$.

\begin{remark}\label{cor:raag-growth}
Let $V$ be a finite set, $L$ a simplicial complex on $V$, $k$ a field, $q\ge3$ an integer and $(c_j)$
a residual chain of $\Asd$. Then
\[
\frac{\gb q{c_j}k}{\idx{\Asd}{c_j}}\longrightarrow\qb L{\{1\}}k{q-1}\qquad(j\to\infty),
\]
where $\qb L{\{1\}}k{q-1}$ is the quotient Betti number of \cref{def:quotient-betti} for the trivial
group acting on $V$. Indeed, for $r=0$ the trivial action of $\Fr0$ on the finite set $V$ satisfies
\textup{(H1)} to \textup{(H3)}, for $\Gamma'=\Fr0$ the group $\Asd\sdp\Gamma'$ is isomorphic to
$\Asd$, the subgroups $\LF{(c_j)}$ are trivial, and the convergence is clause~(4) of
\cref{thm:special}, proved as \cref{thm:growth}(ii).
\end{remark}

\Cref{thm:chain} is obtained by applying \cref{thm:special} to an $\Fr r$-invariant simplicial
complex $L$ of dimension~$3$ built from the matrix $M$ of \cite[Theorem~1.2]{Claude2026}
(\cref{thm:lueck,thm:matrix}): for every normal subgroup $N$ of finite index in $\Fr r$, the third
quotient Betti number $\qb LN\Fp3$ is the nullity $\nul(M,N)$ of the matrix (\cref{def:nullity}), and
the second is that nullity plus $\chi\idx{\Fr r}N$, for an integer $\chi$ independent of $N$. The four
limits of \cref{thm:chain} are then determined by the limits of the normalised nullities of $M$, and
the proof gives the following form of \cref{thm:chain}.

\begin{corollary}\label{cor:quantitative}
Let $p$ be a prime. There are a precubical set $X$ and a vertex $v\in X_0$ such that $X$ is special,
compact, connected and of dimension $5$, and a group $G$ with $G\cong\pio Xv$, such that \textup{(i)},
\textup{(ii)} and \textup{(iii)} hold.
\begin{enumerate}[label=(\roman*)]
\item There are residual chains $(c_j)$ and $(c'_j)$ of $G$ such that $c'_j\le c_j$ and $\idx G{c_j}$
  and $\idx G{c'_j}$ are powers of $p$ for every $j\in\N$, and $K\in\N$, $L_0\in\R$ and $\chi\in\Z$
  with $K\ge1$, $L_0\ge6$ and $\chi\ge0$, such that
  \[
  \frac{\gb4{c_j}\Fp}{\idx G{c_j}}\to KL_0,\quad\frac{\gb4{c'_j}\Fp}{\idx G{c'_j}}\to0,\quad
  \frac{\gb3{c_j}\Fp}{\idx G{c_j}}\to K(L_0+\chi),\quad\frac{\gb3{c'_j}\Fp}{\idx G{c'_j}}\to K\chi .
  \]
  Moreover $KL_0\ge1$, $KL_0\ge6K$ and $K(L_0+\chi)-K\chi=KL_0-0$, that is, the difference of the
  two limits in degree~$3$ equals that of the two limits in degree~$4$.
\item For every real $\varepsilon>0$ there are a residual chain $(c_j)$ of $G$ with $\idx G{c_j}$ a
  power of $p$ for every $j$ and a real number $L$ with $0<L<\varepsilon$ and
  $\gb4{c_j}\Fp/\idx G{c_j}\to L$.
\item There are a residual chain $(c_j)$ of $G$ with $\idx G{c_j}$ a power of $p$ for every $j$ and a
  real number $L>0$ that is not an integer with $\gb4{c_j}\Fp/\idx G{c_j}\to L$.
\end{enumerate}
\end{corollary}

For every prime $p$ and every real number $C$ there are a precubical set $X$ and a vertex $v\in X_0$
such that $X$ is special, compact, connected and of dimension $5$, a group $G$ with $G\cong\pio Xv$,
residual chains $(c_j)$ and $(c'_j)$ of $G$ such that $c'_j\le c_j$ and $\idx G{c_j}$ and
$\idx G{c'_j}$ are powers of $p$ for every $j\in\N$, and $K\in\N$, $L_0\in\R$ and $\chi\in\Z$ with
$K\ge1$, $L_0\ge1$ and $\chi\ge0$, such that the four limits of \cref{cor:quantitative}(i) hold and
$KL_0\ge C$.

The construction applies to every matrix. In the following corollary no convergence of normalised
nullities is assumed; $\nnul(M,N)$ is the normalised nullity of \cref{def:nullity}.

\begin{corollary}\label{cor:transfer}
Let $p$ be a prime, $r,a,b\in\N$ with $b\ge1$, and $M$ an $a\times b$ matrix with entries in
$\GA\Fp{\Fr r}$. There are an action of $\Fr r$ on a set $V$, an $\Fr r$-invariant simplicial complex
$L$ on $V$, an integer $\chi$ and a finite set $S\subseteq\Fr r$ with $1\notin S$ such that for every
normal subgroup $\Gamma'$ of finite index in $\Fr r$ with $S\cap\Gamma'=\emptyset$, with
$G=\Asd\sdp\Gamma'$:
\begin{enumerate}[label=(\arabic*)]
\item there are a precubical set $X$ and a vertex $v\in X_0$ such that $X$ is special, compact and
  connected, $X$ has dimension $5$ if $r>0$, and $G\cong\pio Xv$;
\item for every residual chain $(\Xi_j)$ of $\Fr r$ such that $\Xi_j\le\Gamma'$ and
  $\idx{\Fr r}{\Xi_j}$ is a power of $p$ for every $j$, there is a residual chain $(Y_j)$ of $G$ such
  that $\inv\inr(Y_j)=\Xi_j$, as subgroups of $\Gamma'$, and $\idx G{Y_j}$ is a power of $p$ for every
  $j$, and
  \[
  \frac{\gb4{Y_j}\Fp}{\idx G{Y_j}}-\idx{\Fr r}{\Gamma'}\,\nnul(M,\Xi_j)\to0,\qquad
  \frac{\gb3{Y_j}\Fp}{\idx G{Y_j}}-\idx{\Fr r}{\Gamma'}\,\bigl(\nnul(M,\Xi_j)+\chi\bigr)\to0 .
  \]
\end{enumerate}
\end{corollary}

\Cref{cor:transfer} also holds with the two conditions on powers of $p$ removed from~(2): for every
residual chain $(\Xi_j)$ of $\Fr r$ with $\Xi_j\le\Gamma'$ for every $j$ there is a residual chain
$(Y_j)$ of $G$ with $\inv\inr(Y_j)=\Xi_j$, as subgroups of $\Gamma'$, for every $j$, along which the
two differences of~(2) tend to $0$.

\Cref{cor:quantitative,cor:transfer} and the two statements after them are proved in
\cref{sec:chain}.

\subsection{Relation to earlier work}\label{sec:intro-earlier}

Avramidi, Okun and Schreve call the $\limsup$ of the normalised Betti numbers with coefficients in
$\Fp$ along a residual chain the $\Fp$-$L^2$-Betti number and note that for $\Fp$ it is not known
whether the $\limsup$ depends on the choice of the chain \cite[p.~1]{AvramidiOkunSchreve2021}. For the
right-angled Artin group $A_L$ of a finite flag complex $L$ they prove that over every field $F$ the
$\limsup$ in degree $i$ along every chain is the reduced Betti number $\bar b_{i-1}(L;F)$, so that it
is a limit and does not depend on the chain \cite[Theorem~1, p.~2]{AvramidiOkunSchreve2021}, and that
for a subgroup $H$ of finite index in a right-angled Artin group $\Gamma$ the $\limsup$ for $H$ is
$\idx\Gamma H$ times that for $\Gamma$ \cite[Corollary~10, p.~7]{AvramidiOkunSchreve2021}. In their
later work they show, for residually torsion-free nilpotent groups $G$ and free cocompact
$G$-complexes $Y$, that the Betti numbers of $Y$ with coefficients in the Hughes-free division ring
$D_{FG}$ equal the infimum of $b_*(Y/H;F)/\idx GH$ over all subgroups $H$ of finite index
\cite[Theorem~3.6, p.~20]{AvramidiOkunSchreve2024}, and, when the components of $Y$ are simply
connected, the infimum of the normalised Betti numbers of all finite covers of $Y/G$
\cite[Corollary~3.7, p.~20]{AvramidiOkunSchreve2024}. They stated that with $\Fp$ coefficients it was
in general unknown whether the normalised homology growth along a chain has a limit or depends on the
chain, and that this identification of the infimum had no analogue for residual chains of normal
subgroups of finite index \cite[p.~4]{AvramidiOkunSchreve2024}.

Three formulations of the question are particularly relevant. Fisher, Hughes and Leary conjecture
that for a skew field $F$, a torsion-free residually finite group $G$ of type $\mathrm{FP}_{n+1}(F)$
for which $D_{FG}$ exists, and every residual chain $(G_i)$, the $\limsup$ of
$b_m(G_i;F)/\idx G{G_i}$ is the $D_{FG}$-Betti number of $G$ for every $m\le n$, in particular a
limit independent of the chain \cite[Conjecture~A, p.~2]{FisherHughesLeary2024}; on the same page
they report that $D_{FG}$ exists for residually finite rationally soluble groups, in particular for
compact special groups \cite[p.~2]{FisherHughesLeary2024}. Kirstein, Kremer and Lück ask whether,
for a finite complex $X$ whose universal covering is contractible, a chain $(G_i)$ of normal subgroups
of finite index of $G=\pi_1(X)$ with trivial intersection, every field $F$ and every $n\ge0$, the
numbers $b_n(X[i];F)/\idx G{G_i}$ of the covers $X[i]$ belonging to the chain converge, and whether
the limit is independent of the chain \cite[Question~6.5, p.~19]{KirsteinKremerLueck2025}. For a
$G$-covering $\overline X$ of a finite complex $X$ with $G$ residually (locally indicable amenable)
they record that the $F$-analogue of the $L^2$-Betti number is the infimum of
$b_n(\overline X/H;F)/\idx GH$ over the subgroups $H$ of finite index of $G$, and they state that it
is not clear whether the analogue of Kazhdan's inequality, a bound of the $\limsup$ along every chain
by this number, holds in this setting \cite[p.~20]{KirsteinKremerLueck2025}. Avramidi and Lück prove
that for a free $G$-CW-complex $X$ of finite type over an amenable, locally indicable, residually
finite group $G$, every descending chain $(L_i)$ of normal subgroups of finite index with trivial
intersection and every field $F$, the numbers $b_n(X/L_i;F)/\idx G{L_i}$ converge to
$b_n^{(2)}(X;D_{FG})$ \cite[Theorem~4.18(iv), pp.~31--32]{AvramidiLueck2026}. They state that they do
not know whether this extends to residually finite RALI-groups \cite[p.~34]{AvramidiLueck2026}, a
RALI-group in their terminology being a group with a descending chain of normal subgroups with
trivial intersection whose quotients are amenable and locally indicable
\cite[Definition~4.6]{AvramidiLueck2026}, and they list the inclusions of special groups in subgroups
of right-angled Artin groups, in residually torsion-free nilpotent groups and in RALI-groups
\cite[Remark~3.33, p.~18]{AvramidiLueck2026}.

The analogous question for matrices over group algebras has a negative answer in positive
characteristic. The note of Claude \cite[Theorem~1.2, p.~1]{Claude2026} proves that over every field
of characteristic $p>0$ there are a finitely generated free group and a matrix over its group algebra
whose normalised nullities converge to a limit at least $1$ along one residual chain and to $0$
along another, and for every $\varepsilon>0$ to a limit strictly between $0$ and $\varepsilon$ along
a third, all indices in these chains being powers of $p$. The two chains in the proof of
\cite[Theorem~1.2]{Claude2026} are nested: the first is a residual chain $(N_m)$ of $p$-power index,
and the second is formed by the intersections $N_m\cap K_m$ with the terms $K_m$ of a descending
sequence of normal subgroups of $p$-power index. From the theorem the note obtains, for every prime $p$, a finite
$3$-dimensional complex with free fundamental group whose third and whose second $\Fp$-Betti numbers
of covers, divided by the number of sheets, have different limits along two residual chains
\cite[Corollary~6.1, p.~8]{Claude2026}. It states that this complex is not aspherical and so does not
answer the question of Kirstein, Kremer and Lück or Conjecture~A of Fisher, Hughes and Leary, and it
asks whether the growth of the first $\Fp$-Betti number of a finitely presented group can depend on
the chain \cite[Open Problem~6.4, p.~9]{Claude2026}.

This note is the direct predecessor of \cref{thm:chain}: its Theorem~1.2 is the input of the proof
(\cref{thm:lueck}), and its Corollary~6.1 has the chain dependence in degrees $3$ and $2$ of the
covers of a finite complex with free fundamental group. In \cref{thm:chain} the chains are nested
residual chains of $p$-power index, and the Betti numbers are those of the group homology, in degrees
$4$ and $3$, of the subgroups of finite index of the fundamental group of a compact special cube
complex of dimension $5$; the passage from the nullities of the matrix to this group homology is
\cref{thm:special}, applied to the periodic complex of \cref{thm:matrix}. Thus, for the fundamental
group of a compact special cube complex, the limit of the normalised mod~$p$ Betti numbers along a
residual chain of $p$-power index can depend on the chain. Convergence along arbitrary residual
chains is a separate question, question~(1) of \cref{sec:open}; chain dependence in degree $1$ is
question~(2) there.

The direct predecessors of \cref{thm:special} are Theorem~1 and Corollary~10 of
\cite{AvramidiOkunSchreve2021} recalled above, for right-angled Artin groups of finite flag complexes
and their subgroups of finite index. Clause~(4) of \cref{thm:special} expresses the homology growth of
$\Asd\sdp\Gamma'$ in degrees $q\ge3$, along every residual chain and over every field, through the
quotient Betti numbers of $L$ in degree $q-1$ modulo the subgroups $\LF{(c_j)}$ of $\Fr r$. For $r=0$
these subgroups are trivial, and \cref{cor:raag-growth} gives for the right-angled Artin groups $\Asd$
of finite simplicial complexes $L$, in degrees $q\ge3$, a limit that does not depend on the chain. For
$r>0$ the second term of clause~(4) depends on the chain through the subgroups $\LF{(c_j)}$, and by
\cref{cor:transfer} the growth in degrees $4$ and $3$ along lifted chains of $p$-power index follows
the normalised nullities of an arbitrary matrix over $\GA\Fp{\Fr r}$. \Cref{thm:special} gives a
transfer formula for these graph-wreath products (clause~(4)), compact nonpositively curved cubical
models that are special when $\Gamma'$ avoids $S$ (clause~(1)), and lifts of residual chains of
$\Fr r$ inside $\Gamma'$ that keep their intersections with $\Gamma'$ and their $p$-power indices
(clauses~(2) and~(3), \cref{prop:lifting}). The companion paper \cite{Li2026Kazhdan} rests on the same
input and places the matrix of \cite[Theorem~1.2]{Claude2026} in groups with property (T).

\subsection{Outline of the proof}\label{sec:intro-outline}

The proof of \cref{thm:special} compares the group homology of the subgroups of finite index of
$G=\Asd\sdp\Gamma'$ with the quotient Betti numbers of $L$ through two complexes on which $G$ acts.
The first is the cube complex $\Cub R$ of \cref{def:cube-complex}. Its vertices are the pairs
$(a,t)\in\Asd\times\Fr r$; a vertical edge labelled by a letter $x_i$ issues from every vertex, and a
horizontal edge labelled by a face $s$ of $L$ issues from $(a,t)$ only if $t$ lies in the tree set
$\tree Rs$, a subset of $\Fr r$ of diameter at most $2R+\Rz$ in the word metric
(\cref{lem:tree-diameter}). The quotient $\Xq R{\Gamma'}$ is compact of the stated dimension
(\cref{prop:finiteness,cor:quotient}), nonpositively curved (\cref{prop:npc}), connected with
fundamental group $G$ (\cref{prop:pi1}), and special when $\Gamma'$ avoids $S$ (\cref{prop:special}),
by the labelling criterion of \cref{lem:labelling}; this is clause~(1). Clauses~(2) and~(3) are
\cref{prop:lifting}: a residual chain of $\Fr r$ inside $\Gamma'$ is lifted through semidirect
products of finite quotients of right-angled Artin groups of finite quotient graphs, in which
\cref{thm:residually-p} provides subgroups of $p$-power index.

The second complex is the Salvetti cover $\Sal$ of $\Asd$
(\cref{def:salvetti}), which is acyclic (\cref{prop:salvetti-acyclic}). The collapse of $\Cub R$ onto
its horizontal cubes is a surjective chain map onto the chains of $\Sal$ with exact kernel, so that
$\Cub R$ is acyclic and computes the group homology of the subgroups of $G$, and for a normal subgroup
$\Lambda$ of finite index the descended collapse preserves the Betti numbers in degrees at least $3$
(\cref{prop:cube-acyclic,prop:subgroup-homology}). The twisting map $\twist n$, a product of the maps
$\shift j-1$, intertwines the boundary of $\Sal$ with the one-sided boundary $\bdz$
(\cref{prop:twisting}). For a normal subgroup $\Lambda$ of finite index in $G$, the positive-degree
part of the one-sided complex modulo $\Lambda$, with the degree shift of
\cref{prop:orbit-decomposition}, decomposes into copies of the complex of chains of faces of $L$
(\cref{def:chain-set}) modulo $\LF\Lambda$ (\cref{prop:orbit-decomposition,lem:normalisation}), and
this complex computes the quotient Betti numbers of $L$ (\cref{prop:ordered-subdivision}). Over every
field the kernel of the descended twist is small when $\Lambda$ contains no short powers of the
generators of $\Asd$ (\cref{prop:twist-kernel}); with the bound of \cref{prop:perturbation} on the
change of a Betti number under a chain map with kernels of small dimension, this gives the growth
formula of \cref{thm:growth}(i), whose constant does not depend on $\Lambda$, and clause~(4).

For \cref{thm:chain}, \cref{thm:matrix} realises a matrix $M$ over $\GA\Fp{\Fr r}$ by a periodic
simplicial complex $L$ of dimension $3$ with the quotient Betti numbers described before
\cref{cor:quantitative}. \Cref{thm:special} turns limits of normalised nullities of $M$ along residual
chains of $\Fr r$ into limits of normalised Betti numbers along their lifts, and the matrix of
\cref{thm:lueck} with the monotonicity of \cref{lem:lueck-monotone} gives the nested chains of
\cref{thm:chain,cor:quantitative}. The main statements depend on each other as follows, an arrow
pointing from a statement to one whose proof uses it.
\[
\begin{array}{ccc}
\text{\cref{prop:npc,prop:pi1,prop:special}} & \text{\cref{prop:lifting}} & \text{\cref{thm:growth}}\\[2pt]
\searrow & \downarrow & \swarrow\\[2pt]
 & \text{\cref{thm:special}} & \\[2pt]
\swarrow & \downarrow & \searrow\\[2pt]
\text{\cref{cor:transfer}} & \text{\cref{thm:chain,cor:quantitative}} & \text{\cref{cor:raag-growth}}\\[2pt]
\uparrow\quad\nearrow & \uparrow & \\[2pt]
\text{\cref{thm:matrix}} & \text{\cref{thm:lueck,lem:lueck-monotone}} &
\end{array}
\]
The sections follow this order: \cref{sec:defs,sec:complexes,sec:carriers} contain the definitions and
the linear algebra, \cref{sec:raag,sec:free,sec:precubical,sec:faces,sec:cubes} the cube complex and
clause~(1), \cref{sec:lifting} the lifting of chains, \cref{sec:salvetti,sec:growth} the Salvetti
cover, the collapse and the growth formula, \cref{sec:realisation,sec:chain} the realisation of a
matrix and the proofs of \cref{thm:chain,cor:quantitative,cor:transfer}, and \cref{sec:open} the open
questions.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0096}{\texttt{B0096}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:chain} is the result
\texttt{R0224}, with statement \texttt{Statements.ChainDependence}, and \cref{thm:special} is the
theorem \texttt{specialRealisation}, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0037/lean}{\texttt{papers/P0037/lean}} of
\cite{li2026math}, which imports the batch, restates these theorems from it, and proves the
corollaries, the remark and the paragraphs after the statements of this section, the paragraph after
\cref{thm:residually-p}, the index formula in the proof of \cref{prop:lifting},
\cref{prop:perturbation}, \cref{lem:normalisation}(i) and \cref{thm:growth}(i). The batch ships the libraries
\texttt{Shared} and \texttt{Lueck} of the repository \texttt{anthropics/crypto-notes} at commit
\texttt{a9d52cd5}, which contain the proof of \cref{thm:lueck}, with the changes recorded in its
\texttt{NOTICE} file. \Cref{app:lean} lists the declarations of every numbered statement.

%% file: sections/defs.tex
This section fixes the conventions of the paper and defines the objects in terms of which
\cref{thm:special,thm:chain} are stated: graded complexes and their Betti numbers, word balls in
free groups, group homology with trivial coefficients, residual chains, precubical sets and the
combinatorial notions of nonpositive curvature, specialness, compactness, dimension, fundamental
group and connectedness, simplicial complexes with an action of a free group and the Betti numbers
of their quotients, and the right-angled Artin group of the subdivision graph and its
semidirect product with a subgroup of the free group. The nullities of matrices over group algebras
are defined in \cref{sec:defs-nullity}, the tree sets in \cref{def:tree-set} and the two cube
complexes of the proof, the Salvetti cover $\Sal$ and the cube complex $\Cub R$, in
\cref{def:salvetti,def:cube-complex}; all further definitions are made where they are used.

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$. For $n\in\N$ we write $\nset n=\{0,1,\dots,n-1\}$; tuples,
sequences and coordinates are indexed from $0$. For $a,b\in\N$ we write $a\tm b=\max(a-b,0)$ for
truncated subtraction; where $b\le a$ is evident we write $a-b$. We identify the two truth values
with $0$ and $1$ and write $\{0,1\}$ for the set of truth values. The cardinality of a finite set
$A$ is $\card A$.

All sets that occur in the statements of this paper as parameters or in existential statements,
namely the sets of cells of precubical sets, the vertex sets $V$ of simplicial complexes, the groups
$G$ of \cref{thm:chain} and the fields $k$, are taken from one fixed universe of sets, and
existential statements about them range over this universe; residual chains
(\cref{def:residual-chain}) are defined for groups of every universe.

Let $k$ be a field. For a set $X$, $\lin kX$ is the $k$-vector space of finitely supported
functions $X\to k$, with basis $\bas x$, $x\in X$, where $\bas x$ is the function with value $1$ at
$x$ and $0$ elsewhere. The dimension $\dim_kW$ of a $k$-vector space $W$ is its dimension if $W$ is
finite-dimensional and $0$ otherwise. For a subgroup $H$ of a group $G$, the index $\idx GH$ is the
number of cosets of $H$ if this number is finite and $0$ otherwise. Division of real numbers is
extended by $x/0=0$ for every $x\in\R$; thus every quotient of a Betti number by an index below is
a real number.

Groups act on the left. For an action of a group $\Gamma$ on a set $X$ and a subgroup
$\Lambda\le\Gamma$, $\lorb\Lambda X$ is the set of orbits of $\Lambda$, acting on $X$ by restriction,
and for $x\in X$ we write $\Lambda x$ for its orbit. Several objects below are defined by choosing
an element of a nonempty set; for this we use one fixed choice operator, which assigns to every
nonempty set $A$ in which a choice is made an element of $A$ depending only on $A$. In particular,
for every orbit $o\in\lorb\Lambda X$ we fix the representative $o_{\mathrm{out}}\in o$ chosen in
this way.

\begin{definition}\label{def:graded}
Let $k$ be a field. A \emph{graded complex} over $k$ consists of $k$-vector spaces $C_n$ and
linear maps $d_n\colon C_{n+1}\to C_n$, $n\in\N$. Its \emph{cycles} are $\cyc d0=C_0$ and
$\cyc d{m+1}=\ker d_m$. With $\proj n\colon C_n\to C_n/\im d_n$ the quotient map, its \emph{Betti
number} in degree $n$ is $\bt dn=\dim_k\proj n\bigl(\cyc dn\bigr)\in\N$. It is a \emph{complex} if
$d_n\circ d_{n+1}=0$ for every $n\in\N$; then $\bt dn$ is the dimension of the homology
$\cyc dn/\im d_n$ when this space is finite-dimensional.
\end{definition}

\begin{definition}\label{def:word-ball}
Let $r\in\N$. The free group $\Fr r$ is free on the letters $x_0,\dots,x_{r-1}$, and $\wl g\in\N$ is
the length of the reduced word of $g\in\Fr r$. For $c\in\Fr r$ and $R\in\N$ the \emph{word ball} is
$\wball cR=\{t\in\Fr r : \wl{\inv ct}\le R\}$.
\end{definition}

\begin{definition}\label{def:betti}
Let $k$ be a field, $G$ a group and $H\le G$. For $q\in\N$, $\Hgr qHk$ is the group homology of $H$
in degree $q$ with coefficients in the trivial representation $k$ of $H$, as defined in Mathlib by
the complex of inhomogeneous chains (in degree $n$ the space $\lin k{H^n}$), and
$\gb qHk=\dim_k\Hgr qHk\in\N$.
\end{definition}

\begin{definition}\label{def:residual-chain}
A \emph{residual chain} of a group $G$ is a sequence $(c_j)_{j\in\N}$ of normal subgroups of finite
index of $G$ with $c_{j'}\le c_j$ whenever $j\le j'$ and $\bigcap_{j\in\N}c_j=\{1\}$.
\end{definition}

\subsection{Precubical sets}\label{sec:defs-precubical}

\begin{definition}\label{def:precubical}
A \emph{precubical set} $X$ consists of sets $X_n$, $n\in\N$, the sets of \emph{$n$-cubes}, and of
\emph{face maps} $\fc ib\colon X_{n+1}\to X_n$ for $n\in\N$, $i\in\nset{n+1}$ and $b\in\{0,1\}$, such
that for all $n\in\N$, $i,j\in\nset{n+1}$ with $i\le j$, $a,b\in\{0,1\}$ and $x\in X_{n+2}$,
\[
\fc ia\bigl(\fc{j+1}bx\bigr)=\fc jb\bigl(\fc iax\bigr),
\]
where on the right $\fc ia$ is the face map $X_{n+2}\to X_{n+1}$ of index $i\in\nset{n+2}$. The
elements of $X_0$ are the \emph{vertices}, those of $X_1$ the \emph{edges} and those of $X_2$ the
\emph{squares} of $X$. An edge $e$ \emph{goes from} $\fc00e$ \emph{to} $\fc01e$.
\end{definition}

\begin{definition}\label{def:germ}
Let $X$ be a precubical set. A \emph{corner} of an $(n+1)$-cube is a map
$\varepsilon\colon\nset{n+1}\to\{0,1\}$. For $x\in X_{n+1}$, a corner $\varepsilon$ and
$i\in\nset{n+1}$ the edge $\edgeat(x,\varepsilon,i)\in X_1$ is defined by recursion on $n$: it is $x$
if $n=0$; for $x\in X_{n+2}$ it is $\edgeat(\fc0{\varepsilon_0}x,(\varepsilon_1,\dots,\varepsilon_{n+1}),n)$
if $i=n+1$ and $\edgeat(\fc{n+1}{\varepsilon_{n+1}}x,(\varepsilon_0,\dots,\varepsilon_n),i)$ if $i\le n$.
This is the edge of $x$ in direction $i$ whose other coordinates are those of $\varepsilon$. The
\emph{germ} of $x$ at $\varepsilon$ in direction $i$ is
$\germ(x,\varepsilon,i)=(\edgeat(x,\varepsilon,i),\varepsilon_i)\in X_1\times\{0,1\}$, and the
\emph{germ set} of $x$ at $\varepsilon$ is
$\germ(x,\varepsilon)=\{\germ(x,\varepsilon,i):i\in\nset{n+1}\}$. For a germ $(e,b)\in X_1\times\{0,1\}$
its vertex is $\gv(e,b)=\fc0be$.
\end{definition}

\begin{definition}\label{def:npc}
A precubical set $X$ is \emph{nonpositively curved} if the following three conditions hold.
\begin{enumerate}[label=(N\arabic*)]
\item For all $n\in\N$, $x\in X_{n+1}$ and corners $\varepsilon$ of $x$, the map
  $i\mapsto\germ(x,\varepsilon,i)$ on $\nset{n+1}$ is injective.
\item For all $n,m\in\N$, $x\in X_{n+1}$, $y\in X_{m+1}$ and corners $\varepsilon$ of $x$ and $\delta$
  of $y$, if $\germ(x,\varepsilon)=\germ(y,\delta)$, then $n=m$, $x=y$ and $\varepsilon=\delta$.
\item For every nonempty finite set $s\subseteq X_1\times\{0,1\}$ such that $\gv(g)=\gv(h)$ for all
  $g,h\in s$, and such that for all $g,h\in s$ with $g\ne h$ there are a square $x\in X_2$ and a
  corner $\varepsilon$ of $x$ with $\germ(x,\varepsilon)=\{g,h\}$, there are $n\in\N$, $x\in X_{n+1}$
  and a corner $\varepsilon$ of $x$ with $\germ(x,\varepsilon)=s$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:special}
Let $X$ be a precubical set. Two edges $e,f$ are \emph{opposite} if there are a square $x$ and
$i\in\{0,1\}$ with $\fc i0x=e$ and $\fc i1x=f$. \emph{Parallelism} $\Par$ is the equivalence relation
on $X_1$ generated by the relation of being opposite. The precubical set $X$ is \emph{special} if
it is nonpositively curved and the following three conditions hold.
\begin{enumerate}[label=(S\arabic*)]
\item For every square $x$, the edges $\fc10x$ and $\fc00x$ are not parallel.
\item For all edges $e,f$ and $b\in\{0,1\}$, if $\fc0be=\fc0bf$ and $e\Par f$, then $e=f$.
\item For all edges $e,f$ and $b,c\in\{0,1\}$ with $\fc0be=\fc0cf$ and $(e,b)\ne(f,c)$, if there is a
  square $x$ with $\fc10x\Par e$ and $\fc00x\Par f$, then there are a square $y$ and a corner
  $\varepsilon$ of $y$ with $\germ(y,\varepsilon)=\{(e,b),(f,c)\}$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:compact}
A precubical set $X$ is \emph{compact} if every $X_n$ is finite and there is $d\in\N$ with
$X_n=\emptyset$ for every $n>d$. For $d\in\N$, $X$ \emph{has dimension} $d$ if $X_d\ne\emptyset$ and
$X_n=\emptyset$ for every $n>d$.
\end{definition}

\begin{definition}\label{def:fundamental-group}
Let $X$ be a precubical set. Consider the quiver with vertex set $X_0$ whose arrows from $u$ to $v$
are the edges going from $u$ to $v$, and its free groupoid; for an edge $e$ we write
$\bas e\colon\fc00e\to\fc01e$ for the morphism of $e$ in it. Composition is written in
diagrammatic order: $\alpha\beta$ is $\alpha$ followed by $\beta$. For a square $x$ the identities
of \cref{def:precubical} show that $\bas{\fc10x}\,\bas{\fc01x}$ and $\bas{\fc00x}\,\bas{\fc11x}$ are
morphisms from $\fc00(\fc10x)$ to $\fc01(\fc01x)$; the \emph{square
relation} relates these two morphisms, for every square $x$. The \emph{fundamental groupoid}
$\fgd X$ is the quotient of the free groupoid by the congruence generated by the square relation.
For $v\in X_0$ the \emph{fundamental group} $\pio Xv$ is the group of automorphisms of $v$ in
$\fgd X$, with the product $\alpha\cdot\beta=\beta\alpha$, that is, $\beta$ followed by $\alpha$.
The precubical set $X$ is \emph{connected} if for all $u,v\in X_0$ there is a morphism from $u$ to
$v$ in $\fgd X$.
\end{definition}

\subsection{Simplicial complexes with an action of a free group}\label{sec:defs-complexes}

\begin{definition}\label{def:simplicial-complex}
Let $V$ be a set. A \emph{simplicial complex} $L$ on $V$ is a set $\faces L$ of finite subsets of $V$,
the \emph{faces}, such that every face is nonempty, every nonempty subset of a face is a face, and
$\{v\}$ is a face for every $v\in V$. The set $\faces L$ is ordered by inclusion, and $s\subsetneq t$
denotes strict inclusion. Let a group $\Gamma$ act on $V$; it acts on finite subsets of $V$ by
$g s=\{gv:v\in s\}$. The complex $L$ is \emph{$\Gamma$-invariant} if $gs\in\faces L$ for all
$g\in\Gamma$ and $s\in\faces L$; then $\Gamma$ acts on $\faces L$. For an action of $\Fr r$ on $V$
and an $\Fr r$-invariant simplicial complex $L$ on $V$, the hypotheses of \cref{thm:special} are
\begin{enumerate}[label=(H\arabic*)]
\item the action is \emph{free}: if $g\in\Fr r$, $v\in V$ and $gv=v$, then $g=1$;
\item the set $\lorb{\Fr r}V$ of orbits is finite;
\item every vertex lies in finitely many faces: for every $v\in V$ the set
  $\{s\in\faces L : v\in s\}$ is finite.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:orbit-coordinate}
Let a group $\Gamma$ act on a set $X$. For $x\in X$ let $\orep x=(\Gamma x)_{\mathrm{out}}$ be the
chosen representative of its orbit, and let the \emph{orbit coordinate} $\oc x\in\Gamma$ be the
element chosen from the nonempty set $\{g\in\Gamma : g\,\orep x=x\}$.
\end{definition}

\begin{definition}\label{def:quotient-betti}
Let $L$ be a simplicial complex on $V$ and $n\in\N$. An \emph{ordered $n$-simplex} of $L$ is a map
$f\colon\nset{n+1}\to V$ such that some face of $L$ contains all values of $f$; repeated values are
allowed. We write $\Ord Ln$ for the set of ordered $n$-simplices. For $f\in\Ord L{n+1}$ and
$i\in\nset{n+2}$ the face $d_if\in\Ord Ln$ is $f$ with the entry at position $i$ deleted. Let a group
$\Gamma$ act on $V$ and let $\Lambda\le\Gamma$. Two ordered $n$-simplices $f,f'$ are
\emph{$\Lambda$-equivalent} if there is $g\in\Lambda$ with $gf(i)=f'(i)$ for every $i\in\nset{n+1}$;
this is an equivalence relation, and $\Lambda\backslash\Ord Ln$ is the set of its classes. When $L$
is not $\Lambda$-invariant, this notation thus denotes the classes of the restriction to $\Ord Ln$ of
the orbit relation of $\Lambda$ on all maps $\nset{n+1}\to V$; when $L$ is $\Gamma$-invariant, it is
the set of orbits of $\Lambda$ acting on $\Ord Ln$ by $(gf)(i)=g\,f(i)$. The faces
induce maps $d_i\colon\Lambda\backslash\Ord L{n+1}\to\Lambda\backslash\Ord Ln$. For a field $k$ the
linear maps
\[
\partial_n\colon\lin k{\Lambda\backslash\Ord L{n+1}}\to\lin k{\Lambda\backslash\Ord Ln},\qquad
\partial_n\bas\sigma=\sum_{i\in\nset{n+2}}(-1)^i\,\bas{d_i\sigma},
\]
form a graded complex in the sense of \cref{def:graded}, and the \emph{quotient Betti number} of $L$
by $\Lambda$ in degree $n$ is its Betti number
\[
\qb L\Lambda kn=\bt\partial n\in\N .
\]
\end{definition}

\begin{definition}\label{def:chain-set}
Let $L$ be a simplicial complex on $V$ and $n\in\N$. The set $\ChS Ln$ consists of the maps
$f\colon\nset{n+1}\to\faces L$ that are strictly decreasing, $f(0)\supsetneq f(1)\supsetneq\dots
\supsetneq f(n)$. Deleting an entry maps $\ChS L{n+1}$ to $\ChS Ln$. If a group $\Gamma$ acts on $V$
and $L$ is $\Gamma$-invariant, then $\Gamma$ acts on $\ChS Ln$ by $(gf)(i)=g\,f(i)$.
\end{definition}

\subsection{Right-angled Artin groups and the semidirect product}\label{sec:defs-raag}

\begin{definition}\label{def:raag}
Let $\Theta$ be a simple graph on a set $W$; we write $u\sim v$ for adjacency. The
\emph{right-angled Artin group} $\raag\Theta$ is the group presented by the generators $\ag w$,
$w\in W$, and the relators $\ag u\ag v\inv{\ag u}\inv{\ag v}$ for all $u,v\in W$ with $u\sim v$, that is,
the quotient of the free group on $W$ by the normal subgroup generated by these elements. An
automorphism $\varphi$ of $\Theta$ induces the automorphism of $\raag\Theta$ with
$\ag w\mapsto\ag{\varphi(w)}$.
\end{definition}

\begin{definition}\label{def:subdivision-graph}
Let $L$ be a simplicial complex on $V$. Its \emph{subdivision graph} $\sdg L$ is the simple graph on
the set $\faces L$ in which $s\sim t$ if and only if $s\subsetneq t$ or $t\subsetneq s$; it is the
$1$-skeleton of the barycentric subdivision of $L$. We write $\Asd$ for its right-angled Artin
group, with a generator $\ag s$ for each face $s$. If a group $\Gamma$ acts on $V$ and $L$ is
$\Gamma$-invariant, then for $g\in\Gamma$ the map $s\mapsto gs$ is an automorphism of $\sdg L$, and
$g\mapsto(s\mapsto gs)$ is a homomorphism from $\Gamma$ to the automorphism group of $\sdg L$;
composing with \cref{def:raag} gives the homomorphism from $\Gamma$ to the automorphism group of $\Asd$
with $g\cdot\ag s=\ag{gs}$.
\end{definition}

\begin{definition}\label{def:semidirect}
Let $\Fr r$ act on $V$, let $L$ be an $\Fr r$-invariant simplicial complex on $V$ and let
$\Gamma'\le\Fr r$. The group $G=\Asd\sdp\Gamma'$ is the semidirect product for the action of
$\Gamma'$ on $\Asd$ of \cref{def:subdivision-graph}: its elements are the pairs $(a,\gamma)$ with
$a\in\Asd$ and $\gamma\in\Gamma'$, with the product $(a,\gamma)(b,\delta)=(a\,(\gamma\cdot b),\gamma\delta)$.
The homomorphisms $\inl\colon\Asd\to G$ and $\inr\colon\Gamma'\to G$ are $\inl(a)=(a,1)$ and
$\inr(\gamma)=(1,\gamma)$. For a subgroup $\Lambda\le G$ we put
\[
\LF\Lambda=\{\gamma\in\Gamma' : \inr(\gamma)\in\Lambda\},
\]
the preimage $\inv\inr(\Lambda)\le\Gamma'$ regarded as a subgroup of $\Fr r$.
\end{definition}

%% file: sections/complexes.tex
This section collects the linear algebra of graded complexes (\cref{def:graded}) on which every
homology computation of the paper rests: rank formulas for Betti numbers, a bound for the change of
Betti numbers under a perturbation of the differential, equality of Betti numbers along surjective
chain maps whose kernel is exact, homotopy invariance, and the behaviour of Betti numbers under finite
powers and shifts. The perturbation bound is the source of the error term in the growth estimate of
\cref{thm:growth}(i); the results on surjective chain maps are applied to the collapse of the cube
complex onto the Salvetti cover in \cref{sec:salvetti}.

Throughout, $k$ is a field, and $(C,d)$ and $(C',d')$ are graded complexes over $k$ in the sense of
\cref{def:graded}, with spaces $C_n$, $C'_n$ and maps $d_n\colon C_{n+1}\to C_n$,
$d'_n\colon C'_{n+1}\to C'_n$. For a linear map $f$ we write $\rk f=\dim_k\im f$, with the convention
on $\dim_k$ of \cref{sec:conventions}.

\begin{definition}\label{def:chain-map}
A family of linear maps $\kappa_n\colon C_n\to C'_n$, $n\in\N$, is a \emph{chain map} from $d$ to
$d'$ if $\kappa_n\circ d_n=d'_n\circ\kappa_{n+1}$ for every $n\in\N$. For $n\in\N$, a family
$\kappa_n\colon C_n\to C'_n$ of linear maps is \emph{exact on its kernel at $n$} with respect to $d$
if for every $z\in\cyc dn$ with $\kappa_nz=0$ there is $y\in C_{n+1}$ with $\kappa_{n+1}y=0$ and
$d_ny=z$.
\end{definition}

The next lemma collects consequences of the rank--nullity theorem.

\begin{lemma}\label{lem:rank}
\begin{enumerate}[label=(\roman*)]
\item Let $M$ be a finite-dimensional $k$-vector space, $B\subseteq Z\subseteq M$ subspaces and
  $q\colon M\to M/B$ the quotient map. Then $\dim_kq(Z)+\dim_kB=\dim_kZ$.
\item Let $g\colon M\to N$ and $f\colon N\to P$ be linear maps of $k$-vector spaces with $M$ and $N$
  finite-dimensional. Then $\rk g\le\rk(f\circ g)+\dim_k\ker f$ and
  $\dim_k\ker(f\circ g)\le\dim_k\ker f+\dim_k\ker g$.
\item Let every $C_n$ be finite-dimensional. For every $m\in\N$,
  $\dim_k\cyc d{m+1}+\rk d_m=\dim_kC_{m+1}$. If $d$ is a complex, then for every $n,m\in\N$
  \begin{gather*}
  \bt dn+\rk d_n=\dim_k\cyc dn,\qquad
  \bt d0=\dim_kC_0-\rk d_0,\\
  \bt d{m+1}=\dim_kC_{m+1}-\rk d_m-\rk d_{m+1},
  \end{gather*}
  the last two identities holding in $\Z$.
\end{enumerate}
\end{lemma}

The next proposition compares the Betti numbers of two differentials on the same spaces that are
intertwined by endomorphisms with small kernels.

\begin{proposition}\label{prop:perturbation}
Let $C_n$, $n\in\N$, be finite-dimensional $k$-vector spaces, let $B_n,B'_n\colon C_{n+1}\to C_n$ and
$D_n\colon C_n\to C_n$, $n\in\N$, be linear maps.
\begin{enumerate}[label=(\roman*)]
\item If $n\in\N$ and $D_n\circ B_n=B'_n\circ D_{n+1}$, then
  \[
  \rk B_n-\rk B'_n\le\dim_k\ker D_n\quad\text{and}\quad\rk B'_n-\rk B_n\le\dim_k\ker D_{n+1}.
  \]
\item Let $B$ and $B'$ be complexes with $D_n\circ B_n=B'_n\circ D_{n+1}$ for every $n\in\N$, and
  write $\xi_n=\dim_k\ker D_n$. Then for every $m\in\N$
  \[
  -(\xi_m+\xi_{m+1})\le\bt B{m+1}-\bt{B'}{m+1}\le \xi_{m+1}+\xi_{m+2},\qquad
  \abs{\bt B{m+1}-\bt{B'}{m+1}}\le \xi_{m+1}+\max\{\xi_m,\xi_{m+2}\}.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By \cref{lem:rank}(ii) for $g=B_n$ and $f=D_n$, and by $D_n\circ B_n=B'_n\circ D_{n+1}$,
\[
\rk B_n\le\rk(B'_n\circ D_{n+1})+\dim_k\ker D_n\le\rk B'_n+\dim_k\ker D_n,
\]
where the second inequality holds because $\im(B'_n\circ D_{n+1})\subseteq\im B'_n$. Conversely,
\cref{lem:rank}(ii) for $g=D_{n+1}$ and $f=B'_n$ gives
$\rk D_{n+1}\le\rk(B'_n\circ D_{n+1})+\dim_k\ker B'_n$, and the rank--nullity theorem for $D_{n+1}$
and for $B'_n$ on $C_{n+1}$ gives $\rk D_{n+1}+\dim_k\ker D_{n+1}=\dim_kC_{n+1}=\rk B'_n+\dim_k\ker B'_n$.
Hence
\[
\rk B'_n\le\rk(B'_n\circ D_{n+1})+\dim_k\ker D_{n+1}=\rk(D_n\circ B_n)+\dim_k\ker D_{n+1}
\le\rk B_n+\dim_k\ker D_{n+1},
\]
the last step because $\im(D_n\circ B_n)=D_n(\im B_n)$ has dimension at most $\rk B_n$.

(ii) By \cref{lem:rank}(iii) for $B$ and for $B'$,
\[
\bt B{m+1}-\bt{B'}{m+1}=(\rk B'_m-\rk B_m)+(\rk B'_{m+1}-\rk B_{m+1})
\]
in $\Z$. By (i) at $n=m$ the first summand lies between $-\xi_m$ and $\xi_{m+1}$, and by (i) at $n=m+1$
the second lies between $-\xi_{m+1}$ and $\xi_{m+2}$. Adding gives the two inequalities, and both bounds
are at most $\xi_{m+1}+\max\{\xi_m,\xi_{m+2}\}$.
\end{proof}

A surjective chain map whose kernel is exact in two consecutive degrees preserves the Betti number in
the higher one, by a diagram chase; this is how the acyclicity and the homology of the cube complex
are reduced to those of the Salvetti cover in \cref{sec:salvetti}.

\begin{lemma}\label{lem:exact-kernel}
Let $\kappa$ be a chain map from $d$ to $d'$.
\begin{enumerate}[label=(\roman*)]
\item If $n\in\N$ and $z\in\cyc dn$, then $\kappa_nz\in\cyc{d'}n$.
\item Let $d$ be a complex, let every $\kappa_n$ be surjective and let $n\in\N$. If $\kappa$ is exact
  on its kernel at $n$ and $\cyc{d'}n\subseteq\im d'_n$, then $\cyc dn\subseteq\im d_n$.
\item Let every $C_n$ and every $C'_n$ be finite-dimensional, let $d$ be a complex, let every
  $\kappa_n$ be surjective and let $n\in\N$. If $\kappa$ is exact on its kernel at $n$ and at $n+1$,
  then $\bt d{n+1}=\bt{d'}{n+1}$.
\end{enumerate}
\end{lemma}

\begin{definition}\label{def:homotopy}
Let $F_n,G_n\colon C_n\to C'_n$, $n\in\N$, be linear maps. A \emph{chain homotopy} from $F$ to $G$
(with respect to $d$ and $d'$) is a family of linear maps $D_n\colon C_n\to C'_{n+1}$, $n\in\N$, with
\[
F_0x-G_0x=d'_0(D_0x)\quad(x\in C_0),\qquad
F_{n+1}x-G_{n+1}x=d'_{n+1}(D_{n+1}x)+D_n(d_nx)\quad(n\in\N,\ x\in C_{n+1}).
\]
\end{definition}

The next lemma is the homotopy invariance of homology, in the form used below.

\begin{lemma}\label{lem:homotopy}
\begin{enumerate}[label=(\roman*)]
\item Let $\kappa$ be a chain map from $d$ to $d'$ and $n\in\N$. Then $\kappa_n(\im d_n)\subseteq\im
  d'_n$, so $\kappa_n$ induces a linear map
  $\kappa_*\colon\proj n(\cyc dn)\to\proj n'(\cyc{d'}n)$ with $\kappa_*(\proj nz)=\proj n'(\kappa_nz)$
  for $z\in\cyc dn$, where $\proj n$ and $\proj n'$ are the quotient maps of \cref{def:graded} for $d$
  and $d'$.
\item Let $\kappa$ be a chain map from $d$ to $d'$, $\mu$ a chain map from $d'$ to $d$, and $D$ a chain
  homotopy from $(\mu_n\circ\kappa_n)_n$ to $(\mathrm{id}_{C_n})_n$ with respect to $d$ and $d$. Then
  $\mu_*\circ\kappa_*$ is the identity of $\proj n(\cyc dn)$ for every $n\in\N$.
\item If in (ii) there is moreover a chain homotopy $D'$ from $(\kappa_n\circ\mu_n)_n$ to
  $(\mathrm{id}_{C'_n})_n$ with respect to $d'$ and $d'$, then $\bt dn=\bt{d'}n$ for every $n\in\N$.
\item If $e_n\colon C_n\to C'_n$, $n\in\N$, are linear isomorphisms with
  $e_n(d_nx)=d'_n(e_{n+1}x)$ for all $n\in\N$ and $x\in C_{n+1}$, then $\bt dn=\bt{d'}n$ for every
  $n\in\N$.
\end{enumerate}
\end{lemma}

The last lemma records elementary facts on finite powers and shifts of complexes.

\begin{lemma}\label{lem:powers-shift}
Let $I$ be a set. For a linear map $f\colon M\to N$ let $f^I\colon M^I\to N^I$ be the map
$(v_i)_{i\in I}\mapsto(f(v_i))_{i\in I}$.
\begin{enumerate}[label=(\roman*)]
\item Let $I$ be finite. For a subspace $W$ of a $k$-vector space $M$, the subspace $\{v\in M^I: v_i\in W\text{ for all
  }i\}$ of $M^I$ is linearly isomorphic to $W^I$. If $M$ is finite-dimensional, then
  $\dim_kM^I=\card I\cdot\dim_kM$. If $f\colon M\to N$ is linear and $N$ is finite-dimensional, then
  $\rk f^I=\card I\cdot\rk f$.
\item If $d$ is a complex, then so is the graded complex $d^I$ with spaces $C_n^I$ and maps $d_n^I$.
  If moreover $I$ is finite and every $C_n$ is finite-dimensional, then $\bt{d^I}q=\card I\cdot\bt dq$ for every
  $q\in\N$.
\item For a linear map $f\colon M\to N$, $i\in I$ and $x\in M$, $f^I$ maps the family with entry $x$ at
  $i$ and $0$ elsewhere to the family with entry $f(x)$ at $i$ and $0$ elsewhere.
\item Let $\tilde d$ be the graded complex with spaces $\tilde C_n=C_{n+1}$ and maps
  $\tilde d_n=d_{n+1}$. Then $\bt{\tilde d}{m+1}=\bt d{m+2}$ for every $m\in\N$.
\end{enumerate}
\end{lemma}

%% file: sections/carriers.tex
This section passes from complexes of permutation modules with a group action to the complexes of
their orbits. The main tool is the method of acyclic carriers (\cref{lem:cones}(vi)): two
equivariant complexes on free sets of cells that are acyclic over the same poset have the same
Betti numbers after passing to the orbits of any subgroup. It gives two comparisons used later.
The quotient Betti numbers of \cref{def:quotient-betti} are computed by strictly decreasing chains of
faces (\cref{prop:ordered-subdivision}), which are the cells of the Salvetti cover in
\cref{sec:salvetti}; and the group Betti numbers of \cref{def:betti} are computed by any free
acyclic equivariant complex (\cref{prop:group-homology}), which is applied to the cube complex
$\Cub R$ in \cref{prop:subgroup-homology}.

\paragraph{Coinvariants and orbit counts.} Throughout, $k$ is a field and $H$ is a group. Let $H$ act
on sets $X$ and $Y$. For $h\in H$, $\act h\colon\lin kX\to\lin kX$ is the linear map with
$\act h\bas x=\bas{hx}$. A linear map $f\colon\lin kX\to\lin kY$ is \emph{$H$-equivariant} if
$f(\act hv)=\act h(f(v))$ for all $h\in H$ and $v\in\lin kX$. For a subgroup $\Lambda\le H$ the
\emph{orbit projection} $\proj\Lambda\colon\lin kX\to\lin k{\lorb\Lambda X}$ is the linear map with
$\proj\Lambda\bas x=\bas{\Lambda x}$, and for a linear map $f\colon\lin kX\to\lin kY$ the
\emph{descended map} $\descend\Lambda f\colon\lin k{\lorb\Lambda X}\to\lin k{\lorb\Lambda Y}$ is the
linear map with $\descend\Lambda f\,\bas o=\proj\Lambda(f\bas{o_{\mathrm{out}}})$, where
$o_{\mathrm{out}}\in o$ is the chosen representative of \cref{sec:conventions}. For a graded complex
$d$ with spaces $\lin k{X_n}$, $\descend\Lambda d$ is the graded complex with spaces
$\lin k{\lorb\Lambda X_n}$ and maps $\descend\Lambda{d_n}$. Let $H$ act on sets $X$, $Y$, and on sets
$A_n$, $B_n$ for $n\in\N$, let $a$, $b$ be graded complexes with spaces $\lin k{A_n}$, $\lin k{B_n}$,
and let $\Lambda\le H$.
\begin{enumerate}[label=(D\arabic*)]
\item $\act g\circ\act h=\act{(gh)}$ for $g,h\in H$. A linear map $f\colon\lin kX\to\lin kY$ is
  $H$-equivariant if $f\bas{hx}=\act h(f\bas x)$ for all $h\in H$ and $x\in X$. Compositions,
  differences and the identity of equivariant maps are equivariant.
\item $\proj\Lambda$ is surjective, and $\proj\Lambda\circ\act h=\proj\Lambda$ for every $h\in\Lambda$.
\item If $f\colon\lin kX\to\lin kY$ is $H$-equivariant, then
  $\descend\Lambda f\circ\proj\Lambda=\proj\Lambda\circ f$.
\item For linear $f,g$: $\descend\Lambda(f\circ g)=\descend\Lambda f\circ\descend\Lambda g$ if $f$ is
  $H$-equivariant; $\descend\Lambda\mathrm{id}=\mathrm{id}$; $\descend\Lambda(f-g)=\descend\Lambda
  f-\descend\Lambda g$; $\descend\Lambda0=0$; and $\descend\Lambda f$ is surjective if $f$ is
  $H$-equivariant and surjective.
\item If the maps of $a$ are $H$-equivariant and $a$ is a complex, then $\descend\Lambda a$ is a
  complex. If the maps of $a$ and $b$ and linear maps $\varphi_n\colon\lin k{A_n}\to\lin k{B_n}$ are
  $H$-equivariant and the $\varphi_n$ form a chain map from $a$ to $b$, then the
  $\descend\Lambda{\varphi_n}$ form a chain map from $\descend\Lambda a$ to $\descend\Lambda b$. If
  the maps of $a$ and linear maps $\varphi_n\colon\lin k{A_n}\to\lin k{B_n}$,
  $\psi_n\colon\lin k{B_n}\to\lin k{A_n}$ and $E_n\colon\lin k{A_n}\to\lin k{A_{n+1}}$ are
  $H$-equivariant and $E$ is a chain homotopy from $(\psi_n\circ\varphi_n)_n$ to the identities with
  respect to $a$ and $a$, then $(\descend\Lambda{E_n})_n$ is a chain homotopy from
  $(\descend\Lambda{\psi_n}\circ\descend\Lambda{\varphi_n})_n$ to the identities with respect to
  $\descend\Lambda a$ and $\descend\Lambda a$. Consequently, if
  $\kappa_n\colon\lin k{A_n}\to\lin k{B_n}$ and $\mu_n\colon\lin k{B_n}\to\lin k{A_n}$ are chain maps
  from $a$ to $b$ and from $b$ to $a$, and $D$ and $D'$ are chain homotopies from
  $(\mu_n\circ\kappa_n)_n$ and $(\kappa_n\circ\mu_n)_n$ to the identities, with respect to $a$ and $b$
  respectively, where the maps of $a$ and $b$ and all these maps are $H$-equivariant, then
  $\bt{\descend\Lambda a}n=\bt{\descend\Lambda b}n$ for every $n\in\N$.
\item If $\Lambda$ is normal in $H$, $\lorb HX$ is finite and $\Lambda$ has finite index in $H$, then
  $\lorb\Lambda X$ is finite.
\item If $\Lambda$ is normal in $H$ and the action on $X$ is free, that is, $hx=x$ implies $h=1$, then
  $\card{\lorb\Lambda X}=\idx H\Lambda\cdot\card{\lorb HX}$, where here $\card A$ denotes the number
  of elements of a set $A$ if $A$ is finite and $0$ otherwise.
\end{enumerate}
All maps in (D1)--(D5) are linear, so identities between them are checked on basis vectors. For (D3),
if $o=\Lambda x$, then $o_{\mathrm{out}}=gx$ with $g\in\Lambda$, and
$\descend\Lambda f\,\bas o=\proj\Lambda(\act g(f\bas x))=\proj\Lambda(f\bas x)$ by equivariance and
(D2). (D4) is checked on a basis vector $\bas o$: the composition rule is (D3) for $f$ applied to
$g\bas{o_{\mathrm{out}}}$, the rules for the identity, differences and $0$ follow from the definition and
the linearity of $\proj\Lambda$, and surjectivity follows from (D2) and (D3). (D5) follows from (D3) and
(D4) applied to a preimage under $\proj\Lambda$ of every element, which exists by (D2), and the last
assertion of (D5) then follows from \cref{lem:homotopy}(iii). For (D6) and
(D7), the map $H/\Lambda\times\lorb HX\to\lorb\Lambda X$, $(q,o)\mapsto\Lambda(q_{\mathrm{out}}o_{\mathrm{out}})$
is surjective: for $x\in X$ with $(Hx)_{\mathrm{out}}=gx$, the chosen representative of
$g^{-1}\Lambda$ is $g^{-1}l$ with $l\in\Lambda$, and $g^{-1}l\,gx\in\Lambda x$ by normality. If the
action is free it is injective: an equality $l\,q'_{\mathrm{out}}o'_{\mathrm{out}}=q_{\mathrm{out}}o_{\mathrm{out}}$
with $l\in\Lambda$ forces $o=o'$, then $lq'_{\mathrm{out}}=q_{\mathrm{out}}$ by freeness, and $q=q'$
by normality.

Further, for a set $X$ the \emph{augmentation} $\aug\colon\lin kX\to k$ is the linear map with
$\aug\bas x=1$ for $x\in X$. Let $P$ be a preordered set. For a map $s\colon X\to P$ and $p\in P$,
$\piece_s(p)\subseteq\lin kX$ is the subspace of the elements supported on
$\{x\in X: s(x)\le p\}$. For maps $s_X\colon X\to P$ and $s_Y\colon Y\to P$, a linear map
$f\colon\lin kX\to\lin kY$ is \emph{carried} by $(s_X,s_Y)$ if $f\bas x\in\piece_{s_Y}(s_X(x))$ for
every $x\in X$. Let $H$ act on $P$ and on sets $\Theta_n$, $n\in\N$, and let $d$ be a graded complex
with spaces $\lin k{\Theta_n}$. A family of maps $s_n\colon\Theta_n\to P$ is an \emph{acyclic carrier}
for $d$ if
\begin{enumerate}[label=(C\arabic*)]
\item $s_n(hx)=h\,s_n(x)$ for all $n\in\N$, $h\in H$ and $x\in\Theta_n$;
\item $d_n\bas x\in\piece_{s_n}(s_{n+1}(x))$ for all $n\in\N$ and $x\in\Theta_{n+1}$;
\item for every $p\in P$ there is $x\in\Theta_0$ with $s_0(x)\le p$;
\item for every $p\in P$ and every $z\in\piece_{s_0}(p)$ with $\aug(z)=0$ there is
  $c\in\piece_{s_1}(p)$ with $d_0c=z$;
\item for all $p\in P$ and $n\in\N$ and every $z\in\piece_{s_{n+1}}(p)$ with $d_nz=0$ there is
  $c\in\piece_{s_{n+2}}(p)$ with $d_{n+1}c=z$.
\end{enumerate}

Acyclic carriers of ordered complexes are produced by cones. For $n\in\N$ and $i\in\nset{n+2}$ let
$\delta_i\colon\nset{n+1}\to\nset{n+2}$ be the increasing injection that omits $i$, that is,
$\delta_i(j)=j$ for $j<i$ and $\delta_i(j)=j+1$ for $j\ge i$. For a set $V$, $v\in V$ and
$f\colon\nset{n+1}\to V$ we write $(v,f)\colon\nset{n+2}\to V$ for the map with $(v,f)(0)=v$ and
$(v,f)(j+1)=f(j)$.

\begin{lemma}\label{lem:cones}
Let $V$ be a set and let $S_n$, $n\in\N$, be sets of maps $\nset{n+1}\to V$ that are \emph{closed
under faces}: $f\circ\delta_i\in S_n$ for all $f\in S_{n+1}$ and $i\in\nset{n+2}$. For $f\in S_{n+1}$
and $i\in\nset{n+2}$ write $d_if=f\circ\delta_i\in S_n$, and let
\[
\partial_n\colon\lin k{S_{n+1}}\to\lin k{S_n},\qquad
\partial_n\bas f=\sum_{i\in\nset{n+2}}(-1)^i\,\bas{d_if},
\]
be the \emph{ordered boundary}.
\begin{enumerate}[label=(\roman*)]
\item For $i\le j$ in $\nset{n+2}$, $\delta_{j+1}\circ\delta_i=\delta_i\circ\delta_j$ as maps
  $\nset{n+1}\to\nset{n+3}$; hence $d_i(d_{j+1}f)=d_j(d_if)$ for $f\in S_{n+2}$.
\item $\partial$ is a complex, and $\aug(\partial_0v)=0$ for every $v\in\lin k{S_1}$.
\item Let a group $H$ act on $V$ and on every $S_n$ such that $(hf)(i)=h\,f(i)$ for all $h$, $f$, $i$.
  Then every $\partial_n$ is $H$-equivariant.
\item Let $H$ act on a preordered set $P$ and on every $S_n$, let $s_n\colon S_n\to P$ satisfy
  $s_n(hf)=h\,s_n(f)$ for all $n\in\N$, $h\in H$ and $f\in S_n$, and $s_n(d_if)\le s_{n+1}(f)$ for all
  $n\in\N$, $f\in S_{n+1}$ and $i\in\nset{n+2}$, and let $a\colon P\to V$ be a map. Assume that for all
  $n\in\N$, $f\in S_n$ and $p\in P$ with $s_n(f)\le p$, the map $(a(p),f)$ lies in $S_{n+1}$ and
  $s_{n+1}(a(p),f)\le p$, and that for every $p\in P$ there is $f\in S_0$ with $s_0(f)\le p$. Then $s$
  is an acyclic carrier for $\partial$.
\item Let $H$, $P$, $s$ and $a$ be as in (iv), except that the condition on $(a(p),f)$ is assumed only
  for those $f$ with $f(0)\ne a(p)$. Assume moreover that $(f(0),f)\notin S_{n+1}$ for all $n$ and
  $f\in S_n$, and that for every $p\in P$ there is $f\in S_0$ with $f(0)=a(p)$ and $s_0(f)\le p$. Then
  $s$ is an acyclic carrier for $\partial$.
\item Let $P$ be a preordered set with an action of $H$ such that $p\le q$ implies $hp\le hq$, for
  all $h\in H$ and $p,q\in P$. Let $H$ act freely on sets $\Xi_n$ and $\Theta_n$, $n\in\N$, and let
  $d^\Xi$ and $d^\Theta$ be complexes with spaces $\lin k{\Xi_n}$ and $\lin k{\Theta_n}$ whose maps
  are $H$-equivariant and satisfy $\aug\circ d^\Xi_0=0$ and $\aug\circ d^\Theta_0=0$. Let $s^\Xi$ and
  $s^\Theta$ be acyclic carriers for $d^\Xi$ and $d^\Theta$ with values in $P$. Then for every
  subgroup $\Lambda\le H$ and every $n\in\N$,
  $\bt{\descend\Lambda{d^\Xi}}n=\bt{\descend\Lambda{d^\Theta}}n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is checked pointwise from the formula for $\delta_i$. (ii) In $\partial_n\partial_{n+1}\bas f$ the
map $(i,j)\mapsto(j,i+1)$ is a bijection from the index pairs with $j\le i$ onto those with $j>i$; by
(i) it pairs equal faces with opposite signs, so the sum vanishes, and
$\aug(\partial_0\bas f)=1-1=0$. (iii) $d_i(hf)=h\,d_if$, and (D1) applies.

For (iv) and (v), let the \emph{cone} $\gamma^v_n\colon\lin k{S_n}\to\lin k{S_{n+1}}$ be the linear map
with $\gamma^v_n\bas f=\bas{(v,f)}$ if $(v,f)\in S_{n+1}$ and $\gamma^v_n\bas f=0$ otherwise. From
$d_0(v,f)=f$ and $d_{i+1}(v,f)=(v,d_if)$ one obtains
$\partial_{n+1}\gamma^v_{n+1}\bas f+\gamma^v_n\partial_n\bas f=\bas f$ whenever $(v,f)\in S_{n+2}$,
and $\partial_0\gamma^v_0\bas f=\bas f-\bas w$ whenever $(v,f)\in S_1$, with $w\in S_0$ the map with
value $v$. In (iv), with $v=a(p)$, the hypotheses say that $\gamma^v$ maps $\piece_{s_n}(p)$ into
$\piece_{s_{n+1}}(p)$; (C1) and (C3) are hypotheses, (C2) follows from $s_n(d_if)\le s_{n+1}(f)$, and
the two identities give (C4) and (C5) with $c=\gamma^v z$. In (v), $\gamma^v\bas f=0$ if
$f(0)=a(p)$, and the identities still hold on $\piece_{s_n}(p)$: for such an $f$ one has
$(f(0),d_0f)=f$, while every other face of $f$ again begins with $a(p)$, so that
$\gamma^v\partial\bas f=\bas f$; in degree $0$ such an $f$ is $w$. The argument of (iv) then applies.

(vi) Since $H$ acts freely on $\Xi_n$, a family of elements $c(x)\in\piece_{s^\Theta_m}(s^\Xi_n(x))$
prescribed on one representative $x$ of each orbit extends to an $H$-equivariant linear map carried
by $(s^\Xi_n,s^\Theta_m)$, by (C1) and the monotonicity of the action on $P$; the same holds with the
roles of $\Xi$ and $\Theta$ exchanged. Choosing the values degree by degree, by (C3) and the
augmentation in degree $0$, by (C4) in degree $1$ and by (C5) above, one obtains equivariant carried
chain maps $\kappa$ from $d^\Xi$ to $d^\Theta$ and $\mu$ from $d^\Theta$ to $d^\Xi$ preserving the
augmentation. The compositions $\mu\circ\kappa$ and $\kappa\circ\mu$ are equivariant chain maps
carried by $(s^\Xi,s^\Xi)$ and $(s^\Theta,s^\Theta)$ that preserve the augmentation, as are the
identities; the same construction, by (C4) in degree $0$, where the difference of two such maps has
augmentation $0$, and by (C5) above, gives equivariant chain homotopies $D$ from $\mu\circ\kappa$ and
$D'$ from $\kappa\circ\mu$ to the identities. The last assertion of (D5) gives the claim.
\end{proof}

The first application compares the ordered simplices of \cref{def:quotient-betti} with the strictly
decreasing chains of faces of \cref{def:chain-set}. Both families $\Ord Ln$ and $\ChS Ln$ are closed
under faces in the sense of \cref{lem:cones}, the second with the set $\faces L$ in place of $V$, since
deleting an entry of a map whose values lie in a face, or of a strictly decreasing map, gives a map of
the same kind. We write $\partial^\Delta$ and $\partial^{\mathcal C}$ for their ordered boundaries.

\begin{proposition}\label{prop:ordered-subdivision}
Let a group $\Gamma$ act on a set $V$, let $L$ be a $\Gamma$-invariant simplicial complex on $V$, and
let $\Gamma$ act on $\Ord Ln$ by $(gf)(i)=g\,f(i)$, on $\faces L$ by $s\mapsto gs$ and on $\ChS Ln$ as
in \cref{def:chain-set}. Let $\Lambda\le\Gamma$ and $n\in\N$.
\begin{enumerate}[label=(\roman*)]
\item $\qb L\Lambda kn=\bt{\descend\Lambda{\partial^\Delta}}n$.
\item If $\Gamma$ is torsion-free and acts freely on $V$, $g\in\Gamma$, and $s\subseteq V$ is a
  nonempty finite set with $gs=s$, then $g=1$.
\item If $\Gamma$ is torsion-free and acts freely on $V$, then
  $\qb L\Lambda kn=\bt{\descend\Lambda{\partial^{\mathcal C}}}n$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Write $Q_n$ for the set of $\Lambda$-equivalence classes of \cref{def:quotient-betti} and $[f]\in Q_n$
for the class of $f\in\Ord Ln$, so that $\partial_n\bas{[f]}=\sum_i(-1)^i\bas{[d_if]}$ for
$f\in\Ord L{n+1}$. Two ordered simplices $f,f'$ are $\Lambda$-equivalent if and only if $f'=gf$ for
some $g\in\Lambda$, since $gf(i)=f'(i)$ for all $i$ says $f'=gf$. Hence $[f]\mapsto\Lambda f$ is a
well-defined bijection $Q_n\to\lorb\Lambda{\Ord Ln}$, and it induces linear isomorphisms
$e_n\colon\lin k{Q_n}\to\lin k{\lorb\Lambda{\Ord Ln}}$ with $e_n\bas{[f]}=\bas{\Lambda f}=\proj\Lambda\bas f$.
They commute with the differentials: for $f\in\Ord L{n+1}$, by \cref{lem:cones}(iii) and
(D3),
$\descend\Lambda{\partial^\Delta_n}(e_{n+1}\bas{[f]})=\descend\Lambda{\partial^\Delta_n}(\proj\Lambda\bas f)
=\proj\Lambda(\partial^\Delta_n\bas f)=\sum_i(-1)^i\bas{\Lambda d_if}=e_n(\partial_n\bas{[f]})$. Since
$\qb L\Lambda kn$ is by definition the Betti number of $\partial$, \cref{lem:homotopy}(iv) gives (i).

(ii) Let $v\in s$. Then $g^mv\in s$ for every $m\in\N$, by induction, since $g^{m+1}v=g(g^mv)\in gs=s$.
As $s$ is finite, there are $a<b$ with $g^av=g^bv$, so $g^{b-a}$ fixes $g^av$, and $g^{b-a}=1$ by
freeness. Since $b-a\ge1$ and $\Gamma$ is torsion-free, $g=1$.

(iii) We apply \cref{lem:cones}(vi) to $H=\Gamma$, the poset $P=\faces L$ ordered by inclusion (on which
$s\subseteq t$ implies $gs\subseteq gt$), $\Xi_n=\Ord Ln$ with $d^\Xi=\partial^\Delta$ and
$\Theta_n=\ChS Ln$ with $d^\Theta=\partial^{\mathcal C}$. Both complexes are equivariant, are
complexes and satisfy $\aug\circ\partial_0=0$, by \cref{lem:cones}(ii) and (iii).

The action on $\Ord Ln$ is free: $gf=f$ gives $gf(0)=f(0)$, so $g=1$. The action on $\ChS Ln$ is free:
$gf=f$ gives $g\,f(0)=f(0)$ for the nonempty face $f(0)$, so $g=1$ by (ii).

An acyclic carrier for $\partial^\Delta$ is $s_n(f)=\{f(i):i\in\nset{n+1}\}$, a face of $L$ as a
nonempty subset of a face. It satisfies $s_n(gf)=g\,s_n(f)$ and $s_n(d_if)\subseteq s_{n+1}(f)$. Let
$a(p)$ be a vertex of $p$, chosen for every face $p$. If $s_n(f)\subseteq p$, all values of
$(a(p),f)$ lie in $p$, so $(a(p),f)\in\Ord L{n+1}$ and $s_{n+1}(a(p),f)\subseteq p$; and the constant
map with value $a(p)$ is an element of $\Ord L0$ with carrier $\{a(p)\}\subseteq p$. By
\cref{lem:cones}(iv), $s$ is an acyclic carrier.

An acyclic carrier for $\partial^{\mathcal C}$ is $s_n(f)=f(0)$, with $a(p)=p$. It is equivariant, and
$s_n(d_if)=f(\delta_i(0))\subseteq f(0)$ since $f$ is decreasing. If $f(0)\subseteq p$ and $f(0)\ne p$,
then $f(0)\subsetneq p$, so $(p,f)$ is strictly decreasing, and its carrier is $p$. The map $(f(0),f)$
is not strictly decreasing, since its first two entries agree. The chain $(p)\in\ChS L0$ has first
entry $a(p)$ and carrier $p$. By \cref{lem:cones}(v), $s$ is an acyclic carrier.

\Cref{lem:cones}(vi) gives $\bt{\descend\Lambda{\partial^\Delta}}n=
\bt{\descend\Lambda{\partial^{\mathcal C}}}n$, and (i) gives (iii).
\end{proof}

The second application identifies group homology with the homology of the orbits of any free acyclic
complex. Its proof compares the given complex, by \cref{lem:cones}(iv) and (vi), with the bar
resolution of $\Lambda$, the ordered complex of all maps $\nset{n+1}\to\Lambda$, whose orbit complex
under $\Lambda$ is isomorphic to the complex of inhomogeneous chains of \cref{def:betti}.

\begin{proposition}\label{prop:group-homology}
Let $k$ be a field and $G$ a group acting freely on sets $\Xi_n$, $n\in\N$. Let $d$ be a complex with
spaces $\lin k{\Xi_n}$ whose maps are $G$-equivariant, such that $\aug\circ d_0=0$, $\Xi_0$ is
nonempty, every $z\in\lin k{\Xi_0}$ with $\aug(z)=0$ is $d_0c$ for some $c$, and for every $n\in\N$
every $z\in\lin k{\Xi_{n+1}}$ with $d_nz=0$ is $d_{n+1}c$ for some $c$. Then for every subgroup
$\Lambda\le G$ and every $n\in\N$,
\[
\gb n\Lambda k=\bt{\descend\Lambda d}n .
\]
\end{proposition}

%% file: sections/raag.tex
This section collects the facts about right-angled Artin groups used below: a paragraph of elementary
facts, used throughout \cref{sec:faces,sec:salvetti,sec:cubes}, and the residual $p$-finiteness of
the right-angled Artin group of a finite simple graph (\cref{thm:residually-p}), used in
\cref{sec:lifting} to lift residual chains of $\Fr r$ of $p$-power index to residual chains of
$\Asd\sdp\Gamma'$ of $p$-power index.

Throughout, $\Theta$ is a simple graph on a set $W$, with adjacency $u\sim v$, and $\raag\Theta$ is its
right-angled Artin group (\cref{def:raag}). For $U\subseteq W$, $\Theta[U]$ is the induced subgraph on
$U$.

\paragraph{Elementary facts.}\label{lem:raag-basic}
Let $\Theta$ be a simple graph on $W$. The following hold.
\begin{enumerate}[label=(A\arabic*)]
\item For $u,v\in W$ with $u\sim v$ the generators $\ag u$ and $\ag v$ commute, since the relator
  $\ag u\ag v\inv{\ag u}\inv{\ag v}$ is trivial in $\raag\Theta$.
\item Let $H$ be a group and $f\colon W\to H$ a map such that $f(u)$ and $f(v)$ commute for all
  $u,v\in W$ with $u\sim v$. Then the homomorphism from the free group on $W$ to $H$ extending $f$
  maps every relator $\ag u\ag v\inv{\ag u}\inv{\ag v}$, $u\sim v$, to $1$, and there is a homomorphism
  $\varphi\colon\raag\Theta\to H$ with $\varphi(\ag w)=f(w)$ for every $w\in W$. Two homomorphisms
  $\raag\Theta\to H$ that agree on every $\ag w$ are equal, since the $\ag w$ generate $\raag\Theta$.
\item Let $\Theta'$ be a simple graph on $W'$ and $f\colon W\to W'$ a map with $f(u)\sim f(v)$
  whenever $u\sim v$. There is a homomorphism $\raag\Theta\to\raag{\Theta'}$ with
  $\ag w\mapsto\ag{f(w)}$, by (A1) and (A2). The automorphism of $\raag\Theta$ induced by an
  automorphism $\varphi$ of $\Theta$ (\cref{def:raag}) is the homomorphism of this kind for
  $f=\varphi$; it maps $\ag w$ to $\ag{\varphi(w)}$, the identity of $\Theta$ induces the identity, the
  composite $\varphi\psi$ induces the composite of the induced automorphisms, and
  $\varphi\mapsto(\text{induced automorphism})$ is a homomorphism from the automorphism group of
  $\Theta$ to $\Aut\raag\Theta$; each identity holds on the generators and hence by (A2).
\item Let $U\subseteq W$. The homomorphism $\iota_U\colon\raag{\Theta[U]}\to\raag\Theta$ with
  $\ag w\mapsto\ag w$ and the homomorphism $\rho_U\colon\raag\Theta\to\raag{\Theta[U]}$ with
  $\rho_U(\ag w)=\ag w$ for $w\in U$ and $\rho_U(\ag w)=1$ for $w\notin U$ exist, by (A3) for the
  inclusion $U\to W$ and by (A2); $\rho_U\circ\iota_U$ is the identity, as it fixes the generators, and
  so $\iota_U$ is injective. If $U\subseteq U'\subseteq W$, then
  $\iota_U(\raag{\Theta[U]})\subseteq\iota_{U'}(\raag{\Theta[U']})$, since the generators of the
  first group lie in the second.
\item For every $a\in\raag\Theta$ there is a finite set $U\subseteq W$ with
  $a\in\iota_U(\raag{\Theta[U]})$: by induction on a word in the free group representing $a$, taking
  the union of the sets of two factors and using (A4).
\item For $w\in W$ there is a homomorphism $\raag\Theta\to\Z$ with $\ag w\mapsto1$ and
  $\ag u\mapsto0$ for $u\ne w$, by (A2). It maps $\ag w^n$ to $n$, so for every $n\in\Z\setminus\{0\}$,
  $\ag w^n\ne1$; in particular $\ag w^n\ne1$ for every $n\in\N$ with $n>0$.
\end{enumerate}

\subsection{Residual \texorpdfstring{$p$}{p}-finiteness}\label{sec:raag-residual}

\begin{theorem}\label{thm:residually-p}
Let $\Theta$ be a simple graph on a finite set $W$, let $p$ be a prime and let $a\in\raag\Theta$ with
$a\ne1$. There is a normal subgroup $H$ of $\raag\Theta$ such that $\idx{\raag\Theta}H=p^e$ for some
$e\in\N$ and $a\notin H$.
\end{theorem}

This is stated by Toinet \cite[Theorem~6.1]{Toinet2013}.

The finiteness of $W$ is not needed: for a simple graph $\Theta$ on any set $W$, a prime $p$ and
$a\in\raag\Theta$ with $a\ne1$ there is a normal subgroup $H$ of $\raag\Theta$ with
$\idx{\raag\Theta}H=p^e$ for some $e\in\N$ and $a\notin H$. Indeed, by (A5) there are a finite
$U\subseteq W$ and $a'\in\raag{\Theta[U]}$ with $a=\iota_U(a')$, and $a'\ne1$. \Cref{thm:residually-p}
for $\Theta[U]$ and $a'$ gives $H'$, and $H=\inv{\rho_U}(H')$ is normal, has the index of $H'$ because
$\rho_U$ is surjective by (A4), and does not contain $a$, since $\rho_U(a)=a'\notin H'$.

%% file: sections/freegroups.tex
This section collects what is used about free groups: word balls and the spans of the edges of the
Cayley tree that they contain, which control the supports of the fillings of cycles of the cube
complex in \cref{sec:salvetti}, and orbit coordinates for free actions, by which the tree sets of
\cref{def:tree-set} are attached to the vertices of $L$.

Throughout, $W$ is a set and $F(W)$ is the free group on $W$, with the generators $x\in W$. The word
length $\wl g$ and the word balls $\wball cR$ are defined for $F(W)$ exactly as for $\Fr r$ in
\cref{def:word-ball}. In \cref{lem:word-balls}, $k$ is a commutative ring and $\lin kX$ is the
$k$-module of finitely supported functions $X\to k$, with basis $\bas x$, $x\in X$. The \emph{Cayley
boundary} is the $k$-linear map
\[
\partial^{\mathrm{Cay}}\colon\lin k{F(W)\times W}\to\lin k{F(W)},\qquad
\partial^{\mathrm{Cay}}\bas{(g,x)}=\bas{gx}-\bas g,
\]
the boundary map of the Cayley graph of $F(W)$, whose edge $(g,x)$ goes from $g$ to $gx$. For a set
$S\subseteq F(W)$, the \emph{edge span} $\edgespan(S)\subseteq\lin k{F(W)}$ is the image under
$\partial^{\mathrm{Cay}}$ of the submodule of the elements supported on
$\{(g,x)\in F(W)\times W : g\in S,\ gx\in S\}$, that is, the $k$-span of the elements $\bas{gx}-\bas g$
with $g,gx\in S$.

\begin{lemma}\label{lem:word-balls}
Let $a,b,c,t,\gamma\in F(W)$ and $R\in\N$.
\begin{enumerate}[label=(\roman*)]
\item $c\in\wball cR$; $\wl{\inv ab}=\wl{\inv ba}$; $\wl{\inv ac}\le\wl{\inv ab}+\wl{\inv bc}$; and
  $\gamma t\in\wball{\gamma c}R$ if and only if $t\in\wball cR$.
\item If $W$ is finite, then $\wball cR$ is finite.
\item If $S\subseteq F(W)$, $\wball cR\subseteq S$ and $t\in\wball cR$, then
  $\bas t-\bas c\in\edgespan(S)$.
\item Let a group $\Gamma$ act on a set $X$, with the orbit representatives $\orep x$ and the orbit
  coordinates $\oc x$ of \cref{def:orbit-coordinate}. For $x\in X$ and $g\in\Gamma$: $\oc x\,\orep x=x$,
  $\Gamma(gx)=\Gamma x$, and $\inv{\oc x}\,x=\orep x$.
\item Let the action in (iv) be free. If $x\in X$ and $g\in\Gamma$ satisfy $g\,\orep x=x$, then
  $\oc x=g$. Consequently $\oc{hx}=h\,\oc x$ for all $h\in\Gamma$ and $x\in X$, and
  $\oc{o_{\mathrm{out}}}=1$ for every orbit $o\in\lorb\Gamma X$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $\inv cc=1$ has length $0$. Since $\wl{\inv g}=\wl g$ and $\inv{(\inv ab)}=\inv ba$, the second
claim holds. The third is $\wl{gh}\le\wl g+\wl h$ for $g=\inv ab$, $h=\inv bc$. The fourth holds because
$\inv{(\gamma c)}\gamma t=\inv ct$.

(ii) Every $t\in\wball cR$ is $c\bar u$ for the reduced word $u$ of $\inv ct$, which has length at most
$R$; there are finitely many words of length at most $R$ in the finitely many letters $x^{\pm1}$.

(iii) Write $w=(w_0,\dots,w_{m-1})$ for the reduced word of $\inv ct$, with image $\bar w$, so that
$c\bar w=t$ and $m=\wl{\inv ct}\le R$. For every prefix $u$ of $w$ (including the empty prefix and $w$
itself), $\wl{\bar u}$ is at most the length of $u$, hence at most $m\le R$, so
$c\bar u\in\wball cR\subseteq S$. We show by induction on the length of $u$ that
$\bas{c\bar u}-\bas c\in\edgespan(S)$; for $u=w$ this is the claim. For the empty prefix the element
is $0$. For the induction step write $u=u'a$, where $a=x$ or $a=x^{-1}$ with $x\in W$, and put
$g=c\overline{u'}$. By the first step, $g\in S$ and $ga=c\bar u\in S$, and $\bas g-\bas c\in\edgespan(S)$ by
induction. If $a=x$, then $\bas{gx}-\bas g\in\edgespan(S)$, and the sum of the two elements is
$\bas{c\bar u}-\bas c$. If $a=x^{-1}$, then $h=gx^{-1}\in S$ and $hx=g\in S$, so
$\bas g-\bas h\in\edgespan(S)$, and the difference $(\bas g-\bas c)-(\bas g-\bas h)$ is
$\bas{c\bar u}-\bas c$.

(iv) The first identity is the defining property of $\oc x$, and the third follows from it. The orbit of
$gx$ contains $x$.

(v) The element $\inv g\oc x$ fixes $\orep x$, since $\inv g\oc x\,\orep x=\inv gx=\orep x$; by freeness
$\inv g\oc x=1$. For the second claim, $\orep{hx}=\orep x$ by (iv), and $h\oc x\,\orep x=hx$. For the
third, $\orep{o_{\mathrm{out}}}=o_{\mathrm{out}}$ since the orbit of $o_{\mathrm{out}}$ is $o$, and
$1\cdot o_{\mathrm{out}}=o_{\mathrm{out}}$.
\end{proof}

%% file: sections/precubical.tex
This section develops the combinatorics of precubical sets (\cref{def:precubical}) used for the cube
complexes of \cref{sec:cubes,sec:salvetti}: corners and germs and their behaviour under morphisms, the
cellular chain complex, precubical sets defined by labelled cubes in a group, a criterion for
specialness by a labelling of the edges, and local isomorphisms, quotients by free actions,
fundamental groupoids and canonical paths (\cref{prop:covering}). Throughout, $X$ and $Z$ are
precubical sets. For $n\in\N$ and $j\in\nset{n+1}$, $\delta_j\colon\nset n\to\nset{n+1}$ is the
increasing injection omitting $j$, as in \cref{lem:cones}, and for a corner
$\varepsilon\colon\nset{n+1}\to\{0,1\}$ we write $\varepsilon\circ\delta_j$ for the corner with the
entry at $j$ deleted.

A \emph{morphism} $f\colon Z\to X$ consists of maps $f_n\colon Z_n\to X_n$ with
$f_n(\fc ibx)=\fc ib(f_{n+1}x)$ for all $n$, $i\in\nset{n+1}$, $b\in\{0,1\}$ and $x\in Z_{n+1}$. It maps
germs to germs by $f_*(e,b)=(f_1e,b)$. For $x\in X_n$ and $\varepsilon\colon\nset n\to\{0,1\}$ the
\emph{vertex} $\vat(x,\varepsilon)\in X_0$ is defined by recursion: $\vat(x,\varepsilon)=x$ for $n=0$,
and $\vat(x,\varepsilon)=\vat\bigl(\fc0{\varepsilon_0}x,(\varepsilon_1,\dots,\varepsilon_n)\bigr)$ for
$x\in X_{n+1}$; thus $\vat(x,\varepsilon)=\fc0{\varepsilon_{n-1}}\cdots\fc0{\varepsilon_0}x$.
The \emph{cellular chains} of $X$ over a field $k$ carry the boundary
\[
\partial^X_n\colon\lin k{X_{n+1}}\to\lin k{X_n},\qquad
\partial^X_n\bas x=\sum_{i\in\nset{n+1}}(-1)^i\bigl(\bas{\fc i1x}-\bas{\fc i0x}\bigr).
\]
For $b\in\{0,1\}$ and an element $u$ of a group we write $u^{[b]}$ for $u$ if $b=1$ and for $1$ if
$b=0$. Let $P$ be a group, $D$ a set, $\gen\colon D\to P$ a map, and for every $n\in\N$ let
$\mathrm{Cube}_n$ be a set of pairs $(p,\kappa)$ with $p\in P$ and $\kappa\colon\nset n\to D$, such that
\begin{enumerate}[label=(\alph*)]
\item $(p\,\gen(\kappa_j)^{[b]},\kappa\circ\delta_j)\in\mathrm{Cube}_n$ for all $(p,\kappa)\in\mathrm{Cube}_{n+1}$,
  $j\in\nset{n+1}$ and $b\in\{0,1\}$, and
\item $\gen(\kappa_j)$ and $\gen(\kappa_{j'})$ commute for all $(p,\kappa)\in\mathrm{Cube}_n$ and
  $j,j'\in\nset n$.
\end{enumerate}

\paragraph{Corners, chains and cubical Cayley complexes.} The following facts hold for every $n\in\N$.
\begin{enumerate}[label=(P\arabic*)]
\item For $i\in\nset{n+1}$, $a,b\in\{0,1\}$ and $x\in X_{n+2}$,
  $\fc0a(\fc{i+1}bx)=\fc ib(\fc0ax)$.
\item For $x\in X_{n+1}$, a corner $\varepsilon\colon\nset{n+1}\to\{0,1\}$ and $j\in\nset{n+1}$,
  $\vat(\fc j{\varepsilon_j}x,\varepsilon\circ\delta_j)=\vat(x,\varepsilon)$.
\item For $x\in X_{n+1}$, a corner $\varepsilon$ and $i\in\nset{n+1}$,
  $\gv(\germ(x,\varepsilon,i))=\vat(x,\varepsilon)$; in particular all germs of $x$ at $\varepsilon$ have
  the same vertex.
\item Let $f\colon Z\to X$ be a morphism. Then $f_0(\vat(x,\varepsilon))=\vat(f_nx,\varepsilon)$ for
  $x\in Z_n$; $f_1(\edgeat(x,\varepsilon,i))=\edgeat(f_{n+1}x,\varepsilon,i)$ and
  $f_*\germ(x,\varepsilon,i)=\germ(f_{n+1}x,\varepsilon,i)$ for $x\in Z_{n+1}$; $\gv(f_*g)=f_0(\gv(g))$
  for every germ $g$; and $\germ(f_{n+1}x,\varepsilon)=f_*\bigl(\germ(x,\varepsilon)\bigr)$.
\item $\partial^X$ is a complex, and $\aug(\partial^X_0v)=0$ for every $v\in\lin k{X_1}$.
\item Let a group $G$ act on every $X_n$ such that $\fc ib(gx)=g\,\fc ibx$ for all $n$, $i$, $b$, $g$
  and $x\in X_{n+1}$. Then every $\partial^X_n$ is $G$-equivariant.
\item The sets $\mathrm{Cube}_n$ with the face maps
  $\fc jb(p,\kappa)=(p\,\gen(\kappa_j)^{[b]},\kappa\circ\delta_j)$ form a precubical set, the
  \emph{cubical Cayley complex}. For a cube $x=(p,\kappa)$ and a corner $\varepsilon$, the vertex
  $\vat(x,\varepsilon)$ has first entry
  $p\,\gen(\kappa_0)^{[\varepsilon_0]}\gen(\kappa_1)^{[\varepsilon_1]}\cdots\gen(\kappa_{n-1})^{[\varepsilon_{n-1}]}$;
  if $x\in\mathrm{Cube}_{n+1}$, the edge $\edgeat(x,\varepsilon,i)$ has label $\kappa_i$, that is, its
  second entry is the map $\nset1\to D$ with value $\kappa_i$, and its first entry is the first entry of
  $\vat(x,\varepsilon)$ multiplied on the right by $\bigl(\gen(\kappa_i)^{[\varepsilon_i]}\bigr)^{-1}$.
\end{enumerate}
(P1) is the identity of \cref{def:precubical} with $0\le i$, and (P2) follows from (P1) by induction on
$n$. (P3) follows by induction on $n$ from \cref{def:germ}, the case $i\le n$ by (P2) with $j=n+1$, and
(P4) by induction from the recursions and $f\circ\fc ib=\fc ib\circ f$. In $\partial^X_n\partial^X_{n+1}\bas x$
the map $((i,a),(j,b))\mapsto((j,b),(i+1,a))$ pairs the terms with $j\le i$ with those with $j>i$;
paired terms have equal faces by \cref{def:precubical} and opposite signs, which gives (P5), and
$\aug(\partial^X_0\bas x)=1-1=0$. (P6) holds on basis vectors, and (D1) of \cref{sec:carriers}
applies. In (P7) the face maps are well defined by (a); in the identities of \cref{def:precubical} the
first entries differ by the order of two factors that commute by (b), and the second entries agree by
\cref{lem:cones}(i); the formulas for the vertex and the label follow by induction on $n$ from the
recursions, and that for the first entry of the edge from (P3).

A morphism $f\colon Z\to X$ is a \emph{local isomorphism} if for every $z\in Z_0$, $n\in\N$,
$y\in X_{n+1}$ and corner $\varepsilon$ with $\vat(y,\varepsilon)=f_0(z)$ there is exactly one
$x\in Z_{n+1}$ with $\vat(x,\varepsilon)=z$ and $f_{n+1}(x)=y$. Let a group $G$ act on every $Z_n$. The
action \emph{commutes with faces} if $\fc ib(gx)=g\,\fc ibx$ for all $n$, $i\in\nset{n+1}$,
$b\in\{0,1\}$, $g\in G$ and $x\in Z_{n+1}$. Then the orbit sets $\lorb G{Z_n}$ with the induced face
maps $\fc ib(Gx)=G\,\fc ibx$ form a precubical set $\lorb GZ$, the \emph{quotient}, and the maps
$q_n\colon Z_n\to\lorb G{Z_n}$, $x\mapsto Gx$, form a morphism $q\colon Z\to\lorb GZ$, the
\emph{quotient map}.

\begin{lemma}\label{lem:labelling}
Let $X$ be a precubical set, $\Theta$ a set and $\ell\colon X_1\to\Theta$ a map, and consider the
conditions
\begin{enumerate}[label=(h\arabic*)]
\item $\ell(\fc i0x)=\ell(\fc i1x)$ for every square $x$ and $i\in\{0,1\}$;
\item $\ell(\fc10x)\ne\ell(\fc00x)$ for every square $x$;
\item for all edges $e,f$ and $b\in\{0,1\}$, if $\fc0be=\fc0bf$ and $\ell(e)=\ell(f)$, then $e=f$;
\item for all edges $e,f$, $b,c\in\{0,1\}$ with $\fc0be=\fc0cf$ and $(e,b)\ne(f,c)$, and every square $x$
  with $\ell(\fc10x)=\ell(e)$ and $\ell(\fc00x)=\ell(f)$, there are a square $y$ and a corner
  $\varepsilon$ of $y$ with $\germ(y,\varepsilon)=\{(e,b),(f,c)\}$.
\end{enumerate}
If (h1) holds, then $\ell(e)=\ell(f)$ for all parallel edges $e\Par f$. If $X$ is nonpositively curved
and (h1)--(h4) hold, then $X$ is special.
\end{lemma}

\begin{proof}
By (h1), $\ell$ takes the same value on opposite edges; since parallelism is the equivalence relation
generated by being opposite, $\ell$ is constant on parallelism classes. Now (S1) follows from (h2):
parallel edges $\fc10x\Par\fc00x$ would have equal labels. (S2) follows from (h3), since $e\Par f$
gives $\ell(e)=\ell(f)$. (S3) follows from (h4), since $\fc10x\Par e$ and $\fc00x\Par f$ give
$\ell(\fc10x)=\ell(e)$ and $\ell(\fc00x)=\ell(f)$.
\end{proof}

We turn to fundamental groupoids (\cref{def:fundamental-group}). Composition in groupoids is written in
diagrammatic order, $\alpha\beta$ being $\alpha$ followed by $\beta$, and for an edge $e$ of $X$ we write
$\bas e\colon\fc00e\to\fc01e$ also for its class in $\fgd X$. Endpoints that agree by the identities of
\cref{def:precubical} are identified without comment. A group $G$ is regarded as a groupoid with
one object, in which the composite of $\alpha$ followed by $\beta$ is the product $\beta\alpha$. The
precubical set $X$ is \emph{simply connected} if every morphism $v\to v$ of $\fgd X$, $v\in X_0$, is the
identity.

\begin{proposition}\label{prop:covering}
\begin{enumerate}[label=(\roman*)]
\item Let $f\colon Z\to X$ be a local isomorphism and $z\in Z_0$. If $g_1,g_2$ are germs of $Z$ with
  $\gv(g_1)=\gv(g_2)=z$ and $f_*g_1=f_*g_2$, then $g_1=g_2$. Every germ $g$ of $X$ with
  $\gv(g)=f_0(z)$ is $f_*g'$ for a germ $g'$ of $Z$ with $\gv(g')=z$.
\item If $f\colon Z\to X$ is a local isomorphism, $f_0$ is surjective and $Z$ is nonpositively curved,
  then $X$ is nonpositively curved.
\item Let $G$ act on every $Z_n$, commuting with faces. Then $\vat(gx,\varepsilon)=g\,\vat(x,\varepsilon)$
  for $g\in G$, $x\in Z_n$ and every $\varepsilon$. If $G$ acts freely on $Z_0$, then it acts freely on
  every $Z_n$, and the quotient map $q\colon Z\to\lorb GZ$ is a local isomorphism.
\item Let $G$ act on every $Z_n$, commuting with faces. If every $\lorb G{Z_n}$ is finite and there is
  $d\in\N$ with $Z_n=\emptyset$ for $n>d$, then $\lorb GZ$ is compact. If $Z$ has dimension $d$, then
  $\lorb GZ$ has dimension $d$.
\item Every morphism of $\fgd X$ is a composite of morphisms $\bas e$, inverses $\inv{\bas e}$ of such
  morphisms, and identities.
\item Let $\mathcal D$ be a groupoid, $\varphi$ a map from $X_0$ to the objects of $\mathcal D$, and
  $\psi(e)\colon\varphi(\fc00e)\to\varphi(\fc01e)$ morphisms of $\mathcal D$, one for each edge $e$, such
  that $\psi(\fc10y)\psi(\fc01y)=\psi(\fc00y)\psi(\fc11y)$ for every square $y$. Then there is a functor
  $\Psi\colon\fgd X\to\mathcal D$ with $\Psi(v)=\varphi(v)$ and $\Psi\bas e=\psi(e)$.
\item A morphism $f\colon Z\to X$ induces a functor $f_*\colon\fgd Z\to\fgd X$ with $f_*(v)=f_0(v)$ and
  $f_*\bas e=\bas{f_1e}$.
\item Let a group $G$ act on every $Z_n$, commuting with faces, and let $q\colon Z\to\lorb GZ$ be the
  quotient map. For every morphism $m\colon a\to b$ of $\fgd{\lorb GZ}$ and every $z\in Z_0$ with $Gz=a$
  there are $z'\in Z_0$ with $Gz'=b$ and a morphism $m'\colon z\to z'$ of $\fgd Z$ with $q_*m'=m$. If
  $Z$ is connected, then $\lorb GZ$ is connected.
\item Let a group $G$ act on every $Z_n$, commuting with faces and freely on $Z_0$. If $Z$ is connected
  and simply connected, then $G$ is isomorphic to $\pio{\lorb GZ}v$ for every vertex $v$ of $\lorb GZ$.
\item Let $\mathcal C$ be a groupoid, $P$ a group, $D$ a set and $\gen\colon D\to P$ a map, and let
  $\overline{\gen}\colon F(D)\to P$ be the homomorphism with $\overline{\gen}(d)=\gen(d)$. Let $E$ be a
  relation on $D$, let $o$ be a map from $P$ to the objects of $\mathcal C$, and let
  $\mathrm{st}(p,d)\colon o(p)\to o(p\gen(d))$ be morphisms of $\mathcal C$ for $p\in P$ and $d\in D$.
  Assume that
  \begin{enumerate}[label=(\alph*)]
  \item $\overline{\gen}$ is surjective;
  \item $\gen(u)\gen(v)=\gen(v)\gen(u)$ whenever $E(u,v)$;
  \item every $w\in F(D)$ with $\overline{\gen}(w)=1$ lies in the normal subgroup of $F(D)$ generated by
    the elements $uv\inv u\inv v$ with $E(u,v)$;
  \item $\mathrm{st}(p,u)\,\mathrm{st}(p\gen(u),v)=\mathrm{st}(p,v)\,\mathrm{st}(p\gen(v),u)$ for all
    $p\in P$ and $u,v\in D$ with $E(u,v)$, where the targets $o(p\gen(u)\gen(v))$ and
    $o(p\gen(v)\gen(u))$ are identified by (b).
  \end{enumerate}
  Then there are morphisms $c(p)\colon o(1)\to o(p)$, $p\in P$, with
  $c(p\gen(d))=c(p)\,\mathrm{st}(p,d)$ for all $p\in P$ and $d\in D$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) A germ $(e,b)$ with vertex $z$ is the edge $e$ with the corner $(b)$ and $\vat(e,(b))=z$, so (i) is
the uniqueness and the existence of the lift of an edge at $z$ that the definition of a local
isomorphism gives, together with (P4).

(ii) For $y\in X_{n+1}$ and a corner $\varepsilon$ choose $z\in Z_0$ over $\vat(y,\varepsilon)$ and
the lift $x$ of $y$ with $\vat(x,\varepsilon)=z$. By (P3), (P4) and (i), the germs of $x$ at
$\varepsilon$ are the unique lifts at $z$ of the germs of $y$ at $\varepsilon$. Hence (N1) for $X$
follows from (N1) for $Z$; (N2) for $X$ follows from (N2) for $Z$, since two cubes of $X$ with equal germ
sets have the same vertex by (P3) and can be lifted at one $z$; and for (N3) the set $s$ of germs of $X$ lifts to a set
$\tilde s$ of germs at $z$ whose pairs are germ sets of squares at $z$, the lifts of the squares of the
hypothesis; (N3) for $Z$ and (P4) give a cube with germ set $s$.

(iii) The first claim follows by induction on $n$ from the recursion for $\vat$. A cube fixed by $g$
has a vertex fixed by $g$, so freeness on $Z_0$ gives freeness on $Z_n$. If $\vat(Gy,\varepsilon)=Gz$,
then $gz=\vat(y,\varepsilon)$ for some $g\in G$ by (P4), and $\inv gy$ is the lift of $Gy$ at $z$; it is
unique by freeness on $Z_0$. (iv) The orbit set of the empty set is empty and that of a nonempty set
is nonempty.

(v), (vi) and (vii) are the description of the free groupoid by its arrows and its universal property:
the functor from the free groupoid given by $\psi$ identifies the two morphisms of the square relation,
by the hypothesis of (vi), so it factors through $\fgd X$; and (vii) is (vi) with $\psi(e)=\bas{f_1e}$,
whose hypothesis is the square relation for $f_2y$. (viii) By (v) it suffices to lift edges, their
inverses, identities and composites; an edge $\bar e$ of $\lorb GZ$ with $\fc00\bar e=Gz$ lifts to the
translate $e$ of $\bar e_{\mathrm{out}}$ with $\fc00e=z$, and connectedness passes to the quotient by
$q_*$.

(ix) Let $\oc z\in G$ be the orbit coordinate of $z\in Z_0$ for the free action of $G$ on $Z_0$, so
that $\oc{hz}=h\oc z$ and $\oc{o_{\mathrm{out}}}=1$ by \cref{lem:word-balls}(v). For an edge $e$ of $Z$
the element $\inv{\oc{\fc01e}}\oc{\fc00e}$ depends only on the orbit $Ge$, and these elements satisfy the
hypothesis of (vi) for the one-object groupoid $G$, since for a square $y$ both sides telescope to
$\inv{\oc{\fc01\fc01y}}\oc{\fc00\fc00y}$. The resulting functor $\Phi\colon\fgd{\lorb GZ}\to G$ satisfies
$\Phi(q_*m)=\inv{\oc b}\oc a$ for every morphism $m\colon a\to b$ of $\fgd Z$, by (v), and on the loops
at $v$ it is a homomorphism, by the convention for products in $\pio{\lorb GZ}v$. A loop $\alpha$ with
$\Phi(\alpha)=1$ lifts by (viii) to a morphism from $v_{\mathrm{out}}$ to a vertex $z'$ with $\oc{z'}=1$,
that is, to a loop at $v_{\mathrm{out}}$, which is the identity because $Z$ is simply connected; and for
$g\in G$ a morphism $v_{\mathrm{out}}\to\inv gv_{\mathrm{out}}$, which exists because $Z$ is connected,
is mapped by $q_*$ to a loop with image $g$.

(x) By (a), composing the morphisms $\mathrm{st}$ and their inverses along a word gives morphisms
$r(p)\colon o(1)\to o(p)$. Put $h(p,d)=r(p)\,\mathrm{st}(p,d)\,\inv{r(p\gen(d))}$. The maps
$\sigma_d(p,m)=(p\gen(d),m\,h(p,d))$ are bijections of $P\times\mathrm{End}(o(1))$ and define a right
action of $F(D)$, under which $(p,m)\cdot w$ has first coordinate $p\,\overline{\gen}(w)$. By (b) and (d),
$\sigma_u\sigma_v=\sigma_v\sigma_u$ whenever $E(u,v)$, so by (c) every $w$ with $\overline{\gen}(w)=1$
acts trivially. Hence $\varphi(p)=(1,\mathrm{id})\cdot w_0(p)$, for any $w_0(p)$ with
$\overline{\gen}(w_0(p))=p$, satisfies $\varphi(p\gen(d))=\sigma_d(\varphi(p))$, and with $m(p)$ the
second coordinate of $\varphi(p)$ the morphisms $c(p)=m(p)\,r(p)$ satisfy
$c(p\gen(d))=m(p)\,h(p,d)\,r(p\gen(d))=c(p)\,\mathrm{st}(p,d)$.
\end{proof}

%% file: sections/faces.tex
This section studies the action of $\Fr r$ on the faces of $L$ and on $\Asd$. It provides three
ingredients of the later sections: the quotient graphs $\qgr\Lambda$ and the epimorphisms
$\qmap\Lambda\colon\Asd\to\raag{\qgr\Lambda}$, through which \cref{sec:lifting} lifts residual chains
of $\Fr r$ to $G$ (\cref{sec:faces-quotient} and \cref{lem:separation}); the tree sets $\tree Rs$, which
give the cubes of $\Cub R$ their support in $\Fr r$ (\cref{sec:faces-trees} and
\cref{lem:tree-diameter}); and the constant $\Rz$ of \cref{lem:R0}.

Throughout, $\Fr r$ acts on a set $V$ and $L$ is an $\Fr r$-invariant
simplicial complex on $V$ (\cref{def:simplicial-complex}). For $\gamma\in\Fr r$ and a face $s$ we write
$\gamma s$ for the face $\{\gamma v:v\in s\}$; further hypotheses, among (H1), (H2), (H3) of
\cref{def:simplicial-complex}, are named in each statement.

\paragraph{The action on faces.}\label{lem:face-action}
The following hold.
\begin{enumerate}[label=(E\arabic*)]
\item $1s=s$ and $(\gamma\delta)s=\gamma(\delta s)$ for all faces $s$ and $\gamma,\delta\in\Fr r$.
  For $\gamma\in\Fr r$ and faces $s,t$, $\gamma s\sim\gamma t$ in $\sdg L$ if and only if $s\sim t$,
  since translation by $\gamma$ preserves and reflects strict inclusion; and $s\not\sim\gamma s$ for
  every face $s$, since $\card{\gamma s}=\card s$.
\item The homomorphism of \cref{def:subdivision-graph} satisfies $\gamma\cdot\ag s=\ag{\gamma s}$ for
  $\gamma\in\Fr r$ and every face $s$, by (A3) of \cref{sec:raag}.
\item Assume (H1). For every face $s$ the map $\Fr r\to\faces L$, $\gamma\mapsto\gamma s$, is
  injective: if $\gamma s=\delta s$, then $\inv\delta\gamma$ fixes the nonempty finite set $s$, and
  \cref{prop:ordered-subdivision}(ii) gives $\inv\delta\gamma=1$, since $\Fr r$ is torsion-free and the
  action is free.
\end{enumerate}

\subsection{Quotient graphs}\label{sec:faces-quotient}

Let $\Lambda\le\Fr r$. Two faces $s,t$ are \emph{$\Lambda$-equivalent} if $t=\gamma s$ for some
$\gamma\in\Lambda$; by (E1) of \cref{sec:faces} this is an equivalence relation, and we write
$\lorb\Lambda{\faces L}$ for the set of classes and $\Lambda s$ for the class of $s$. The
\emph{quotient graph} $\qgr\Lambda$ is the simple graph on $\lorb\Lambda{\faces L}$ in which $x\sim y$
if and only if $x\ne y$ and there are faces $s,t$ with $\Lambda s=x$, $\Lambda t=y$ and $s\sim t$ in
$\sdg L$. The following hold.\label{lem:quotient-graph}\label{lem:face-orbits}
\begin{enumerate}[label=(Q\arabic*)]
\item If $s\sim t$ in $\sdg L$, then $\Lambda s\ne\Lambda t$, by (E1). There is a homomorphism
  $\qmap\Lambda\colon\Asd\to\raag{\qgr\Lambda}$ with $\qmap\Lambda(\ag s)=\ag{\Lambda s}$ for every face
  $s$, by (A3) of \cref{sec:raag}, and it is surjective, as its image contains every generator.
\item Let $\Lambda$ be normal in $\Fr r$. For $\gamma\in\Fr r$ the map $\Lambda s\mapsto\Lambda(\gamma
  s)$ on $\lorb\Lambda{\faces L}$ is well defined, since $\gamma\delta\inv\gamma\in\Lambda$ for
  $\delta\in\Lambda$; we denote it by $x\mapsto\gamma x$. Then $(\gamma\delta)x=\gamma(\delta x)$,
  $1x=x$, $\gamma x=x$ for $\gamma\in\Lambda$, and $x\sim y$ in $\qgr\Lambda$ implies
  $\gamma x\sim\gamma y$, by (E1) on representatives.
\item Let $\Lambda$ be normal in $\Fr r$. For $\gamma\in\Fr r$ there is a homomorphism
  $\alpha_\gamma\colon\raag{\qgr\Lambda}\to\raag{\qgr\Lambda}$ with $\alpha_\gamma(\ag x)=\ag{\gamma x}$.
  For $\gamma,\delta\in\Fr r$ and $b\in\raag{\qgr\Lambda}$, $\alpha_{\gamma\delta}(b)=
  \alpha_\gamma(\alpha_\delta(b))$, and $\alpha_\gamma(b)=b$ if $\gamma\in\Lambda$; and
  $\alpha_\gamma(\qmap\Lambda(a))=\qmap\Lambda(\gamma\cdot a)$ for every $a\in\Asd$. These follow from
  (Q2), (E2) and (A3) of \cref{sec:raag}, each identity holding on generators and hence by (A2).
\item Assume (H2) and (H3), and let $\Lambda$ be a normal subgroup of finite index of $\Fr r$. Then
  $\lorb\Lambda{\faces L}$ is finite: if $\mathcal F_0$ is the finite set of faces that contain the
  chosen representative of some orbit of $V$, the map $(\Fr r/\Lambda)\times\mathcal F_0\to
  \lorb\Lambda{\faces L}$, $(q,s)\mapsto\Lambda(q_{\mathrm{out}}s)$, is surjective, since every face $s$
  with $v\in s$ equals $\oc v(\inv{\oc v}s)$ with $\inv{\oc v}s\in\mathcal F_0$
  (\cref{def:orbit-coordinate}) and $\Lambda$ is normal.
\end{enumerate}

\begin{lemma}\label{lem:separation}
Assume (H3).
\begin{enumerate}[label=(\roman*)]
\item For every face $s$ the set of faces $t$ with $t=s$ or $s\sim t$ is finite.
\item Assume (H1). For every finite set $U$ of faces, the set of $\gamma\in\Fr r$ for which there are $s,t\in U$
  with $\gamma t=s$ or $s\sim\gamma t$ is finite.
\item Assume (H1). For every $a\in\Asd$ with $a\ne1$ there is a finite set $B\subseteq\Fr r$ such that
  $\qmap\Lambda(a)\ne1$ for every subgroup $\Lambda\le\Fr r$ with the property that every
  $\gamma\in B\cap\Lambda$ equals $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $v\in s$. A face $t$ with $t=s$ or $t\subsetneq s$ is a subset of $s$, and there are finitely
many such; a face $t$ with $s\subsetneq t$ contains $v$, and there are finitely many such by (H3).

(ii) The set is the union over $s,t\in U$ of the preimages of the set of (i) for $s$ under the maps
$\gamma\mapsto\gamma t$, which are injective by (E3) of \cref{sec:faces}; a finite union of finite
sets.

(iii) By (A5) of \cref{sec:raag} there are a finite set $U$ of faces and $a'\in\raag{\sdg L[U]}$ with
$a=\iota_U(a')$. Let $B$ be the finite set of (ii) for $U$, and let $\Lambda$ be as in the statement.
Then every $\gamma\in\Lambda$ for which there are $s,t\in U$ with $\gamma t=s$ or $s\sim\gamma t$ is
$1$. Consequently, for $s,t\in U$:
\begin{itemize}
\item if $\Lambda t=\Lambda s$, then $t=s$: write $s=\gamma t$ with $\gamma\in\Lambda$; then
  $\gamma=1$;
\item if $\Lambda s\sim\Lambda t$ in $\qgr\Lambda$, then $s\sim t$: by definition there are faces
  $\gamma s$, $\delta t$ with $\gamma,\delta\in\Lambda$ and $\gamma s\sim\delta t$; applying
  $\inv\gamma$ ((E1) of \cref{sec:faces}) gives $s\sim(\inv\gamma\delta)t$, so $\inv\gamma\delta=1$ and
  $s\sim t$.
\end{itemize}
Define $\rho\colon\raag{\qgr\Lambda}\to\raag{\sdg L[U]}$ on generators by $\rho(\ag x)=\ag{s_x}$ if
$x=\Lambda s$ for some $s\in U$, where $s_x\in U$ is the element chosen with $\Lambda s_x=x$, and
$\rho(\ag x)=1$ otherwise. It is a homomorphism by (A2) of \cref{sec:raag}: if $x\sim y$ and both
lie in the image of $U$, then $s_x\sim s_y$ by the second item and the generators commute by
(A1); otherwise one of the values is $1$. For $u\in U$,
$\rho(\qmap\Lambda(\iota_U(\ag u)))=\rho(\ag{\Lambda u})=\ag{s_{\Lambda u}}=\ag u$, by the first item,
since $\Lambda s_{\Lambda u}=\Lambda u$. So $\rho\circ\qmap\Lambda\circ\iota_U$ is the identity by
(A2). If $\qmap\Lambda(a)=1$, then $a'=\rho(\qmap\Lambda(\iota_U(a')))=1$ and
$a=\iota_U(1)=1$, a contradiction.
\end{proof}

\subsection{Tree sets}\label{sec:faces-trees}

\begin{definition}\label{def:tree-set}
Let $\Fr r$ act on $V$ and let $\oc v$, $v\in V$, be the orbit coordinates of this action
(\cref{def:orbit-coordinate}). For $R\in\N$ and a finite set $s\subseteq V$ the \emph{tree set} is
\[
\tree Rs=\bigcup_{v\in s}\wball{\oc v}R\subseteq\Fr r .
\]
For a simplicial complex $L$ on $V$ and $\Rz\in\N$ we say that $\Rz$ \emph{bounds the edge lengths} of
$L$ if $\wl{\inv{\oc u}\oc w}\le\Rz$ for every face $s$ of $L$ and all $u,w\in s$.
\end{definition}

The facts on orbit coordinates and word balls used below are those of \cref{lem:word-balls}. Let
$R\in\N$. The tree sets have the following properties.\label{lem:tree-sets}
\begin{enumerate}[label=(W\arabic*)]
\item For finite sets $s\subseteq s'\subseteq V$, $\tree Rs\subseteq\tree R{s'}$. For a finite set
  $s\subseteq V$ and $v\in s$, $\wball{\oc v}R\subseteq\tree Rs$ and $\oc v\in\tree Rs$. These are
  immediate from the definition.
\item Assume (H1). For $\gamma,t\in\Fr r$ and a finite set $s\subseteq V$, $\gamma t\in\tree R{\gamma
  s}$ if and only if $t\in\tree Rs$, since $\oc{\gamma w}=\gamma\,\oc w$ for $w\in V$ and left
  translation by $\gamma$ maps $\wball cR$ onto $\wball{\gamma c}R$.
\item Assume (H2) and (H3). For every $t\in\Fr r$ the set of faces $s$ of $L$ with $t\in\tree Rs$ is
  finite: if $t\in\wball{\oc v}R$ with $v\in s$, then $\oc v\in\wball tR$ and $v=\oc v\,\orep v$, so $s$ contains one of the
  elements $\gamma\,o_{\mathrm{out}}$ with $\gamma\in\wball tR$ and $o\in\lorb{\Fr r}V$, finitely many
  by (H2), and each of them lies in finitely many faces by (H3).
\end{enumerate}

\begin{lemma}\label{lem:R0}
Assume (H1), (H2) and (H3). There is $\Rz\in\N$ that bounds the edge lengths of $L$
(\cref{def:tree-set}): $\wl{\inv{\oc u}\oc w}\le\Rz$ for every face $s$ of $L$ and all $u,w\in s$.
\end{lemma}

\begin{proof}
Let $\Phi\subseteq V$ be the union, over the orbits $o\in\lorb{\Fr r}V$ and the faces $s$ containing
$o_{\mathrm{out}}$, of the faces $s$. It is finite by (H2) and (H3). Put $\Rz=\max_{w\in\Phi}\wl{\oc
w}$, with $\Rz=0$ if $\Phi$ is empty. Let $s$ be a face and $u,w\in s$, and let $\gamma=\inv{\oc u}$.
Then $\gamma u=\orep u$, so the face $\gamma s$, a face by invariance, contains the chosen representative
of the orbit of $u$, and $\gamma w\in\gamma s\subseteq\Phi$. By (H1), $\oc{\gamma w}=\gamma\,\oc
w=\inv{\oc u}\oc w$, and therefore $\wl{\inv{\oc u}\oc w}=\wl{\oc{\gamma w}}\le\Rz$.
\end{proof}

\begin{lemma}\label{lem:tree-diameter}
Let $\Rz\in\N$ bound the edge lengths of $L$, let $R\in\N$ and let $s$ be a face of $L$.
\begin{enumerate}[label=(\roman*)]
\item For all $t,t'\in\tree Rs$, $\wl{\inv tt'}\le2R+\Rz$.
\item Assume $\Rz\le R$, let $k$ be a commutative ring and $v_0\in s$. For every $t\in\tree Rs$,
  $\bas t-\bas{\oc{v_0}}\in\edgespan(\tree Rs)$, the edge span over $k$ of \cref{sec:free}.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $t\in\wball{\oc v}R$ and $t'\in\wball{\oc{v'}}R$ with $v,v'\in s$. By the triangle
inequality and the symmetry $\wl{\inv ab}=\wl{\inv ba}$ of \cref{lem:word-balls}(i),
\[
\wl{\inv tt'}\le\wl{\inv t\oc v}+\wl{\inv{\oc v}\oc{v'}}+\wl{\inv{\oc{v'}}t'}\le R+\Rz+R .
\]

(ii) Let $t\in\wball{\oc v}R$ with $v\in s$. Since $\wball{\oc v}R\subseteq\tree Rs$ by (W1) of
\cref{sec:faces-trees}, \cref{lem:word-balls}(iii) gives $\bas t-\bas{\oc v}\in\edgespan(\tree Rs)$. Further
$\wl{\inv{\oc{v_0}}\oc v}\le\Rz\le R$, so $\oc v\in\wball{\oc{v_0}}R\subseteq\tree Rs$, and
\cref{lem:word-balls}(iii) gives $\bas{\oc v}-\bas{\oc{v_0}}\in\edgespan(\tree Rs)$. The sum of the two
elements is $\bas t-\bas{\oc{v_0}}$.
\end{proof}

%% file: sections/cubes.tex
This section constructs, for a free action of $\Fr r$ on $V$ and an invariant simplicial complex $L$
on $V$, the cube complex $\Cub R$ on which $G=\Asd\sdp\Gamma'$ acts, and proves the properties of
its quotient $\Xq R{\Gamma'}=\lorb G{\Cub R}$ that enter clause (1) of \cref{thm:special}:
nonpositive curvature (\cref{prop:npc,cor:quotient}), compactness and dimension
(\cref{prop:finiteness,cor:quotient}), connectedness and the fundamental group (\cref{prop:pi1}) and
specialness (\cref{prop:special}). The comparison of the cellular chains of $\Cub R$ with those of the
Salvetti cover is made in \cref{sec:salvetti}: the collapse onto the horizontal cubes is a surjective
chain map with exact kernel (\cref{prop:cube-acyclic}), and for normal subgroups of finite index the
descended collapse preserves the Betti numbers in degrees at least three
(\cref{prop:subgroup-homology}).

Throughout the section $r\in\N$, $V$ is a set with an action of $F=\Fr r$, and $L$ is a simplicial
complex on $V$ (\cref{def:simplicial-complex}); we write $A=\Asd$ for the right-angled Artin group of
its subdivision graph (\cref{def:subdivision-graph}) and $x_0,\dots,x_{r-1}$ for the letters of $F$.
The orbit coordinates $\oc v\in F$, $v\in V$, are those of \cref{def:orbit-coordinate}, the tree sets
$\tree Rs$ those of \cref{def:tree-set}. For $n\in\N$ and $j\in\nset{n+1}$, $\delta_j\colon\nset
n\to\nset{n+1}$ is the increasing injection that omits $j$, and for an element $g$ of a group and
$b\in\{0,1\}$ we write $g^b$ for $1$ if $b=0$ and for $g$ if $b=1$. Further hypotheses (invariance of
$L$ and (H1) to (H3) of \cref{def:simplicial-complex}) are named in each statement.

\subsection{The cube complex}\label{sec:cubes-complex}

\begin{definition}\label{def:cube-complex}
Let $D=\faces L\sqcup\{x_0,\dots,x_{r-1}\}$ be the disjoint union of the set of faces of $L$ and the set
of letters of $F$; its elements are the \emph{labels}. The relation $\prec$ on $D$ is defined by
$s\prec s'$ if and only if $s'\subsetneq s$, for faces $s,s'$; $s\prec x_i$ for every face $s$ and every
$i$; and $x_i\prec d$ for no $i$ and no $d\in D$. The map $\gen\colon D\to A\times F$ is
$\gen(s)=(\ag s,1)$ for a face $s$ and $\gen(x_i)=(1,x_i)$. For $R,n\in\N$, a pair
$(p,\kappa)$ with $p=(a,t)\in A\times F$ and $\kappa\colon\nset n\to D$ is an \emph{$n$-cube of level
$R$} if
\begin{enumerate}[label=(\alph*)]
\item $\kappa_j\prec\kappa_{j'}$ for all $j<j'$ in $\nset n$, and
\item for every $j\in\nset n$ such that $\kappa_j=s$ is a face, $t\in\tree Rs$, and $tx_i\in\tree Rs$
  for every $j'\in\nset n$ and $i$ with $\kappa_{j'}=x_i$.
\end{enumerate}
The cube complex $\Cub R$ is the precubical set whose $n$-cubes are the $n$-cubes of level $R$ and
whose face maps are
\[
\fc jb(p,\kappa)=\bigl(p\cdot\gen(\kappa_j)^b,\ \kappa\circ\delta_j\bigr)\qquad
(j\in\nset{n+1},\ b\in\{0,1\}).
\]
\end{definition}

Condition (a) says that the labels of a cube are a strictly decreasing chain of faces followed by at
most one letter. In particular no label is preceded by itself, and if $\kappa_j=x_i$ and
$\kappa_{j'}=x_{i'}$, then $j=j'$, since $j<j'$ or $j'<j$ would give $x_i\prec x_{i'}$ or
$x_{i'}\prec x_i$. The vertices of $\Cub R$ are all pairs $(a,t)\in A\times F$; the edges are the
\emph{vertical} edges $((a,t),(x_i))$ from $(a,t)$ to $(a,tx_i)$, which exist for every $(a,t)$ and
$i$, and the \emph{horizontal} edges $((a,t),(s))$ from $(a,t)$ to $(a\ag s,t)$, which exist if and
only if $t\in\tree Rs$. For $p\in A\times F$ and $b\in\{0,1\}$ the $F$-coordinate of
$p\cdot\gen(s)^b$ is that of $p$, and that of $p\cdot\gen(x_i)^b$ is that of $p$ multiplied by
$x_i^b$ on the right.

That $\Cub R$ is a precubical set is the cubical Cayley complex ((P7) of \cref{sec:precubical}) for
the group $A\times F$, the map $\gen$ and the predicate \enquote{$n$-cube of level $R$}. Its two
conditions hold. First, the faces of a cube are cubes: $\delta_j$ is increasing, which gives (a), and
for (b), deleting a face label does not change the $F$-coordinate, while deleting the letter
$x_{i_0}$, the only letter of the cube, leaves only $tx_{i_0}^b\in\tree Rs$ to be shown, which is
given by (b) for the cube. Second, the elements $\gen(\kappa_j)$ of a cube pairwise commute: two face
labels $s\supsetneq s'$ are adjacent in $\sdg L$, so $\ag s\ag{s'}=\ag{s'}\ag s$ ((A1) of
\cref{sec:raag}), and $(\ag s,1)$ and $(1,x_i)$ commute in $A\times F$.

\begin{lemma}\label{lem:cube-action}
Let $L$ be $\Fr r$-invariant and assume (H1). Let $\Gamma'\le F$ be a subgroup, $G=\Asd\sdp\Gamma'$
(\cref{def:semidirect}) and $R\in\N$. For $g=(u,\gamma)\in G$, $(a,t)\in A\times F$ and $d\in D$ put
\[
g\cdot(a,t)=\bigl(u\,(\gamma\cdot a),\ \gamma t\bigr),\qquad \gamma\cdot s=\gamma s,\qquad
\gamma\cdot x_i=x_i .
\]
\begin{enumerate}[label=(\roman*)]
\item For every $n$-cube $(p,\kappa)$ of $\Cub R$ and $g=(u,\gamma)\in G$, the pair
  $g\cdot(p,\kappa)=(g\cdot p,\ \gamma\cdot\kappa)$, where $(\gamma\cdot\kappa)_j=\gamma\cdot\kappa_j$,
  is an $n$-cube of $\Cub R$. This defines an action of $G$ on every set of cubes of $\Cub R$, and
  $\fc jb(g\cdot x)=g\cdot\fc jbx$ for all cubes $x$, $j$ and $b$.
\item If $g\in G$ and $g\cdot x=x$ for a cube $x$ of $\Cub R$ of any dimension, then $g=1$.
\item The quotient $\Xq R{\Gamma'}=\lorb G{\Cub R}$ is the precubical set of \cref{prop:covering}(iii)
  with $n$-cubes the orbits $\lorb G{(\Cub R)_n}$ and the induced face maps. The quotient map
  $\Cub R\to\Xq R{\Gamma'}$ is a morphism of precubical sets, it is surjective in every dimension, and
  two cubes $x,y$ have the same image if and only if $g\cdot y=x$ for some $g\in G$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Translation by $\gamma$ preserves strict inclusion of faces, which gives (a) for
$\gamma\cdot\kappa$, and under (H1) it preserves the tree sets, $\gamma t\in\tree R{\gamma s}$ if and only
if $t\in\tree Rs$ ((W2) of \cref{sec:faces-trees}), which gives (b). The action axioms follow from
$gh=(u\,(\gamma\cdot u'),\gamma\gamma')$ for $g=(u,\gamma)$, $h=(u',\gamma')$, since
$\gamma\mapsto(a\mapsto\gamma\cdot a)$ is a homomorphism into the automorphisms of $A$
(\cref{def:subdivision-graph}). The action commutes with the face maps because
$(g\cdot p)\cdot\gen(\gamma\cdot d)^b=g\cdot(p\cdot\gen(d)^b)$ for $p\in A\times F$, $d\in D$ and
$b\in\{0,1\}$: for a face $d=s$ this uses $\gamma\cdot\ag s=\ag{\gamma s}$, and for $d=x_i$ both sides
equal $(u\,(\gamma\cdot a),\gamma tx_i^b)$.

(ii) Let $g=(u,\gamma)$ fix the cube $x=((a,t),\kappa)$. The vertex parts give $\gamma t=t$, hence
$\gamma=1$, and then $u\,a=a$, hence $u=1$.

(iii) This is the construction of \cref{prop:covering}(iii) for the action of (i), which commutes with
the face maps; the description of the fibres of the quotient map is the definition of an orbit.
\end{proof}

\subsection{Nonpositive curvature, finiteness and dimension}\label{sec:cubes-npc}

The \emph{rank} of a label is $\lrank(s)=\card s$ for a face $s$ and $\lrank(x_i)=0$. If
$d\prec d'$, then $\lrank(d')<\lrank(d)$: for faces $s'\subsetneq s$ the cardinality drops, and a face
is nonempty. Hence along the labels of every cube of $\Cub R$ the rank is strictly decreasing, and the
labels of a cube are pairwise distinct. By (P7) of \cref{sec:precubical}, for a cube $x=(p,\kappa)$ of
dimension $n+1$ and a corner $\varepsilon$ the vertex of $x$ at $\varepsilon$ has first coordinate
\[
\vat(x,\varepsilon)=p\cdot\gen(\kappa_0)^{\varepsilon_0}\gen(\kappa_1)^{\varepsilon_1}\cdots
\gen(\kappa_n)^{\varepsilon_n},
\]
and the edge $\edgeat(x,\varepsilon,i)$ has the single label $\kappa_i$. The vertex of a germ $(e,b)$,
$e=(q,(d))$, is $q\cdot\gen(d)^b$. Consequently two germs with the same vertex, the same label and the
same second coordinate are equal, since $q$ is recovered as $\gv(e,b)\cdot\inv{(\gen(d)^b)}$.

\begin{proposition}\label{prop:npc}
For every $R\in\N$ the precubical set $\Cub R$ is nonpositively curved.
\end{proposition}

\begin{proof}
We verify (N1) to (N3) of \cref{def:npc}.

(N1) If $\germ(x,\varepsilon,i)=\germ(x,\varepsilon,j)$, the labels $\kappa_i$ and $\kappa_j$ of the two
edges coincide, so $\lrank(\kappa_i)=\lrank(\kappa_j)$ and $i=j$ because the rank is strictly
decreasing along $\kappa$.

(N2) Let $x=(p,\kappa)\in(\Cub R)_{n+1}$, $y=(p',\lambda)\in(\Cub R)_{m+1}$ and corners
$\varepsilon,\delta$ with $\germ(x,\varepsilon)=\germ(y,\delta)$. Taking labels, the sets
$\{\kappa_0,\dots,\kappa_n\}$ and $\{\lambda_0,\dots,\lambda_m\}$ coincide; both enumerations are
injective, so $n=m$. The set $K$ of ranks of these labels has $n+1$ elements, and
$i\mapsto\lrank(\kappa_i)$ and $i\mapsto\lrank(\lambda_i)$ are both strictly decreasing enumerations of
$K$, hence equal. For each $i$ there is $j$ with $\lambda_i=\kappa_j$; then
$\lrank(\kappa_j)=\lrank(\lambda_i)=\lrank(\kappa_i)$ gives $j=i$, so $\kappa=\lambda$. Next, for each $i$
the germ $\germ(x,\varepsilon,i)$ equals $\germ(y,\delta,j)$ for some $j$; comparing labels gives
$\kappa_i=\kappa_j$, so $j=i$, and comparing second coordinates gives $\varepsilon_i=\delta_i$. Thus
$\varepsilon=\delta$. Finally the vertex of every germ of $x$ at $\varepsilon$ is $\vat(x,\varepsilon)$
((P3) of \cref{sec:precubical}), so $\vat(x,\varepsilon)=\vat(y,\varepsilon)$, that is
$p\,P=p'P$ with $P=\gen(\kappa_0)^{\varepsilon_0}\cdots\gen(\kappa_n)^{\varepsilon_n}$; hence $p=p'$ and
$x=y$.

(N3) We first show two facts about a pair of distinct germs $g\ne h$ for which there are a square $y$
and a corner $\delta$ with $\germ(y,\delta)=\{g,h\}$. Since the two germs of $y$ at $\delta$ are distinct
and their set is $\{g,h\}$, either $\germ(y,\delta,0)=g$ and $\germ(y,\delta,1)=h$, or the other way
round. In the first case the labels of $g,h$ are the labels $\lambda_0\prec\lambda_1$ of $y$; in the
second case those of $h,g$. So the labels of $g$ and $h$ are $\prec$-comparable. Suppose moreover that
$g$ has a face label $u$ and $h$ has the letter label $x_i$, and let $h=(e,b)$ with $e=((a_e,t_e),(x_i))$.
A letter precedes nothing, so we are in the first case, with $\lambda=(u,x_i)$. The edge of
$\germ(y,\delta,1)$ is $\fc0{\delta_0}y$, whose base is $p_y\cdot\gen(u)^{\delta_0}$ and has the
$F$-coordinate $t_y$ of the base $p_y$ of $y$; so $t_e=t_y$, and condition (b) for $y$ gives
$t_e\in\tree Ru$ and $t_ex_i\in\tree Ru$.

Now let $s$ be a nonempty finite set of germs with a common vertex $q\in A\times F$ such that any two
distinct elements of $s$ span a square. By the first fact, distinct elements of $s$ have
$\prec$-comparable, hence distinct, labels of distinct ranks. Let $n+1=\card s$, let
$\mu_0,\dots,\mu_n$ be the elements of $s$ ordered so that their ranks decrease, and let $\kappa_j$ be the
label and $\varepsilon_j$ the second coordinate of $\mu_j$. Then $j<j'$ implies $\kappa_j\prec\kappa_{j'}$:
the two labels are comparable, and $\kappa_{j'}\prec\kappa_j$ would make the rank of $\kappa_j$ smaller.
In particular at most one $\kappa_j$ is a letter. Put
$P=\gen(\kappa_0)^{\varepsilon_0}\cdots\gen(\kappa_n)^{\varepsilon_n}$ and $x=(q\inv P,\kappa)$. We
check condition (b) for $x$. Let $\kappa_j=u$ be a face. If some $\kappa_{j_v}=x_i$ is a letter, the
$F$-coordinate of $P$ is $x_i^{\varepsilon_{j_v}}$, because all other factors have $F$-coordinate $1$;
the $F$-coordinate of $q$, the vertex of $\mu_{j_v}$, is $t_{j_v}x_i^{\varepsilon_{j_v}}$, where $t_{j_v}$ is
the $F$-coordinate of the base of the edge of $\mu_{j_v}$; so the $F$-coordinate of $q\inv P$ is $t_{j_v}$,
and the second fact, applied to $\mu_j$ and $\mu_{j_v}$, gives $t_{j_v}\in\tree Ru$ and
$t_{j_v}x_i\in\tree Ru$. If no label is a letter, the $F$-coordinate of $q\inv P$ is that of $q$, which
equals the $F$-coordinate of the base of the edge of $\mu_j$, since a face label does not change the
$F$-coordinate; by (b) for that edge it lies in $\tree Ru$. So $x\in(\Cub R)_{n+1}$. For every $j$ the
germ $\germ(x,\varepsilon,j)$ has vertex $\vat(x,\varepsilon)=q\inv PP=q$, label $\kappa_j$ and second
coordinate $\varepsilon_j$, so it equals $\mu_j$. Hence $\germ(x,\varepsilon)=s$.
\end{proof}

\begin{proposition}\label{prop:finiteness}
Let $R\in\N$.
\begin{enumerate}[label=(\roman*)]
\item If $d\in\N$ and $\card s\le d+1$ for every face $s$ of $L$, then $(\Cub R)_n=\emptyset$ for every
  $n>d+2$.
\item If $r>0$, $R\ge1$, $d\in\N$ and $L$ has a face $s$ with $\card s=d+1$, then $(\Cub R)_{d+2}\ne\emptyset$.
\item Let $L$ be $\Fr r$-invariant, assume (H1), (H2) and (H3), and let $\Gamma'\le F$ have finite
  index. Then $\lorb G{(\Cub R)_n}$ is finite for every $n\in\N$, where $G=\Asd\sdp\Gamma'$ acts as in
  \cref{lem:cube-action}.
\item If $L$ is $\Fr r$-invariant and (H2) and (H3) hold, there is $d\in\N$ with $\card s\le d+1$ for
  every face $s$ of $L$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Every label has rank at most $d+1$. For an $n$-cube $(p,\kappa)$ the map $j\mapsto\lrank(\kappa_j)$
is an injection of $\nset n$ into $\nset{d+2}$, so $n\le d+2$.

(ii) Let $e_0,\dots,e_d$ be the elements of $s$ and $c_j=\{e_j,\dots,e_d\}$ for $j\le d$. Each $c_j$ is a
nonempty subset of $s$, hence a face, and $c_{j'}\subsetneq c_j$ for $j<j'\le d$. Let
$\kappa=(c_0,\dots,c_d,x_0)$, which uses $r>0$, and $p=(1,\oc{e_d})$. Condition (a) holds. For (b),
$e_d\in c_j$ gives $\oc{e_d}\in\tree R{c_j}$, and $\wl{\inv{\oc{e_d}}\oc{e_d}x_0}=\wl{x_0}=1\le R$ gives
$\oc{e_d}x_0\in\wball{\oc{e_d}}R\subseteq\tree R{c_j}$ ((W1) of \cref{sec:faces-trees}). So $(p,\kappa)$ is a
$(d+2)$-cube.

(iii) Let $T_0=\{\inv{(q_{\mathrm{out}})}:q\in F/\Gamma'\}$, a finite set because $\Gamma'$ has finite
index, let $\Phi$ be the set of faces $s$ with $t\in\tree Rs$ for some $t\in T_0$, finite by
(W3) of \cref{sec:faces-trees} under (H2) and (H3), and let $S$ be the set of $n$-cubes $((a,t),\kappa)$ with
$a=1$, $t\in T_0$ and every label in $\Phi\sqcup\{x_0,\dots,x_{r-1}\}$. The set $S$ is finite, since
$((1,t),\kappa)\mapsto(t,\kappa)$ is injective into a finite set. We show that every orbit meets $S$.
Let $x=((a,t),\kappa)$ and $q=\inv t\,\Gamma'$. Then $q_{\mathrm{out}}=\inv th$ for some $h\in\Gamma'$; put
$\gamma=\inv h\in\Gamma'$ and $g=(\inv{(\gamma\cdot a)},\gamma)\in G$. The vertex of $g\cdot x$ is
$(\inv{(\gamma\cdot a)}(\gamma\cdot a),\gamma t)=(1,\inv{(q_{\mathrm{out}})})$, with second coordinate in
$T_0$. A face label $s$ of $x$ becomes $\gamma s$, and $\gamma t\in\tree R{\gamma s}$ by (b) and
(W2) of \cref{sec:faces-trees}, so $\gamma s\in\Phi$; letters are unchanged. Hence $g\cdot x\in S$, and
$\lorb G{(\Cub R)_n}$ is the image of the finite set $S$.

(iv) Let $\Psi$ be the union, over the finitely many orbits $o\in\lorb FV$, of the sets of faces
containing $o_{\mathrm{out}}$; it is finite by (H2) and (H3). Let $d$ be the largest cardinality of an
element of $\Psi$, or $0$ if $\Psi$ is empty. For a face $s$ choose $v\in s$; the face $\inv{\oc v}s$ contains
$\inv{\oc v}v=\orep v$ (\cref{lem:word-balls}(iv)), so it lies in $\Psi$, and
$\card s=\card{\inv{\oc v}s}\le d\le d+1$.
\end{proof}

\begin{corollary}\label{cor:quotient}
Let $L$ be $\Fr r$-invariant, assume (H1), and let $\Gamma'\le F$ and $R\in\N$.
\begin{enumerate}[label=(\roman*)]
\item $\Xq R{\Gamma'}$ is nonpositively curved.
\item If (H2) and (H3) hold and $\Gamma'$ has finite index in $F$, then $\Xq R{\Gamma'}$ is compact.
\item If $r>0$, $R\ge1$ and $d+1$ is the largest element of $\{\card s:s\in\faces L\}$, then
  $\Xq R{\Gamma'}$ has dimension $d+2$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) By \cref{lem:cube-action} the group $G$ acts on $\Cub R$ commuting with the face maps and freely on
vertices, so the quotient map is a local isomorphism (\cref{prop:covering}(iii)); it is surjective on
vertices, and $\Cub R$ is nonpositively curved (\cref{prop:npc}); \cref{prop:covering}(ii) gives the
claim. (ii) By \cref{prop:finiteness}(iv) there is $d$ with $\card s\le d+1$ for all faces, so
$(\Cub R)_n=\emptyset$ for $n>d+2$ by \cref{prop:finiteness}(i), and every $\lorb G{(\Cub R)_n}$ is
finite by \cref{prop:finiteness}(iii); \cref{prop:covering}(iv) gives compactness. (iii) A face of
cardinality $d+1$ exists, so $(\Cub R)_{d+2}\ne\emptyset$ by \cref{prop:finiteness}(ii), and
$(\Cub R)_n=\emptyset$ for $n>d+2$ by \cref{prop:finiteness}(i); thus $\Cub R$ has dimension $d+2$, and
so has its quotient by \cref{prop:covering}(iv).
\end{proof}

\subsection{Connectedness and the fundamental group}\label{sec:cubes-pi1}

For a vertex $p$ of $\Cub R$ we also write $p$ for the corresponding object of the fundamental groupoid
$\fgd{\Cub R}$ (\cref{def:fundamental-group}); composition is written in diagrammatic order. For
$a\in A$, $t\in F$ and $i\in\nset r$ let $v(a,t,i)\colon(a,t)\to(a,tx_i)$ be the morphism of the
vertical edge $((a,t),(x_i))$, and for a face $s$ with $t\in\tree Rs$ let
$h(a,s,t)\colon(a,t)\to(a\ag s,t)$ be the morphism of the horizontal edge $((a,t),(s))$.

\begin{proposition}\label{prop:pi1}
\begin{enumerate}[label=(\roman*)]
\item Let $X$ be a precubical set, $z_0\in X_0$, and for every $z\in X_0$ let $\omega(z)\colon z_0\to z$ be a
  morphism of $\fgd X$ such that $\omega(\fc00e)\,\bas e=\omega(\fc01e)$ for every edge $e$. Then $X$ is
  connected, and for every vertex $v$ every morphism $v\to v$ of $\fgd X$ is the identity.
\item Let $W$ be a set, let $S$ and $E'$ be subsets of the free group $F(W)$ on $W$, and let $t_0\in E'$
  and $t\in F(W)$.
  Suppose that $g\in E'\Leftrightarrow gw\in E'$ for all $g\in S$ and letters $w$ with $gw\in S$, and
  that $\bas t-\bas{t_0}$ lies in the edge span $\edgespan(S)$ over $\Q$ (\cref{sec:free}). Then
  $t\in E'$.
\item Let $\Rz\in\N$ bound the edge lengths of $L$ (\cref{def:tree-set}) and let $\Rz\le R$. Then
  $\Cub R$ is connected, and for every vertex $p$ every morphism $p\to p$ of $\fgd{\Cub R}$ is the
  identity.
\item Let moreover $L$ be $\Fr r$-invariant, assume (H1) and let $\Gamma'\le F$. Then $\Xq R{\Gamma'}$
  is connected, and for every vertex $v$ of $\Xq R{\Gamma'}$ there is an isomorphism of groups
  $\Asd\sdp\Gamma'\cong\pio{\Xq R{\Gamma'}}v$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The morphisms of $\fgd X$ are generated under composition by the identities, the classes $\bas e$ of
edges and their inverses (\cref{prop:covering}(v)). By induction over this generation,
$\omega(u)\,m=\omega(w)$ for every morphism $m\colon u\to w$: for $m=\bas e$ this is the hypothesis, for
$m=\inv{\bas e}$ it follows from $\omega(\fc01e)\inv{\bas e}=\omega(\fc00e)\bas e\inv{\bas e}=\omega(\fc00e)$, and the
property is stable under composition. Hence $\inv{\omega(u)}\,\omega(w)$ is a morphism $u\to w$ for all $u,w$,
and a morphism $m\colon v\to v$ satisfies $\omega(v)\,m=\omega(v)$, so $m$ is the identity.

(ii) Let $\varphi\colon\lin\Q{F(W)}\to\Q$ be the linear map with $\varphi\bas g=1$ for $g\in E'$ and
$\varphi\bas g=0$ otherwise. Every generator $\bas{gw}-\bas g$ of $\edgespan(S)$, with $g,gw\in S$, is
mapped to $0$ by the hypothesis, so $\varphi$ vanishes on $\edgespan(S)$. Hence
$\varphi\bas t=\varphi\bas{t_0}=1$, and $t\in E'$.

(iii) Two kinds of squares are used. For $a\in A$, a face $s$, $t\in F$ and $i$ with $t,tx_i\in\tree Rs$,
the pair $((a,t),(s,x_i))$ is a square, and computing its four edges shows that its square relation
reads
\begin{equation*}\tag{HV}
h(a,s,t)\,v(a\ag s,t,i)=v(a,t,i)\,h(a,s,tx_i).
\end{equation*}
For faces $s'\subsetneq s$ and $t\in\tree R{s'}$ (so $t\in\tree Rs$, (W1) of \cref{sec:faces-trees}) the pair
$((a,t),(s,s'))$ is a square, and its square relation reads, after identifying the vertices
$(a\ag{s'}\ag s,t)=(a\ag s\ag{s'},t)$ by $\ag s\ag{s'}=\ag{s'}\ag s$,
\begin{equation*}\tag{HH}
h(a,s,t)\,h(a\ag s,s',t)=h(a,s',t)\,h(a\ag{s'},s,t).
\end{equation*}

Step 1. For every $a\in A$ there are morphisms $\beta_a(t)\colon(a,1)\to(a,t)$, $t\in F$, with
$\beta_a(tx_i)=\beta_a(t)\,v(a,t,i)$ for all $t$ and $i$. This is \cref{prop:covering}(x) for the
group $F$ with the generators $x_i$, the empty relation, $o(t)=(a,t)$ and
$\mathrm{st}(t,i)=v(a,t,i)$: the homomorphism from the free group on $\nset r$ to $F$ extending
$i\mapsto x_i$ is the identity, so it is surjective with trivial kernel, and the square condition is
vacuous.

Step 2. For every face $s$ choose $v_s\in s$; then $\oc{v_s}\in\tree Rs$ ((W1) of \cref{sec:faces-trees}). Put
\[
H(a,s)=\beta_a(\oc{v_s})\,h(a,s,\oc{v_s})\,\inv{\beta_{a\ag s}(\oc{v_s})}\colon(a,1)\to(a\ag s,1).
\]

Step 3. For every face $s$ and every $t\in\tree Rs$,
\begin{equation*}\tag{Sl}
\beta_a(t)\,h(a,s,t)\,\inv{\beta_{a\ag s}(t)}=H(a,s).
\end{equation*}
If $g,gx_i\in\tree Rs$, then Step 1 and (HV) give
\begin{align*}
\beta_a(gx_i)\,h(a,s,gx_i)\,\inv{\beta_{a\ag s}(gx_i)}
&=\beta_a(g)\,v(a,g,i)\,h(a,s,gx_i)\,\inv{v(a\ag s,g,i)}\,\inv{\beta_{a\ag s}(g)}\\
&=\beta_a(g)\,h(a,s,g)\,\inv{\beta_{a\ag s}(g)}.
\end{align*}
Let $E'$ be the set of $t\in F$ such that (Sl) holds if $t\in\tree Rs$. Then
$\oc{v_s}\in E'$ by Step 2, the displayed identity shows that membership in $E'$ is the same at $g$ and
$gx_i$ whenever $g,gx_i\in\tree Rs$, and $\bas t-\bas{\oc{v_s}}\in\edgespan(\tree Rs)$ for every
$t\in\tree Rs$ by \cref{lem:tree-diameter}(ii), which uses that $\Rz$ bounds the edge lengths and
$\Rz\le R$. By (ii) every $t\in\tree Rs$ lies in $E'$.

Step 4. For adjacent faces $u,w$ of $\sdg L$,
$H(a,u)\,H(a\ag u,w)=H(a,w)\,H(a\ag w,u)$, up to the identification of the targets
$(a\ag u\ag w,1)=(a\ag w\ag u,1)$. By symmetry let $w\subsetneq u$ and put $t=\oc{v_w}$, so that
$t\in\tree Rw\subseteq\tree Ru$. Writing each of the four factors by (Sl) at this $t$, the
inner factors $\beta$ cancel, and the claim becomes
$\beta_a(t)\,h(a,u,t)\,h(a\ag u,w,t)\,\inv{\beta_{a\ag u\ag w}(t)}
=\beta_a(t)\,h(a,w,t)\,h(a\ag w,u,t)\,\inv{\beta_{a\ag w\ag u}(t)}$, which is (HH).

Step 5. \Cref{prop:covering}(x) for the group $A$ with the generators $\ag s$, the adjacency relation
of $\sdg L$, $o(a)=(a,1)$ and $\mathrm{st}(a,s)=H(a,s)$ gives morphisms
$\omega(a)\colon(1,1)\to(a,1)$ with $\omega(a\ag s)=\omega(a)\,H(a,s)$. Its hypotheses hold: the homomorphism from the
free group on $\faces L$ to $A$ extending $s\mapsto\ag s$ is the quotient map of \cref{def:raag}, so it
is surjective and its kernel is the normal closure of the relators of adjacent faces; adjacent
generators commute ((A1) of \cref{sec:raag}); and the square condition is Step 4.

Step 6. Put $C(a,t)=\omega(a)\,\beta_a(t)\colon(1,1)\to(a,t)$. An edge of $\Cub R$ has a single label. For a
vertical edge $((a,t),(x_i))$, Step 1 gives $C(a,t)\,v(a,t,i)=\omega(a)\,\beta_a(tx_i)=C(a,tx_i)$. For a
horizontal edge $((a,t),(s))$ we have $t\in\tree Rs$, and (Sl) and Step 5 give
$C(a,t)\,h(a,s,t)=\omega(a)\,H(a,s)\,\beta_{a\ag s}(t)=C(a\ag s,t)$. Now (i) applies with $z_0=(1,1)$ and the morphisms $C(a,t)$.

(iv) By \cref{lem:cube-action}, $G$ acts on $\Cub R$ commuting with the face maps and freely on
vertices. By (iii), $\Cub R$ is connected and every loop in $\fgd{\Cub R}$ is trivial, so
\cref{prop:covering}(viii) and (ix) give that $\lorb G{\Cub R}=\Xq R{\Gamma'}$ is connected and that
$G\cong\pio{\Xq R{\Gamma'}}v$ for every vertex $v$.
\end{proof}

\subsection{Specialness}\label{sec:cubes-special}

The face labels of the edges of $\Cub R$ have supports of bounded diameter in $F$: an edge with the
face label $s$ starts at $(a,t)$ only if $t\in\tree Rs$ (\cref{def:cube-complex}), the union of the
word balls of radius $R$ around the $\oc v$, $v\in s$ (\cref{def:tree-set}), any two of whose elements $t,t'$ satisfy
$\wl{\inv tt'}\le2R+\Rz$ (\cref{lem:tree-diameter}(i)). The labelling in the proof below gives such an
edge the $\Gamma'$-orbit of $s$. Condition (D) says that no element $\gamma\ne1$ of $\Gamma'$ satisfies
$\wl{\inv t\gamma t}\le2R+\Rz$ for some $t\in F$; hence if $\inv{\gamma_1}t$ and $\inv{\gamma_2}t$ lie in
$\tree Rs$ for $\gamma_1,\gamma_2\in\Gamma'$, then $\gamma_1=\gamma_2$ (the second step of the proof).
This excludes two distinct edges with a common vertex and the same label, condition (h3) of
\cref{lem:labelling}, and provides the squares required by (h4).

\begin{proposition}\label{prop:special}
Let $L$ be $\Fr r$-invariant, assume (H1), let $\Gamma'\le F$, $R\in\N$, and let $\Rz\in\N$ bound the
edge lengths of $L$. Assume
\begin{enumerate}[label=(D)]
\item every $\gamma\in\Gamma'$ such that $\wl{\inv t\gamma t}\le2R+\Rz$ for some $t\in F$ is equal to
  $1$.
\end{enumerate}
Then $\Xq R{\Gamma'}$ is special.
\end{proposition}

\begin{proof}
We use the following data. Let $\Delta=\faces L\sqcup(F\times\nset r)$. The \emph{datum} of an edge
$e=((a,t),(d))$ of $\Cub R$ is $d$ if $d$ is a face and $(t,i)$ if $d=x_i$. The group $F$ acts on
$\Delta$ by $\gamma\cdot s=\gamma s$ and $\gamma\cdot(t,i)=(\gamma t,i)$, and directly from the
definitions the datum of $g\cdot e$, for $g=(u,\gamma)\in G$, is $\gamma$ times the datum of $e$. Two
data lie in the same $\Gamma'$-orbit if and only if one is a $\Gamma'$-translate of the other. For an
edge $\bar e$ of $\Xq R{\Gamma'}$ let $\ell(\bar e)$ be the $\Gamma'$-orbit of the datum of any edge
$e$ of $\Cub R$ over $\bar e$; by the preceding remark this does not depend on $e$. We show that $\ell$
satisfies (h1) to (h4) of \cref{lem:labelling}; since $\Xq R{\Gamma'}$ is nonpositively curved
(\cref{cor:quotient}), that lemma gives the claim.

First, the faces of a square. Let $y=(p_y,(\lambda_0,\lambda_1))$ be a square of $\Cub R$ with
$p_y=(a_y,t_y)$. The edge $\fc10y$ has base $p_y$ and label $\lambda_0$, the edge $\fc00y$ has base $p_y$
and label $\lambda_1$; so their data are those of the label $\lambda_0$, respectively $\lambda_1$, at
the $F$-coordinate $t_y$. Moreover, for $i\in\{0,1\}$ the edges $\fc i0y$ and $\fc i1y$ have the same
datum: they have the same label $\lambda_{1-i}$, and if this label is a letter, the deleted label
$\lambda_i$ is a face, so that the two bases have the same $F$-coordinate.

Second, an estimate. Let $s$ be a face, $t\in F$ and $\gamma_1,\gamma_2\in\Gamma'$ with
$\inv{\gamma_1}t,\inv{\gamma_2}t\in\tree Rs$. Then $\gamma_1=\gamma_2$. Indeed, by
\cref{lem:tree-diameter}(i),
$\wl{\inv{(\inv{\gamma_1}t)}\,\inv{\gamma_2}t}=\wl{\inv t(\gamma_1\inv{\gamma_2})t}\le2R+\Rz$, so
$\gamma_1\inv{\gamma_2}=1$ by (D). Under (H1), $t\in\tree R{\gamma s}$ implies
$\inv\gamma t\in\tree Rs$ ((W2) of \cref{sec:faces-trees}).

Third, edges upstairs. Let $e,f$ be edges of $\Cub R$ with $\fc0be=\fc0bf$ for some $b$, and
$\gamma\in\Gamma'$ with $\gamma$ times the datum of $e$ equal to the datum of $f$. Then $e=f$. If the
labels are faces $s$ and $s'=\gamma s$, the two bases have the same $F$-coordinate $t$, because face
labels do not change the $F$-coordinate; then $t\in\tree Rs$ and $t\in\tree R{\gamma s}$, so
$\inv\gamma t\in\tree Rs$, and the second step with $\gamma_1=1$, $\gamma_2=\gamma$ gives $\gamma=1$
and $s'=s$. If the labels are letters $x_i,x_{i'}$, then $(\gamma t_e,i)=(t_f,i')$ gives $i=i'$. A face
and a letter lie in different summands of $\Delta$. So $e$ and $f$ have the same label $d$, and
$p_e\gen(d)^b=p_f\gen(d)^b$ gives $p_e=p_f$.

Fourth, squares upstairs. Let $e,f$ be edges of $\Cub R$, $b,c\in\{0,1\}$ with $\fc0be=\fc0cf$ and
$(e,b)\ne(f,c)$, let $y$ be a square as above and let $\gamma_1,\gamma_2\in\Gamma'$ be such that
$\gamma_1$ times the datum of $\fc10y$ is the datum of $e$ and $\gamma_2$ times the datum of $\fc00y$ is
the datum of $f$. We show that some square $w$ and corner $\varepsilon$ have
$\germ(w,\varepsilon)=\{(e,b),(f,c)\}$. Since $\lambda_0\prec\lambda_1$, the label $\lambda_0=s_0$ is a
face, so $e$ has the label $\gamma_1s_0$ and $\inv{\gamma_1}t_e\in\tree R{s_0}$. If $\lambda_1=s_1$ is a
face, $s_1\subsetneq s_0$, then $f$ has the label $\gamma_2s_1$, $t_e=t_f$ because the common vertex
has the $F$-coordinate of both bases, and $\inv{\gamma_2}t_e\in\tree R{s_1}\subseteq\tree R{s_0}$; the
second step gives $\gamma_1=\gamma_2$, so the labels $\gamma_1s_0\prec\gamma_1s_1$ of $e,f$ are
comparable. If $\lambda_1=x_{i_1}$, then $f$ has the label $x_{i_1}$ and $t_f=\gamma_2t_y$; the common
vertex gives $t_e=\gamma_2t_yx_{i_1}^c$, so $\inv{\gamma_2}t_e=t_yx_{i_1}^c\in\tree R{s_0}$ by condition
(b) for $y$, and the second step gives $\gamma_1=\gamma_2$; the labels $\gamma_1s_0\prec x_{i_1}$ are
comparable, and $t_f=\gamma_1t_y\in\tree R{\gamma_1s_0}$, $t_fx_{i_1}=\gamma_1t_yx_{i_1}\in
\tree R{\gamma_1s_0}$ by (b) for $y$ and (W2) of \cref{sec:faces-trees}. In both cases the set $\{(e,b),(f,c)\}$
has a common vertex, comparable labels and the condition on the $F$-coordinate used in the proof of
(N3) in \cref{prop:npc}; the construction given there produces a cube $w$ and a corner $\varepsilon$
with $\germ(w,\varepsilon)=\{(e,b),(f,c)\}$, and $w$ is a square because this set has two elements.

Finally, the four conditions. Every cube of $\Xq R{\Gamma'}$ is the image of a cube of $\Cub R$, and the
quotient map commutes with faces and germs ((P4) of \cref{sec:precubical} and \cref{lem:cube-action}).
(h1) For a square, $\ell(\fc i0\bar y)=\ell(\fc i1\bar y)$ by the first step.
(h2) The data of $\fc10y$ and $\fc00y$ lie in different $\Gamma'$-orbits: if $\lambda_0=s_0\supsetneq
\lambda_1=s_1$, then $\gamma s_1=s_0$ is impossible because $\card{\gamma s_1}=\card{s_1}<\card{s_0}$;
if $\lambda_1$ is a letter, the data lie in different summands.
(h3) Let $\bar e,\bar f$ be edges of $\Xq R{\Gamma'}$ with $\fc0b\bar e=\fc0b\bar f$ and
$\ell(\bar e)=\ell(\bar f)$, and choose lifts $e,f$. There are $g\in G$ with $\fc0b(gf)=\fc0be$ and
$\gamma\in\Gamma'$ with $\gamma$ times the datum of $f$ equal to the datum of $e$; then
$\gamma\inv{\gamma_g}$, where $\gamma_g\in\Gamma'$ is the second coordinate of $g$, maps the datum of
$gf$ to that of $e$, so $gf=e$ by the third step, and $\bar e=\bar f$.
(h4) Let $\bar e,\bar f$, $b,c$ with $\fc0b\bar e=\fc0c\bar f$, $(\bar e,b)\ne(\bar f,c)$, and a square
$\bar y$ with $\ell(\fc10\bar y)=\ell(\bar e)$ and $\ell(\fc00\bar y)=\ell(\bar f)$, and choose lifts
$e,f,y$. Choose $\gamma_1,\gamma_2\in\Gamma'$ transporting the data of $\fc10y$, $\fc00y$ to those of
$e$, $f$, respectively. Choose $g\in G$ with $\fc0c(gf)=\fc0be$; then $(e,b)\ne(gf,c)$, and
$\gamma_g\gamma_2$, where $\gamma_g\in\Gamma'$ is the second coordinate of $g$, transports the datum of
$\fc00y$ to that of $gf$. Apply the fourth step to $e,gf$ and the transporters
$\gamma_1,\gamma_g\gamma_2$; the square $w$ obtained there maps to a square of $\Xq R{\Gamma'}$ whose
germ set at $\varepsilon$ is the image $\{(\bar e,b),(\bar f,c)\}$.
\end{proof}

%% file: sections/lifting.tex
This section proves clauses (2) and (3) of \cref{thm:special}: a residual chain of $\Fr r$ lifts to a
residual chain of $G=\Asd\sdp\Gamma'$ with the prescribed intersection with $\Gamma'$, and the lift
can be taken with $p$-power indices when the given chain has them. The finite quotients used are
semidirect products of finite quotients of the right-angled Artin groups $\raag{\qgr\Lambda}$ of the
quotient graphs (\cref{sec:faces-quotient}) with $F/\Lambda$; from the normal subgroups of $p$-power index that
\cref{thm:residually-p} provides, the proof forms $F$-invariant ones that separate finitely many
elements.

Throughout, $F=\Fr r$ acts on $V$, $L$ is an $F$-invariant simplicial complex on $V$, and $A=\Asd$.
For $\Lambda\le F$, $\qmap\Lambda\colon A\to\raag{\qgr\Lambda}$ is the epimorphism of
\cref{sec:faces-quotient}, and for normal $\Lambda$ and $\gamma\in F$ we write $a\mapsto\gamma\cdot a$
for the endomorphism of $\raag{\qgr\Lambda}$ induced by $\gamma$ there, with $\ag{\Lambda s}\mapsto
\ag{\Lambda\gamma s}$; it satisfies $(\gamma\delta)\cdot a=\gamma\cdot(\delta\cdot a)$,
$\gamma\cdot a=a$ for $\gamma\in\Lambda$, and $\gamma\cdot\qmap\Lambda(a)=\qmap\Lambda(\gamma\cdot a)$
for $a\in A$.

\begin{proposition}\label{prop:lifting}
Assume (H1), (H2) and (H3), let $\Gamma'\le F$, $G=\Asd\sdp\Gamma'$, let $(\Lambda_j)_{j\in\N}$ be a
residual chain of $F$ and $p$ a prime. There is a residual chain $(c_j)_{j\in\N}$ of $G$ such that
$\{\gamma\in\Gamma':\inr(\gamma)\in c_j\}=\Lambda_j\cap\Gamma'$ for every $j$, and such that, if
$\idx F{\Lambda_j}$ is a power of $p$ for every $j$, then $\idx G{c_j}$ is a power of $p$ for every $j$.
\end{proposition}

\begin{proof}
The map $F\times\lorb FV\to V$, $(\gamma,o)\mapsto\gamma o_{\mathrm{out}}$, is surjective
(\cref{lem:word-balls}(iv)), so $V$ is countable by (H2); hence the set of faces of $L$ is countable,
and so is $A$, a quotient of the free group on this set. Choose a surjection $m\mapsto e_m$ from $\N$
onto $A$.

Indices. We use three facts, with the convention that an infinite cardinality is $0$.
(I1) If $K_i$, $i\in I$, are finitely many normal subgroups of a group $H$, then
$\idx H{\bigcap_iK_i}$ divides $\prod_i\idx H{K_i}$: the kernel of $H\to\prod_iH/K_i$ is
$\bigcap_iK_i$, so its index is the cardinality of the image, which divides the cardinality of the
product by Lagrange's theorem, and every natural number divides $0$. (I2) For a homomorphism
$\varphi\colon H\to\Aut N$, $\card{N\sdp_\varphi H}=\card N\cdot\card H$, as $(a,h)\mapsto(a,h)$ is a
bijection onto $N\times H$. (I3) If $I$ is finite and $f(i)$ is a power of $p$ for every $i\in I$,
every divisor of $\prod_if(i)$ is a power of $p$, since the product is a power of $p$.

Invariant subgroups of $p$-power index. Let $\Lambda\le F$ be normal of finite index and $X$ a
finite subset of $\raag{\qgr\Lambda}$ with $1\notin X$. We show that there is a normal subgroup $N$ of
$\raag{\qgr\Lambda}$ of $p$-power index with $X\cap N=\emptyset$ and $\gamma\cdot a\in N$ for all
$\gamma\in F$ and $a\in N$. The graph $\qgr\Lambda$ is finite by (Q4) of \cref{sec:faces-quotient}. For
each $x\in X$, \cref{thm:residually-p} gives a normal subgroup $H_x$ of $p$-power index with
$x\notin H_x$. For $\omega\in F/\Lambda$ let $K_{\omega,x}$ be the preimage of $H_x$ under
$a\mapsto\omega_{\mathrm{out}}\cdot a$, and $N=\bigcap_{\omega,x}K_{\omega,x}$, a finite intersection.
Writing $\gamma=\omega_{\mathrm{out}}\delta$ with $\omega=\gamma\Lambda$ and $\delta\in\Lambda$, we have
$\gamma\cdot a=\omega_{\mathrm{out}}\cdot a$, so $a\in N$ if and only if $\gamma\cdot a\in H_x$ for every
$\gamma\in F$ and $x\in X$. Hence $N$ is normal, since every $a\mapsto\gamma\cdot a$ is a homomorphism
and $H_x$ is normal; $\delta\cdot N\subseteq N$ for every $\delta\in F$, since
$\gamma\cdot(\delta\cdot a)=(\gamma\delta)\cdot a$; and $X\cap N=\emptyset$, taking $\gamma=1$. Each
$a\mapsto\omega_{\mathrm{out}}\cdot a$ is bijective, with inverse $a\mapsto\inv{\omega_{\mathrm{out}}}\cdot a$,
so $K_{\omega,x}$ has the index of $H_x$, and the index of $N$ is a power of $p$ by (I1) and (I3).

The comparison homomorphism. Let $\Lambda\le F$ be normal and $N$ a normal subgroup of
$\raag{\qgr\Lambda}$ with $\gamma\cdot a\in N$ for all $\gamma\in F$ and $a\in N$. For $\gamma\in F$ the
map $a\mapsto\gamma\cdot a$ is an automorphism, with inverse $a\mapsto\inv\gamma\cdot a$, and it maps
$N$ onto $N$, since every $a\in N$ is $\gamma\cdot(\inv\gamma\cdot a)$. So $F/\Lambda$ acts on
$\raag{\qgr\Lambda}/N$ by $(\gamma\Lambda)\cdot aN=(\gamma\cdot a)N$, the composition rule and the
triviality on $\Lambda$ passing to the quotient, and
\[
\psi\colon\Asd\sdp\Gamma'\to(\raag{\qgr\Lambda}/N)\sdp(F/\Lambda),\qquad
(a,\gamma)\mapsto(\qmap\Lambda(a)N,\gamma\Lambda),
\]
is a homomorphism, because both coordinates are homomorphisms and
$\qmap\Lambda(\gamma\cdot a)N=(\gamma\Lambda)\cdot\qmap\Lambda(a)N$. An element $g=(g_1,g_2)$ lies in
$\ker\psi$ if and only if $\qmap\Lambda(g_1)\in N$ and $g_2\in\Lambda$, and $\idx G{\ker\psi}$, the
cardinality of the image, divides the cardinality of the target, which is
$\idx{\raag{\qgr\Lambda}}N\cdot\idx F\Lambda$ by (I2). In fact
$\idx G{\ker\psi}=\idx{\raag{\qgr\Lambda}}N\cdot\idx{\Gamma'}{\Gamma'\cap\Lambda}$, for every
$\Gamma'\le F$: since $\qmap\Lambda$ is surjective, the image of $\psi$ is the set of pairs
$(u,\gamma\Lambda)$ with $u\in\raag{\qgr\Lambda}/N$ and $\gamma\in\Gamma'$, and the image of $\Gamma'$ in
$F/\Lambda$ has $\idx{\Gamma'}{\Gamma'\cap\Lambda}$ elements.

The chain. For each $j$ let $X_j=\{\qmap{\Lambda_j}(e_m):m\le j\}\setminus\{1\}$, let $N_j$ be
the subgroup of $\raag{\qgr{\Lambda_j}}$ given by the paragraph on invariant subgroups for $\Lambda_j$,
$p$ and $X_j$, and let $K_j=\ker\psi_j$ for the comparison homomorphism $\psi_j$ of $\Lambda_j$ and
$N_j$. Then:
\begin{enumerate}[label=(\alph*)]
\item $K_j$ is normal in $G$, and $\idx G{K_j}$ divides $\idx{\raag{\qgr{\Lambda_j}}}{N_j}\idx F{\Lambda_j}$,
  a nonzero number; so $K_j$ has finite index, and if $\idx F{\Lambda_j}$ is a power of $p$, so is
  $\idx G{K_j}$, by (I3).
\item For $\gamma\in\Gamma'$, $\inr(\gamma)\in K_j$ if and only if $\gamma\in\Lambda_j$, by the
  description of $\ker\psi_j$ and $\qmap{\Lambda_j}(1)=1\in N_j$.
\item If $g=(g_1,g_2)\in K_j$, then $g_2\in\Lambda_j$, and for every $m\le j$ with
  $\qmap{\Lambda_j}(g_1)=\qmap{\Lambda_j}(e_m)$ we have $\qmap{\Lambda_j}(e_m)=1$: otherwise
  $\qmap{\Lambda_j}(e_m)\in X_j$, while $\qmap{\Lambda_j}(g_1)\in N_j$, contradicting
  $X_j\cap N_j=\emptyset$.
\end{enumerate}
Put $c_j=\bigcap_{i\le j}K_i$. Each $c_j$ is normal and of finite index, as a finite intersection of
such subgroups, and $c_{j'}\le c_j$ for $j\le j'$. If every $\idx F{\Lambda_i}$ is a power of $p$, then
$\idx G{c_j}$ divides $\prod_{i\le j}\idx G{K_i}$ by (I1) and is a power of $p$ by (a) and (I3). For
$\gamma\in\Gamma'$: if $\inr(\gamma)\in c_j$, then $\inr(\gamma)\in K_j$ and $\gamma\in\Lambda_j$ by (b);
if $\gamma\in\Lambda_j$, then $\gamma\in\Lambda_i$ for all $i\le j$, since the chain decreases, and
$\inr(\gamma)\in K_i$ for all $i\le j$ by (b). This is the claimed intersection with $\Gamma'$.

It remains to show $\bigcap_jc_j=\{1\}$. Let $g=(g_1,g_2)$ lie in every $c_j$, hence in every $K_i$. By
(c), $g_2\in\bigcap_i\Lambda_i=\{1\}$. Suppose $g_1\ne1$ and let $g_1=e_m$. \Cref{lem:separation}(iii) gives a
finite set $B\subseteq F$ such that $\qmap\Lambda(g_1)\ne1$ for every $\Lambda\le F$ with
$B\cap\Lambda\subseteq\{1\}$. For every $\gamma\in B\setminus\{1\}$ there is $i_\gamma$ with
$\gamma\notin\Lambda_{i_\gamma}$, since $\bigcap_i\Lambda_i=\{1\}$, and then $\gamma\notin\Lambda_j$ for
every $j\ge i_\gamma$. Let $j_0$ be the maximum of $0$ and the finitely many $i_\gamma$; then
$B\cap\Lambda_j\subseteq\{1\}$ for all $j\ge j_0$. Let $j=\max(j_0,m)$. Then $\qmap{\Lambda_j}(e_m)\ne1$,
but (c) for $K_j$, with $m\le j$ and $g_1=e_m$, gives $\qmap{\Lambda_j}(e_m)=1$. This contradiction
shows $g_1=1$, so $g=1$.
\end{proof}

%% file: sections/salvetti.tex
This section studies the Salvetti cover $\Sal$ of \cref{def:salvetti}, a precubical set with the
action of $G=\Asd\sdp\Gamma'$. It proves that $\Sal$ is acyclic
(\cref{prop:salvetti-acyclic}), constructs the chain map $\twist n$ from the cubical boundary of
$\Sal$ to its one-sided boundary $\bdz$ (\cref{prop:twisting}), collapses the cube complex $\Cub R$ of
\cref{sec:cubes} onto $\Sal$ (\cref{def:collapse,lem:collapse,prop:cube-acyclic}), identifies the
quotient of the one-sided complex by a normal subgroup $\Lambda$ of $G$ with copies of the ordered
chain complex of $L$ modulo $\LF\Lambda$ (\cref{prop:orbit-decomposition,lem:normalisation}), bounds
the kernel of the descended twist (\cref{prop:twist-kernel}), and shows that for normal subgroups of
finite index the descended collapse preserves the Betti numbers in degrees at least three
(\cref{prop:subgroup-homology}). In \cref{sec:growth} these results combine to the growth formula
\cref{thm:growth}(i).

In this section, for a set $A$ that may be infinite, $\card A$ denotes the number of elements of $A$
if $A$ is finite and $0$ otherwise, as in (D7) of \cref{sec:carriers}. For $b\in\{0,1\}$ and an
element $u$ of a group, $u^{[b]}$ is $u$ if $b=1$ and $1$ if $b=0$, as for the cubical Cayley complex
((P7) of \cref{sec:precubical}), and $\delta_j\colon\nset n\to\nset{n+1}$ is the increasing map that
omits $j$. A map $\kappa\colon\nset n\to P$ into a poset is \emph{strictly decreasing} if
$\kappa_j>\kappa_{j'}$ for $j<j'$.

\begin{definition}\label{def:salvetti}
Let $P$ be a poset and $\Theta$ a simple graph on $P$ such that $u\sim v$ if and only if $u<v$ or
$v<u$. For a strictly decreasing $\kappa\colon\nset n\to P$ the generators $\ag{\kappa_j}$,
$j\in\nset n$, of $\raag\Theta$ pairwise commute. The \emph{Salvetti cover} $\Sal(P)$ is the cubical
Cayley complex ((P7) of \cref{sec:precubical}) for the group $\raag\Theta$, the set $D=P$, the map
$\gen(v)=\ag v$ and the sets $\mathrm{Cube}_n$ of pairs $(a,\kappa)$ with $a\in\raag\Theta$ and
$\kappa\colon\nset n\to P$ strictly decreasing; its face maps are
\[
\fc jb(a,\kappa)=\bigl(a\ag{\kappa_j}^{[b]},\ \kappa\circ\delta_j\bigr).
\]
The group $\raag\Theta$ acts on every $\Sal(P)_n$ by $b\,(a,\kappa)=(ba,\kappa)$. This action commutes
with the face maps, and the cubical boundary $\partial^{\Sal(P)}$ ((P5) of \cref{sec:precubical}) is
$\raag\Theta$-equivariant.

Now let $\Fr r$ act on $V$, let $L$ be an $\Fr r$-invariant simplicial complex on $V$ and let
$\Gamma'\le\Fr r$. The poset $\faces L$, ordered by inclusion, and the graph $\sdg L$ satisfy the
hypothesis above, and we write $\Sal=\Sal(\faces L)$; its cubes in degree $n+1$ are the pairs
$(a,\sigma)$ with $a\in\Asd$ and $\sigma\in\ChS Ln$. The group $G=\Asd\sdp\Gamma'$ acts on every
$\Sal_n$ by
\[
(b,\gamma)\,(a,\kappa)=\bigl(b\,(\gamma\cdot a),\ \gamma\kappa\bigr),\qquad
(\gamma\kappa)_j=\gamma\kappa_j ;
\]
this action commutes with the face maps, and $\partial^{\Sal}$ is $G$-equivariant.
\end{definition}

The claims of the definition hold for the following reasons. If $j<j'$, then $\kappa_{j'}<\kappa_j$, so
$\kappa_j\sim\kappa_{j'}$ and the generators commute by (A1) of \cref{sec:raag}. A composite
$\kappa\circ\delta_j$ of a strictly decreasing map with an increasing map is strictly decreasing, so
(P7) of \cref{sec:precubical} applies. Left multiplication commutes with right multiplication by
$\ag{\kappa_j}^{[b]}$, and (P6) of \cref{sec:precubical} gives the equivariance. For $\faces L$,
$s\sim t$ in $\sdg L$ means $s\subsetneq t$ or $t\subsetneq s$, which is the hypothesis. For the action
of $G$: translation by $\gamma$ preserves strict inclusion, so $\gamma\kappa$ is strictly decreasing;
the action axioms follow from $gh=(b\,(\gamma\cdot c),\gamma\delta)$ for $g=(b,\gamma)$, $h=(c,\delta)$;
and by (E2) of \cref{sec:faces},
$b\,(\gamma\cdot a)\ag{\gamma\kappa_j}^{[b']}=b\,\bigl(\gamma\cdot(a\ag{\kappa_j}^{[b']})\bigr)$, so
the action commutes with the face maps and (P6) of \cref{sec:precubical} applies again.

For the toric complex of a simplicial complex, Papadima and Suciu
\cite[equation~(14)]{PapadimaSuciu2009} write the boundary of the equivariant chains of its universal
cover with the coefficients $v_r-1$.

\subsection{Acyclicity}\label{sec:salvetti-acyclic}

\paragraph{The Fox derivative.}\label{lem:fox}
Let $W$ be a set and $F(W)$ the free group on $W$, with the generators $x\in W$; let $k$ be a
commutative ring and $\lin kX$ the $k$-module of finitely supported functions $X\to k$, with basis
$\bas x$, $x\in X$. The group $F(W)$ acts on $\lin k{F(W)}$ and on $\lin k{F(W)\times W}$ by the
$k$-linear maps with $g\cdot\bas h=\bas{gh}$ and $g\cdot\bas{(h,x)}=\bas{(gh,x)}$. Let
$\partial^{\mathrm{Cay}}\colon\lin k{F(W)\times W}\to\lin k{F(W)}$ be the Cayley boundary of
\cref{sec:free}, $\partial^{\mathrm{Cay}}\bas{(g,x)}=\bas{gx}-\bas g$. The following hold.
\begin{enumerate}[label=(X\arabic*)]
\item There is a map $\fox\colon F(W)\to\lin k{F(W)\times W}$, the \emph{Fox derivative}, with
  \[
  \fox(gh)=\fox(g)+g\cdot\fox(h),\quad \fox(1)=0,\quad \fox(x)=\bas{(1,x)},\quad
  \fox(\inv g)=-\inv g\cdot\fox(g)
  \]
  for all $g,h\in F(W)$ and $x\in W$: $g\mapsto(\fox(g),g)$ is the homomorphism from $F(W)$ to the
  semidirect product $\lin k{F(W)\times W}\sdp F(W)$ with $x\mapsto(\bas{(1,x)},x)$.
\item $\partial^{\mathrm{Cay}}(g\cdot v)=g\cdot\partial^{\mathrm{Cay}}(v)$ for $g\in F(W)$ and
  $v\in\lin k{F(W)\times W}$, and $\partial^{\mathrm{Cay}}\fox(g)=\bas g-\bas1$ for $g\in F(W)$, by
  induction on $g$ from (X1).
\item The $k$-linear map $\lin k{F(W)}\to\lin k{F(W)\times W}$, $\bas g\mapsto\fox(g)$, is a left inverse
  of $\partial^{\mathrm{Cay}}$, since it maps $\bas{gx}-\bas g$ to $\fox(gx)-\fox(g)=\bas{(g,x)}$; in
  particular $\partial^{\mathrm{Cay}}$ is injective.
\item For $g,h\in F(W)$, $\bas g-\bas h=\partial^{\mathrm{Cay}}\bigl(h\cdot\fox(\inv hg)\bigr)$, by (X2).
\item Let $G$ be a group, $Q$ a set, $\pi\colon G\to Q$ and $s\colon Q\to G$ maps, and
  $y\in\lin kG$ with $\pi_*y=0$, where $\pi_*\colon\lin kG\to\lin kQ$ is the linear map with
  $\pi_*\bas g=\bas{\pi(g)}$. Then
  $y=\sum_{g\in G}y(g)\bigl(\bas g-\bas{s(\pi(g))}\bigr)$, since the right side is
  $y-s_*(\pi_*y)$.
\end{enumerate}

\begin{proposition}\label{prop:salvetti-acyclic}
Let $P$ and $\Theta$ be as in \cref{def:salvetti} and $k$ a field, and write $\partial=\partial^{\Sal(P)}$.
\begin{enumerate}[label=(\roman*)]
\item For every $m\in\N$ and every $z\in\lin k{\Sal(P)_{m+1}}$ with $\partial_mz=0$ there is
  $y\in\lin k{\Sal(P)_{m+2}}$ with $\partial_{m+1}y=z$.
\item For every $z\in\lin k{\Sal(P)_0}$ with $\aug(z)=0$ there is $y\in\lin k{\Sal(P)_1}$ with
  $\partial_0y=z$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $A=\raag\Theta$, and for $S\subseteq P$ let $C_n(S)$ be the chains supported on the cubes all of
whose labels lie in $S$. A cycle lies in $C_{m+1}(S)$ for a finite $S$, and we show by strong induction
on finite $S$, with respect to inclusion, that every cycle in $C_{m+1}(S)$ is the boundary of a chain in
$C_{m+2}(S)$. For $v\in S$ maximal, prepending $v$ to the cubes $(a,\tau)$ with all labels below $v$ is a
linear map $\mathrm{pre}_v$ with $\partial\,\mathrm{pre}_v(w)=\mathrm{sh}_v(w)-\mathrm{pre}_v(\partial w)$,
where $\mathrm{sh}_v\bas{(a,\tau)}=\bas{(a\ag v,\tau)}-\bas{(a,\tau)}$; this removes from a cycle of
degree $m+1$ its cubes with first label $v$, so the claim for $S$ in degree $m+1$ follows from the
claims for $\{u\in S:u<v\}$ in degree $m$ and for $S\setminus\{v\}$ in degree $m+1$. In degree one, a
cycle supported on the cubes with group coordinate in the image $A_S$ of the free group $F(S)$ is the
image of a Cayley chain of $F(S)$, which by (X3), (X4) and (X5) is a sum of translates of Fox
derivatives of elements of the kernel of $F(S)\to A$; this kernel is the normal closure of the relators
$x_ux_v\inv{x_u}\inv{x_v}$, $u\sim v$, the image of the Fox derivative of such a relator is, up to sign, the
boundary of the square $(1,(u,v))$ or $(1,(v,u))$, and by (X1) the elements whose Fox derivative has image a
boundary form a normal subgroup; translation by $A$ then covers every coset of $A_S$. In degree zero,
$\bas{(a,\emptyset)}-\bas{(1,\emptyset)}$ is a boundary for every $a\in A$, by induction on a word for
$a$, the edge $(1,(s))$ having boundary $\bas{(\ag s,\emptyset)}-\bas{(1,\emptyset)}$.
\end{proof}

\subsection{The twisting map}\label{sec:salvetti-twisting}

\begin{proposition}\label{prop:twisting}
Let $k$ be a field.
\begin{enumerate}[label=(\roman*)]
\item Let $X$ be a precubical set and $b\in\{0,1\}$. The linear maps
  $\partial^{X,b}_n\colon\lin k{X_{n+1}}\to\lin k{X_n}$,
  $\partial^{X,b}_n\bas x=\sum_{i\in\nset{n+1}}(-1)^i\bas{\fc ibx}$, satisfy
  $\partial^{X,b}_n\circ\partial^{X,b}_{n+1}=0$ for every $n\in\N$. We write $\bdz=\partial^{X,0}$, the
  \emph{one-sided boundary}.
\item Let $P$ and $\Theta$ be as in \cref{def:salvetti}. For $n\in\N$ and $j\in\nset n$ let
  $\shift j\colon\lin k{\Sal(P)_n}\to\lin k{\Sal(P)_n}$ be the linear map with
  $\shift j\bas{(a,\kappa)}=\bas{(a\ag{\kappa_j},\kappa)}$, and let
  \[
  \twist n=(\shift0-1)\circ(\shift1-1)\circ\dots\circ(\shift{n-1}-1),
  \]
  with $\twist0=\mathrm{id}$. Then $\twist n\circ\partial^{\Sal(P)}_n=\bdz_n\circ\twist{n+1}$ for every
  $n\in\N$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) For $x\in X_{n+2}$, $\partial^{X,b}_n\partial^{X,b}_{n+1}\bas x$ is the sum over the pairs $(i,j)$,
$i\in\nset{n+1}$, $j\in\nset{n+2}$, of $(-1)^{i+j}\bas{\fc ib\fc jbx}$. The map $(i,j)\mapsto(j,i+1)$ is a
bijection from the pairs with $j\le i$ onto the pairs with $j>i$; by \cref{def:precubical},
$\fc jb\fc{i+1}bx=\fc ib\fc jbx$ for $j\le i$, and the sign changes. So the two partial sums cancel.

(ii) Write $\Sal=\Sal(P)$ and, for a cube $x=(a,\kappa)\in\Sal_n$, $s_j(x)=(a\ag{\kappa_j},\kappa)$, so
that $\shift j=(s_j)_*$; let $\Phi_i=(\fc i0)_*\colon\lin k{\Sal_{n+1}}\to\lin k{\Sal_n}$. On
$\Sal_{n+1}$ we have $s_is_j=s_js_i$ for $i,j\in\nset{n+1}$, because $\ag{\kappa_i}$ and $\ag{\kappa_j}$
commute (\cref{def:salvetti}). For $i\in\nset{n+1}$, $j\in\nset n$ and $x\in\Sal_{n+1}$ we have
\[
\fc i0\bigl(s_{\delta_i(j)}x\bigr)=s_j\bigl(\fc i0x\bigr),\qquad
\fc i0(s_ix)=\fc i1x ,
\]
because the label of $\fc i0x$ at $j$ is $\kappa_{\delta_i(j)}$ and $\ag{\kappa_i}^{[0]}=1$; these
follow directly from the face formula of \cref{def:salvetti}. Consequently the maps
$\shift j-1$ pairwise commute, $\Phi_i\circ(\shift{\delta_i(j)}-1)=(\shift j-1)\circ\Phi_i$, and
\[
\partial^{\Sal}_n=\sum_{i\in\nset{n+1}}(-1)^i\,\Phi_i\circ(\shift i-1),\qquad
\bdz_n=\sum_{i\in\nset{n+1}}(-1)^i\,\Phi_i ,
\]
since $\Phi_i(\shift i-1)\bas x=\bas{\fc i1x}-\bas{\fc i0x}$. Composing the intertwining relation over
$j$ gives
\[
\Phi_i\circ\prod_{j\in\nset n}(\shift{\delta_i(j)}-1)=\twist n\circ\Phi_i ,
\]
the products taken in increasing order of $j$. For an ordered product of pairwise commuting factors
$f_0,\dots,f_n$, $f_0\cdots f_n=f_i\cdot\prod_{j\in\nset n}f_{\delta_i(j)}$; hence
$\twist{n+1}=(\shift i-1)\circ\prod_j(\shift{\delta_i(j)}-1)$, and $(\shift i-1)$ commutes with the
product. Therefore
\[
\twist n\circ\Phi_i\circ(\shift i-1)=\Phi_i\circ\prod_j(\shift{\delta_i(j)}-1)\circ(\shift i-1)
=\Phi_i\circ\twist{n+1},
\]
and summing over $i$ with the signs $(-1)^i$ gives $\twist n\circ\partial^{\Sal}_n=\bdz_n\circ\twist{n+1}$.
\end{proof}

\subsection{Collapse onto the Salvetti cover}\label{sec:cubes-collapse}

From here on $k$ is a field, and the cellular chain complexes $\lin k{(\Cub R)_\bullet}$ of the cube
complex of \cref{def:cube-complex} and $\lin k{\Sal_\bullet}$ carry the boundary $\partial$ of (P5) of
\cref{sec:precubical}. We use the notation of \cref{sec:cubes}: $A=\Asd$, $F=\Fr r$ with the letters
$x_0,\dots,x_{r-1}$, and $D=\faces L\sqcup\{x_0,\dots,x_{r-1}\}$. The $n$-cubes of $\Sal$ are the pairs
$(a,\sigma)$ with $a\in A$ and $\sigma\colon\nset n\to\faces L$ strictly decreasing.

\begin{definition}\label{def:collapse}
A cube $x=((a,t),\kappa)$ of $\Cub R$ is \emph{horizontal} if every label $\kappa_j$ is a face; then
$\kappa=\sigma$ is a strictly decreasing sequence of faces, and $\tau(x)=(a,\sigma)$ is a cube of $\Sal$
of the same dimension. The \emph{collapse} is the linear map
\[
\collapse_n\colon\lin k{(\Cub R)_n}\to\lin k{\Sal_n},\qquad
\collapse_n\bas x=\bas{\tau(x)}\ \text{if $x$ is horizontal},\quad\collapse_n\bas x=0\ \text{otherwise}.
\]
Let $L$ be $\Fr r$-invariant, so that $F$ acts on $\faces L$, and let $c_F(s)\in F$ and $\rho_F(s)$ be
the orbit coordinate and the orbit representative of a face $s$ for this action
(\cref{def:orbit-coordinate}), so $c_F(s)\rho_F(s)=s$. For a face $u$ let $w(u)\in u$ be a chosen
element. The \emph{base vertex} and the \emph{base point} of a face $s$ are
\[
v_0(s)=c_F(s)\,w(\rho_F(s))\in s,\qquad \chainbase(s)=\oc{v_0(s)}\in\tree Rs ,
\]
and for a strictly decreasing $\sigma\colon\nset n\to\faces L$ we put $\chainbase(\sigma)=1$ if $n=0$
and $\chainbase(\sigma)=\chainbase(\sigma_{n-1})$ if $n\ge1$. Then $\chainbase(\sigma)\in\tree R{\sigma_j}$
for every $j$, since $\sigma_{n-1}\subseteq\sigma_j$ and tree sets are monotone ((W1) of
\cref{sec:faces-trees}). The \emph{lift} of a cube $y=(a,\sigma)$ of $\Sal$ is the horizontal cube
$\liftc(y)=((a,\chainbase(\sigma)),\sigma)$ of $\Cub R$, and $\liftc_n\colon\lin k{\Sal_n}\to
\lin k{(\Cub R)_n}$ is its linear extension. We have $\tau(\liftc(y))=y$.
\end{definition}

\begin{lemma}\label{lem:collapse}
Let $R\in\N$ and $k$ a field.
\begin{enumerate}[label=(\roman*)]
\item Faces of horizontal cubes are horizontal, and $\tau(\fc jbx)=\fc jb\tau(x)$ for horizontal $x$. For
  every $n$, $\collapse_n\circ\partial_n=\partial_n\circ\collapse_{n+1}$.
\item Let $L$ be $\Fr r$-invariant. Then $\collapse_n\circ\liftc_n$ is the identity for every $n$; in
  particular every $\collapse_n$ is surjective.
\item Let $L$ be $\Fr r$-invariant, assume (H1), let $\Gamma'\le F$ and let $G=\Asd\sdp\Gamma'$ act on
  the cubes of $\Sal$ as in \cref{def:salvetti}. Then the boundary of $\lin k{(\Cub R)_\bullet}$ and the
  maps $\collapse_n$ are $G$-equivariant, and for every $n$ the map $\liftc_{n+1}$ is $G$-equivariant:
  $\liftc(g\cdot y)=g\cdot\liftc(y)$ for $y\in\Sal_{n+1}$.
\item Let $L$ be $\Fr r$-invariant. For every $n\in\N$ the map $\liftc\colon\Sal_n\to(\Cub R)_n$ is
  injective.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) A face of $x$ has the labels $\kappa\circ\delta_j$, and for a face label $s=\kappa_j$ the first
coordinate of $p\cdot\gen(s)^b$ is $a\ag s^b$, which is the first coordinate of $\fc jb\tau(x)$
(\cref{def:salvetti}). For the chain map identity it suffices to evaluate on $\bas x$, where
$\partial\bas x=\sum_j(-1)^j(\bas{\fc j1x}-\bas{\fc j0x})$. If $x$ is horizontal, $\collapse$ maps every
term to the corresponding term of $\partial\bas{\tau(x)}$. If $x$ is not horizontal, then
$\collapse\bas x=0$, and some label $\kappa_p=x_i$ is a letter. Both faces $\fc p0x$ and $\fc p1x$ are
horizontal, since $\kappa$ has at most one letter, and $\tau(\fc p1x)=\tau(\fc p0x)$, since
$\gen(x_i)=(1,x_i)$ does not change the first coordinate; so the term of index $p$ is mapped to $0$.
For $q\ne p$ the faces $\fc q0x$, $\fc q1x$ still carry the letter $x_i$, so they are not horizontal and
are mapped to $0$.

(ii) $\collapse\bas{\liftc(y)}=\bas{\tau(\liftc(y))}=\bas y$, since $\liftc(y)$ is horizontal.

(iii) The action of $G$ on $\Cub R$ commutes with the face maps (\cref{lem:cube-action}), so its
boundary is equivariant by (P6) of \cref{sec:precubical}.
An element $g=(u,\gamma)$ maps face labels to face labels and letters to letters, so $g\cdot x$ is
horizontal if and only if $x$ is, and $\tau(g\cdot x)=(u\,(\gamma\cdot a),\gamma\sigma)=g\cdot\tau(x)$;
hence $\collapse$ is equivariant. Under (H1), $\gamma\mapsto\gamma s$ is injective for every face $s$
((E3) of \cref{sec:faces}), so $c_F(\gamma s)=\gamma c_F(s)$ (\cref{lem:word-balls}(v)); moreover
$\rho_F(\gamma s)=\rho_F(s)$. Hence $v_0(\gamma s)=\gamma v_0(s)$, and
$\chainbase(\gamma s)=\oc{\gamma v_0(s)}=\gamma\,\chainbase(s)$ by \cref{lem:word-balls}(v). For
$\sigma$ of length $n+1$ this gives $\chainbase(\gamma\sigma)=\gamma\,\chainbase(\sigma)$, so
$\liftc(g\cdot y)=((u\,(\gamma\cdot a),\gamma\chainbase(\sigma)),\gamma\sigma)=g\cdot\liftc(y)$ for
$y=(a,\sigma)\in\Sal_{n+1}$, and $\liftc_{n+1}$ is equivariant.

(iv) $\liftc(a,\kappa)$ has $a$ as the first coordinate of its vertex and the faces $\kappa_j$ as its
labels, so $(a,\kappa)$ can be read off from $\liftc(a,\kappa)$.
\end{proof}

\begin{proposition}\label{prop:cube-acyclic}
Let $L$ be $\Fr r$-invariant, let $\Rz\in\N$ bound the edge lengths of $L$, let $\Rz\le R$ and let $k$
be a field.
\begin{enumerate}[label=(\roman*)]
\item For every $n\in\N$ the collapse $\collapse$ is exact on its kernel at $n$ with respect to the
  boundary of $\lin k{(\Cub R)_\bullet}$ (\cref{def:chain-map}).
\item For every $n\in\N$ and $z\in\lin k{(\Cub R)_{n+1}}$ with $\partial_nz=0$ there is
  $y\in\lin k{(\Cub R)_{n+2}}$ with $\partial_{n+1}y=z$.
\item For every $z\in\lin k{(\Cub R)_0}$ with $\aug(z)=0$ there is $y\in\lin k{(\Cub R)_1}$ with
  $\partial_0y=z$.
\end{enumerate}
\end{proposition}

\begin{proof}
Fix $m\in\N$, $a\in A$ and a strictly decreasing $\sigma\colon\nset m\to\faces L$. An element $t\in F$ is
a \emph{tree vertex} for $\sigma$ if $t\in\tree R{\sigma_j}$ for every $j$, and a pair
$(t,i)\in F\times\nset r$ is a \emph{tree edge} for $\sigma$ if $t,tx_i\in\tree R{\sigma_j}$ for every
$j$. For a tree vertex $t$ the horizontal cube $\eta(t)=((a,t),\sigma)$ lies in $(\Cub R)_m$, and for a
tree edge $(t,i)$ the cube $\zeta(t,i)=((a,t),(\sigma_0,\dots,\sigma_{m-1},x_i))$ lies in
$(\Cub R)_{m+1}$; it is not horizontal. Its last faces are $\fc m b\zeta(t,i)=\eta(tx_i^b)$, and its
other faces carry the letter $x_i$ and are not horizontal. Conversely every horizontal $m$-cube is an
$\eta(t)$ for some $a,\sigma$, and every $(m+1)$-cube $y$ that is not horizontal is a $\zeta(t,i)$: its
letter is its last label, since a letter precedes nothing, and the other labels are faces.

The fibre of the collapse over the cube $(a,\sigma)$ of $\Sal$ is thus a piece of the Cayley graph of
$F$. For $m\ge1$, since $\sigma_{m-1}\subseteq\sigma_j$ for every $j$, monotonicity ((W1) of
\cref{sec:faces-trees}) shows that the tree vertices are the elements of the finite union
$\tree R{\sigma_{m-1}}$ of word balls (\cref{def:tree-set}) and the tree edges are the edges of the
Cayley graph with both ends in it; for $m=0$ every element and every pair qualify. By
\cref{lem:tree-diameter}(ii), every tree vertex is joined to the base point $\chainbase(\sigma)$ by tree
edges, in the sense that $\bas t-\bas{\chainbase(\sigma)}$ is the Cayley boundary of a chain on tree
edges. The map $U$ below contracts the fibre onto the lift $\eta(\chainbase(\sigma))$ along such
chains, which the Fox derivative supplies.

Let $P_n$ be the projection of $\lin k{(\Cub R)_n}$ onto the span of the horizontal cubes, so
$P_n\bas x=\bas x$ for horizontal $x$ and $P_n\bas x=0$ otherwise; $P_0$ is the identity. Let
$\eta_*\colon\lin kF\to\lin k{(\Cub R)_m}$ map $\bas t$ to $\bas{\eta(t)}$ for a tree vertex and to $0$
otherwise, and let $\zeta_*\colon\lin k{F\times\nset r}\to\lin k{(\Cub R)_{m+1}}$ map $\bas{(t,i)}$ to
$\bas{\zeta(t,i)}$ for a tree edge and to $0$ otherwise. With the Cayley boundary
$\partial^F\bas{(t,i)}=\bas{tx_i}-\bas t$ of \cref{sec:salvetti-acyclic}, for $W=\nset r$, only the faces
of index $m$ survive $P_m$, and
\begin{equation*}\tag{Pr}
P_m\partial_m\bas{\zeta(t,i)}=(-1)^m\bigl(\bas{\eta(tx_i)}-\bas{\eta(t)}\bigr)
=(-1)^m\eta_*\partial^F\bas{(t,i)},
\end{equation*}
hence $P_m\partial_m\zeta_*w=(-1)^m\eta_*\partial^Fw$ for every $w$ supported on tree edges. Also
$\collapse_{m+1}\circ\zeta_*=0$, since the cubes $\zeta(t,i)$ are not horizontal.

Let $\fox\colon F\to\lin k{F\times\nset r}$ be the Fox derivative of (X1) of
\cref{sec:salvetti-acyclic}, with $\fox(gh)=\fox(g)+g\cdot\fox(h)$, $\fox(x_i)=\bas{(1,i)}$ and
$\partial^F\fox(g)=\bas g-\bas1$ ((X2)). Define
$U_n\colon\lin k{(\Cub R)_n}\to\lin k{(\Cub R)_{n+1}}$ by
\[
U_n\bas{\eta(t)}=(-1)^n\zeta_*\bigl(\fox(t)-\fox(\chainbase(\sigma))\bigr)
\]
on a horizontal cube $\eta(t)=((a,t),\sigma)$ and $U_n\bas x=0$ on the other cubes; in defining $U_n$,
we use the preceding construction with $m=n$ and the Artin coordinate and horizontal labels of its input
cube.

Claim 1: if $t$ is a tree vertex for $\sigma$, then $\fox(t)-\fox(\chainbase(\sigma))$ is supported on
tree edges for $\sigma$. For $m=0$ every pair is a tree edge. For $m\ge1$ let $s=\sigma_{m-1}$. By
\cref{lem:tree-diameter}(ii) for the face $s$ and the vertex $v_0(s)\in s$, which uses that $\Rz$ bounds
the edge lengths and $\Rz\le R$, there is $w$ supported on pairs $(g,i)$ with $g,gx_i\in\tree Rs$ and
$\partial^Fw=\bas t-\bas{\chainbase(\sigma)}$. Since also
$\partial^F(\fox(t)-\fox(\chainbase(\sigma)))=\bas t-\bas{\chainbase(\sigma)}$ and $\partial^F$ is
injective ((X3) of \cref{sec:salvetti-acyclic}), $\fox(t)-\fox(\chainbase(\sigma))=w$. As
$s\subseteq\sigma_j$ for every $j$, $\tree Rs\subseteq\tree R{\sigma_j}$, and the pairs in the support of
$w$ are tree edges for $\sigma$.

We now prove three identities. Note that $\chainbase(\sigma)$ is a tree vertex for $\sigma$
(\cref{def:collapse}) and $\liftc(\tau(\eta(t)))=\eta(\chainbase(\sigma))$.

(a) $P_n\circ\partial_n\circ U_n=P_n-\liftc_n\circ\collapse_n$. On a horizontal cube $\eta(t)$ of
dimension $n$, by Claim 1 and (Pr),
\[
P_n\partial_nU_n\bas{\eta(t)}=(-1)^n(-1)^n\eta_*\partial^F\bigl(\fox(t)-\fox(\chainbase(\sigma))\bigr)
=\bas{\eta(t)}-\bas{\eta(\chainbase(\sigma))},
\]
which is $P_n\bas{\eta(t)}-\liftc_n\collapse_n\bas{\eta(t)}$. On a cube that is not horizontal both sides
vanish.

(b) $U_m\circ P_m\circ\partial_m\circ(1-P_{m+1})=1-P_{m+1}$ on $\lin k{(\Cub R)_{m+1}}$. On a horizontal
cube both sides vanish. A cube that is not horizontal is a $\zeta(t,i)$, and by
(Pr) and the definition of $U_m$,
\[
U_mP_m\partial_m\bas{\zeta(t,i)}=(-1)^m(-1)^m\zeta_*\bigl(\fox(tx_i)-\fox(\chainbase(\sigma))
-\fox(t)+\fox(\chainbase(\sigma))\bigr)=\zeta_*(t\cdot\fox(x_i))=\bas{\zeta(t,i)},
\]
using $\fox(tx_i)=\fox(t)+t\cdot\fox(x_i)$ and $t\cdot\bas{(1,i)}=\bas{(t,i)}$.

(c) $\collapse_{m+1}\circ U_m=0$, since $U_m$ takes values in the span of the cubes $\zeta(t,i)$.

Claim 2. Let $d$ be a graded complex on spaces $C_n$ and let $\kappa_n\colon C_n\to C'_n$, $n\in\N$, be
linear maps.
\begin{enumerate}[label=(\roman*)]
\item Let $d$ be a complex, let $P_n\colon C_n\to C_n$, $s_n\colon C'_n\to C_n$ and
  $\Phi_n\colon C_n\to C_{n+1}$, $n\in\N$, be linear maps, and let $n\in\N$. If
  \[
  P_{n+1}\circ d_{n+1}\circ\Phi_{n+1}=P_{n+1}-s_{n+1}\circ\kappa_{n+1},\qquad
  \Phi_n\circ P_n\circ d_n\circ(1-P_{n+1})=1-P_{n+1},\qquad
  \kappa_{n+2}\circ\Phi_{n+1}=0,
  \]
  then $\kappa$ is exact on its kernel at $n+1$ with respect to $d$.
\item Let $s\colon C'_0\to C_0$ and $\Phi\colon C_0\to C_1$ be linear maps. If
  $d_0\circ\Phi=1-s\circ\kappa_0$ and $\kappa_1\circ\Phi=0$, then $\kappa$ is exact on its kernel at
  $0$ with respect to $d$.
\end{enumerate}
For (i), let $z\in\cyc d{n+1}$ with $\kappa_{n+1}z=0$ and put $y=\Phi_{n+1}z$, so that
$\kappa_{n+2}y=0$; the first identity gives $P_{n+1}(z-d_{n+1}y)=0$, and $d_n(z-d_{n+1}y)=0$, so the
second identity applied to $u=z-d_{n+1}y$ gives $u=\Phi_nP_nd_nu=0$, that is, $d_{n+1}y=z$. For (ii),
$y=\Phi z$ satisfies $\kappa_1y=0$ and $d_0y=z-s(\kappa_0z)=z$.

(i) For $n=0$, (a) with $P_0=1$ reads $\partial_0U_0=1-\liftc_0\collapse_0$, and with (c) Claim 2(ii)
applies with $s=\liftc_0$ and $\Phi=U_0$. For $n+1$, Claim 2(i) applies with $P$, $s=\liftc$ and
$\Phi=U$: its three hypotheses are (a) at $n+1$, (b) at $n$ and (c) at $n+1$, and $\partial$ is a
complex ((P5) of \cref{sec:precubical}).

(ii) By \cref{lem:collapse}, $\collapse$ is a surjective chain map; by (i) it is exact on its kernel at
$n+1$, and every $(n+1)$-cycle of $\lin k{\Sal_\bullet}$ is a boundary (\cref{prop:salvetti-acyclic}).
\Cref{lem:exact-kernel}(ii) gives the claim.

(iii) Every vertex is horizontal, so $\aug(\collapse_0z)=\aug(z)=0$, and by \cref{prop:salvetti-acyclic}
$\collapse_0z=\partial_0w$ for some $w$; write $w=\collapse_1w'$ (\cref{lem:collapse}(ii)). Then
$\collapse_0(z-\partial_0w')=\collapse_0z-\partial_0\collapse_1w'=0$, and by (i) at $0$ there is $y$ with
$\partial_0y=z-\partial_0w'$. Hence $z=\partial_0(y+w')$.
\end{proof}

\subsection{Orbits of the action of \texorpdfstring{$G$}{G}}\label{sec:salvetti-orbits}

From now on $\Fr r$ acts on $V$, $L$ is an $\Fr r$-invariant simplicial complex on $V$, $\Gamma'\le\Fr r$,
$G=\Asd\sdp\Gamma'$, and $G$ acts on $\Sal=\Sal(\faces L)$ as in \cref{def:salvetti}. The group $\Fr r$,
and by restriction every subgroup of it, acts on $\ChS Ln$ as in \cref{def:chain-set}. For a cube
$y=(a,\kappa)$ we write $\mu(y)=\kappa\in\ChS L0$ when $y\in\Sal_1$.

\begin{lemma}\label{lem:salvetti-free}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item Assume (H1). If $g\in G$, $n\in\N$ and $y\in\Sal_{n+1}$ satisfy $gy=y$, then $g=1$.
\item Assume (H1). If $\gamma\in\Gamma'$ and $\sigma\in\ChS L0$ satisfy $\gamma\sigma=\sigma$, then
  $\gamma=1$.
\item $\card{\lorb G{\Sal_1}}=\card{\lorb{\Gamma'}{\ChS L0}}$.
\item $\lorb G{\Sal_0}$ is finite.
\item Assume (H1), (H2), (H3) and that $\Gamma'$ has finite index in $\Fr r$. Then $\lorb G{\Sal_n}$ is
  finite for every $n\in\N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $g=(b,\gamma)$ and $y=(a,\kappa)$. Comparing first labels, $\gamma\kappa_0=\kappa_0$, so
$\gamma=1$ by (E3) of \cref{sec:faces}. Comparing group coordinates, $ba=a$, so $b=1$.

(ii) Comparing the entries at $0$, $\gamma\sigma_0=\sigma_0$, and (E3) of \cref{sec:faces} gives
$\gamma=1$.

(iii) The map $\Sal_1\to\ChS L0$, $y\mapsto\mu(y)$, satisfies $\mu(gy)=\gamma\mu(y)$ for $g=(b,\gamma)$,
so it induces a map $\lorb G{\Sal_1}\to\lorb{\Gamma'}{\ChS L0}$. It is surjective, since $\mu(1,\sigma)
=\sigma$. It is injective: if $\mu(y)=\gamma\mu(y')$ with $y=(a,\kappa)$, $y'=(a',\kappa')$, then
$g=(a\,\inv{(\gamma\cdot a')},\gamma)$ satisfies $gy'=(a\,\inv{(\gamma\cdot a')}(\gamma\cdot a'),\gamma\kappa')=y$.
A bijection preserves the number of elements, with the convention for infinite sets.

(iv) Any two vertices $(a,\emptyset)$ and $(a',\emptyset)$ lie in one orbit: $\inl(a\inv{a'})$ maps the
second to the first. So $\lorb G{\Sal_0}$ has at most one element.

(v) For $n=0$ this is (iv). For $n\ge1$, the lift $\liftc$ to the cube complex $\Cub0$ is
$G$-equivariant in positive degrees under (H1) (\cref{lem:collapse}(iii)), so it induces a map
$\lorb G{\Sal_n}\to\lorb G{(\Cub0)_n}$; this map is injective, since $\liftc(y)=g\,\liftc(y')=\liftc(gy')$
implies $y=gy'$ by \cref{lem:collapse}(iv). The target is finite by \cref{prop:finiteness}(iii).
\end{proof}

For $a\in\Asd$ and $\sigma\in\ChS Ln$ the pair $(a,\sigma)$ is a cube of $\Sal_{n+1}$, and
$g\,(a,\sigma)=\bigl(b\,(\gamma\cdot a),\gamma\sigma\bigr)$ for $g=(b,\gamma)\in G$.

\begin{proposition}\label{prop:orbit-decomposition}
Let $\Lambda$ be a normal subgroup of $G$, $\LF\Lambda$ as in \cref{def:semidirect}, and $n\in\N$.
\begin{enumerate}[label=(\roman*)]
\item If $a\in\Asd$, $\gamma\in\Gamma'$ and $\inr(\gamma)\in\Lambda$, then
  $(a\,\inv{(\gamma\cdot a)},\gamma)\in\Lambda$.
\item If $a\in\Asd$, $\gamma\in\LF\Lambda$ and $\sigma\in\ChS Ln$, then $(a,\gamma\sigma)$ and $(a,\sigma)$
  lie in the same $\Lambda$-orbit.
\item If $a\in\Asd$ and $g=(b,\gamma)\in\Lambda$ satisfy $b\,(\gamma\cdot a)=a$, then
  $\inr(\gamma)\in\Lambda$.
\item The map
  \[
  \iota_n\colon\lorb\Lambda{\Sal_0}\times\lorb{\LF\Lambda}{\ChS Ln}\to\lorb\Lambda{\Sal_{n+1}},\qquad
  (o,c)\mapsto\Lambda\bigl(a_o,c_{\mathrm{out}}\bigr),
  \]
  where $a_o$ is the group coordinate of $o_{\mathrm{out}}$, is a bijection.
\item For $o\in\lorb\Lambda{\Sal_0}$, $c\in\ChS L{n+1}$ and $i\in\nset{n+2}$,
  $\Lambda\,\fc i0(a_o,c)=\iota_n\bigl(o,\LF\Lambda\,(c\circ\delta_i)\bigr)$.
\item If $\lorb\Lambda{\Sal_0}$ and $\lorb{\LF\Lambda}{\ChS Ln}$ are finite, then $\lorb\Lambda{\Sal_{n+1}}$
  is finite, and for every field $k$ there is a linear isomorphism
  \[
  e_n\colon\lin k{\lorb\Lambda{\Sal_{n+1}}}\to\bigl(\lin k{\lorb{\LF\Lambda}{\ChS Ln}}\bigr)^{\lorb\Lambda{\Sal_0}}
  \]
  with $e_n(v)_o(c)=v(\iota_n(o,c))$; it maps $\bas{\iota_n(o,c)}$ to the family with entry $\bas c$ at
  $o$ and $0$ elsewhere.
\item Let $k$ be a field. The one-sided boundary $\bdz$ of $\Sal$ is $G$-equivariant, and the ordered
  boundary $\partial^{\mathcal C}$ of the sets $\ChS Ln$ (\cref{lem:cones}) is $\Fr r$-equivariant.
\item Let $k$ be a field, and assume that $\lorb\Lambda{\Sal_0}$ and every
  $\lorb{\LF\Lambda}{\ChS L{n'}}$, $n'\in\N$, are finite. Then
  \[
  e_n\circ\descend\Lambda{\bdz_{n+1}}=\bigl(\descend{\LF\Lambda}{\partial^{\mathcal C}_n}\bigr)^{\lorb\Lambda{\Sal_0}}\circ e_{n+1},
  \]
  with $e_n$, $e_{n+1}$ as in (vi), and for every $m\in\N$
  \[
  \bt{\descend\Lambda\bdz}{m+2}=\card{\lorb\Lambda{\Sal_0}}\cdot\bt{\descend{\LF\Lambda}{\partial^{\mathcal C}}}{m+1}.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The element is $\inl(a)\,\inr(\gamma)\,\inv{\inl(a)}$: indeed
$(a,1)(1,\gamma)(\inv a,1)=(a,\gamma)(\inv a,1)=(a\,(\gamma\cdot\inv a),\gamma)$. It lies in $\Lambda$ by
normality.

(ii) Write $\gamma\in\LF\Lambda$ as an element $\gamma'\in\Gamma'$ with $\inr(\gamma')\in\Lambda$. The
element $g=(a\,\inv{(\gamma'\cdot a)},\gamma')\in\Lambda$ of (i) maps $(a,\sigma)$ to
$(a\,\inv{(\gamma'\cdot a)}(\gamma'\cdot a),\gamma'\sigma)=(a,\gamma\sigma)$.

(iii) One computes $\inv{\inl(a)}\,g\,\inl(a)=(\inv a\,b\,(\gamma\cdot a),\gamma)=(1,\gamma)$, using
$b\,(\gamma\cdot a)=a$; it lies in $\Lambda$ by normality.

(iv) Injectivity. Let $\iota_n(o,c)=\iota_n(o',c')$, so that $g\,(a_{o'},c'_{\mathrm{out}})=
(a_o,c_{\mathrm{out}})$ for some $g=(b,\gamma)\in\Lambda$, that is, $b\,(\gamma\cdot a_{o'})=a_o$ and
$\gamma c'_{\mathrm{out}}=c_{\mathrm{out}}$. The first identity says $g\,(a_{o'},\emptyset)=(a_o,\emptyset)$,
so $o=o'$. Then (iii), applied to $a=a_o$, gives $\inr(\gamma)\in\Lambda$, so $\gamma\in\LF\Lambda$, and
the second identity gives $c=c'$. Surjectivity. Let $x=(a,\sigma)\in\Sal_{n+1}$, let $o$ be the orbit of
$(a,\emptyset)$, and let $h=(b,\gamma)\in\Lambda$ with $h\,(a,\emptyset)=o_{\mathrm{out}}$, that is,
$a_o=b\,(\gamma\cdot a)$. Let $c$ be the $\LF\Lambda$-orbit of $\gamma\sigma$, and $l\in\LF\Lambda$ with
$l\gamma\sigma=c_{\mathrm{out}}$. By (ii), $(a_o,c_{\mathrm{out}})=(a_o,l\gamma\sigma)$ lies in the orbit of
$(a_o,\gamma\sigma)=h\,x$, which is the orbit of $x$. So $\iota_n(o,c)=\Lambda x$.

(v) The face is $\fc i0(a_o,c)=(a_o,c\circ\delta_i)$. Let $c'=\LF\Lambda\,(c\circ\delta_i)$ and
$l\in\LF\Lambda$ with $l\,(c\circ\delta_i)=c'_{\mathrm{out}}$; by (ii), $(a_o,c'_{\mathrm{out}})$ and
$(a_o,c\circ\delta_i)$ lie in one $\Lambda$-orbit, which is the claim.

(vi) Finiteness follows from (iv). The map $e_n$ is linear and has the inverse
$w\mapsto\bigl(y\mapsto w_{o(y)}(c(y))\bigr)$, where $(o(y),c(y))=\inv{\iota_n}(y)$. Evaluating $e_n\bas{\iota_n(o,c)}$
at $(o',c')$ gives $1$ if $\iota_n(o',c')=\iota_n(o,c)$, that is, if $(o',c')=(o,c)$, and $0$ otherwise.

(vii) For $g\in G$ and $y\in\Sal_{n+1}$, $\bdz\bas{gy}=\sum_i(-1)^i\bas{\fc i0(gy)}=\sum_i(-1)^i\bas{g\,\fc
i0y}=\act g(\bdz\bas y)$, since the action commutes with the face maps (\cref{def:salvetti}), and
(D1) of \cref{sec:carriers} applies. The second claim is \cref{lem:cones}(iii), since
$(\gamma\sigma)(i)=\gamma\,\sigma(i)$.

(viii) Write $I=\lorb\Lambda{\Sal_0}$. It suffices to check the identity on a basis vector
$\bas{\iota_{n+1}(o,c)}$ of $\lin k{\lorb\Lambda{\Sal_{n+2}}}$. By (D3) of \cref{sec:carriers} and the
equivariance of $\bdz$, $\descend\Lambda{\bdz_{n+1}}\bas{\iota_{n+1}(o,c)}=\proj\Lambda\bigl(\bdz_{n+1}\bas{(a_o,c_{\mathrm{out}})}\bigr)
=\sum_i(-1)^i\bas{\Lambda\fc i0(a_o,c_{\mathrm{out}})}$, and by (v) this is
$\sum_i(-1)^i\bas{\iota_n(o,\LF\Lambda(c_{\mathrm{out}}\circ\delta_i))}$.
Its image under $e_n$ is the family with entry $\sum_i(-1)^i\bas{\LF\Lambda(c_{\mathrm{out}}\circ\delta_i)}
=\descend{\LF\Lambda}{\partial^{\mathcal C}_n}\bas c$ at $o$ and $0$ elsewhere. On the other side,
$e_{n+1}\bas{\iota_{n+1}(o,c)}$ is the family with entry $\bas c$ at $o$ and $0$ elsewhere, and
$(\descend{\LF\Lambda}{\partial^{\mathcal C}_n})^I$ maps it to the same family, by
\cref{lem:powers-shift}(iii).

For the Betti numbers let $\tilde d$ be the graded complex with spaces $\lin k{\lorb\Lambda{\Sal_{n+1}}}$
and maps $\descend\Lambda{\bdz_{n+1}}$. By \cref{lem:powers-shift}(iv),
$\bt{\descend\Lambda\bdz}{m+2}=\bt{\tilde d}{m+1}$. The isomorphisms $e_n$ intertwine $\tilde d$ with
$(\descend{\LF\Lambda}{\partial^{\mathcal C}})^I$, so by \cref{lem:homotopy}(iv) these have the same Betti
numbers. The graded complex $\descend{\LF\Lambda}{\partial^{\mathcal C}}$ is a complex by (vii),
\cref{lem:cones}(ii) and (D5) of \cref{sec:carriers}, and its spaces are finite-dimensional by hypothesis;
so \cref{lem:powers-shift}(ii) gives $\bt{(\descend{\LF\Lambda}{\partial^{\mathcal C}})^I}{m+1}=\card
I\cdot\bt{\descend{\LF\Lambda}{\partial^{\mathcal C}}}{m+1}$.
\end{proof}

\begin{lemma}\label{lem:normalisation}
Let $\Lambda\le G$ and write $\Lambda'=\inv\inr(\Lambda)\le\Gamma'$.
\begin{enumerate}[label=(\roman*)]
\item If $\Lambda$ is normal in $G$, then
  $\card{\lorb\Lambda{\Sal_0}}\cdot\idx{\Gamma'}{\Lambda'}=\idx G\Lambda$.
\item Assume that $\Lambda$ is normal in $G$ and that $\lorb\Lambda{\Sal_0}$ and every
  $\lorb\Lambda{\Sal_n}$, $n\in\N$, are finite. Then $\lorb{\LF\Lambda}{\ChS Ln}$ is finite for every
  $n\in\N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $x_0=(1,\emptyset)\in\Sal_0$ and $H=\inr(\Gamma')$. By the formula for the action,
$(b,\gamma)x_0=(b,\emptyset)$, so $G$ acts transitively on $\Sal_0$ and the stabiliser of $x_0$ is
$H$. Hence $gx_0$ and $g'x_0$ lie in the same $\Lambda$-orbit if and only if $\inv g\lambda g'\in H$ for
some $\lambda\in\Lambda$, that is, as $\Lambda$ is normal, if and only if $\inv gg'\in H\Lambda$, a
subgroup. So $gH\Lambda\mapsto\Lambda gx_0$ is a bijection from $G/H\Lambda$ onto $\lorb\Lambda{\Sal_0}$,
and $\card{\lorb\Lambda{\Sal_0}}=\idx G{H\Lambda}$. Moreover $\idx{H\Lambda}\Lambda=\idx H{H\cap\Lambda}$,
which is $\idx{\Gamma'}{\Lambda'}$ since $\inr$ is injective, and
$\idx G\Lambda=\idx G{H\Lambda}\cdot\idx{H\Lambda}\Lambda$, with the convention that an infinite index
is $0$. (ii) holds because $c\mapsto\iota_n(o_0,c)$, $o_0$ the orbit of $(1,\emptyset)$, is injective
by \cref{prop:orbit-decomposition}(iv).
\end{proof}

\subsection{The kernel of the descended twist}\label{sec:salvetti-kernel}

The bound of \cref{prop:twist-kernel} holds in every characteristic, also in a characteristic dividing
the orders of the images of the generators $\ag s$ in $G/\Lambda$. Its proof uses only that each
descended shift is induced by a permutation of the finite set $\lorb\Lambda{\Sal_n}$ without cycles of
length less than $N$, and that the kernel of $\tau_*-1$, for a permutation $\tau$, consists of the
functions constant on the cycles of $\tau$; the twist is a product of $n$ such factors.

\begin{proposition}\label{prop:twist-kernel}
Let $k$ be a field and write $\shift j$, $\twist n$ for the maps of \cref{prop:twisting} on $\Sal$.
\begin{enumerate}[label=(\roman*)]
\item The maps $\shift j$ and $\twist n$ on $\lin k{\Sal_n}$ are $G$-equivariant.
\item Assume (H1). Let $\Lambda$ be a normal subgroup of $G$ such that $\lorb\Lambda{\Sal_n}$ is
  finite, and let $N\in\N$ be such that $\inl(\ag s^m)\notin\Lambda$ for every face $s$ of $L$ and every
  $m\in\N$ with $0<m<N$. Then
  \[
  N\cdot\dim_k\ker\bigl(\descend\Lambda{\twist n}\bigr)\le n\cdot\card{\lorb\Lambda{\Sal_n}} .
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let $g=(b,\gamma)\in G$ and $y=(a,\kappa)\in\Sal_n$, and write $s_j(y)=(a\ag{\kappa_j},\kappa)$. Then
$s_j(gy)=\bigl(b\,(\gamma\cdot a)\ag{\gamma\kappa_j},\gamma\kappa\bigr)=g\,s_j(y)$, by
(E2) of \cref{sec:faces}, so $\shift j$ is equivariant by (D1) of \cref{sec:carriers}. Differences with
the identity and composites of equivariant maps are equivariant, so $\shift j-1$ and $\twist n$ are
equivariant.

(ii) We use four facts.

\emph{(a) Invariants of a permutation.} Let $\tau$ be a permutation of a finite set $X$ such that
$\tau^mx\ne x$ for all $x\in X$ and $0<m<N$. Then $N\cdot\dim_k\ker(\tau_*-1)\le\card X$. Indeed, if
$\tau_*v=v$, then $v(\tau x)=v(x)$ for all $x$, hence $v$ is constant on the orbits of the cyclic group
generated by $\tau$, and $v\mapsto(v(o_{\mathrm{out}}))_o$ is an injective linear map from
$\ker(\tau_*-1)$ into $k^{O}$, $O$ the set of these orbits; so $\dim_k\ker(\tau_*-1)\le\card O$. Each orbit
$o$ contains the $N$ points $\tau^mo_{\mathrm{out}}$, $m<N$, which are distinct: $\tau^ax=\tau^bx$ with
$a<b<N$ would give $\tau^{b-a}(\tau^ax)=\tau^ax$. Hence $N\card O\le\card X$.

\emph{(b) Kernels of products.} For endomorphisms $f_1,\dots,f_l$ of a finite-dimensional space,
$\dim_k\ker(f_1\cdots f_l)\le\sum_i\dim_k\ker f_i$, by induction from \cref{lem:rank}.

\emph{(c) Descending the twist.} By (i) and (D4) of \cref{sec:carriers}, applied factor by factor,
$\descend\Lambda{\twist n}=\prod_j(\descend\Lambda{\shift j}-1)$. The map $s_j$ is a permutation of $\Sal_n$
with inverse $(a,\kappa)\mapsto(a\inv{\ag{\kappa_j}},\kappa)$, and $s_j^m(a,\kappa)=(a\ag{\kappa_j}^m,\kappa)$
for $m\in\N$, since the label $\kappa_j$ does not change. As $s_j$ commutes with the action of $G$, it
induces a permutation $\bar s_j$ of $\lorb\Lambda{\Sal_n}$ with $\bar s_j(\Lambda y)=\Lambda s_j(y)$ and
$\bar s_j^m(\Lambda y)=\Lambda s_j^m(y)$, and $\descend\Lambda{\shift j}=(\bar s_j)_*$.

\emph{(d) No short cycles.} If $\bar s_j^m(o)=o$ for an orbit $o$ with representative
$x=o_{\mathrm{out}}=(a,\kappa)$, then $\inl(\ag{\kappa_j}^m)\in\Lambda$. Indeed, there is $g=(b,\gamma)\in\Lambda$
with $g\,x=s_j^m(x)=(a\ag{\kappa_j}^m,\kappa)$. Comparing the labels at $j$, $\gamma\kappa_j=\kappa_j$, so
$\gamma=1$ by (H1) and (E3) of \cref{sec:faces}. Comparing group coordinates, $ba=a\ag{\kappa_j}^m$, so
$g=\inl(a\ag{\kappa_j}^m\inv a)$, and $\inv{\inl(a)}\,g\,\inl(a)=\inl(\ag{\kappa_j}^m)$ lies in $\Lambda$ by
normality.

Now by (c) and (b), $\dim_k\ker(\descend\Lambda{\twist n})\le\sum_{j\in\nset n}\dim_k\ker((\bar s_j)_*-1)$.
By (d) and the hypothesis on $N$, every $\bar s_j$ satisfies the hypothesis of (a) on the finite set
$X=\lorb\Lambda{\Sal_n}$, so each summand, multiplied by $N$, is at most $\card{\lorb\Lambda{\Sal_n}}$.
Summing over the $n$ values of $j$ gives the claim.
\end{proof}

\subsection{Homology of subgroups}\label{sec:cubes-homology}

For a subgroup $\Lambda\le G$ and a $G$-equivariant linear map $f$ between permutation modules,
$\descend\Lambda f$ is the descended map on $\Lambda$-orbits (\cref{sec:carriers}).

Over $k$ the collapse is a surjective chain map that is exact on its kernel (\cref{lem:collapse},
\cref{prop:cube-acyclic}); this gives the acyclicity of $\Cub R$ and with it the group homology of every
subgroup (\cref{prop:subgroup-homology}(i)). The comparison with the Salvetti cover after passing to
$\Lambda$-orbits needs the contraction of the proof of \cref{prop:cube-acyclic} to descend, and so to be
equivariant. The proof below establishes the equivariance of $U_{n+1}$ for $n\in\N$, which rests on the
equivariance of the base point $\chainbase(\sigma)$ for chains $\sigma$ of positive length
(\cref{lem:collapse}(iii)). Descending the identities (a) to (c) therefore gives exactness of the
descended collapse on its kernel in degrees at least two, and so the equality of Betti numbers in
degrees at least three, for normal subgroups of finite index (\cref{prop:subgroup-homology}(ii)).

\begin{proposition}\label{prop:subgroup-homology}
Let $L$ be $\Fr r$-invariant, assume (H1), let $\Gamma'\le F$, $G=\Asd\sdp\Gamma'$, let $\Rz\in\N$ bound
the edge lengths of $L$, let $\Rz\le R$ and let $k$ be a field.
\begin{enumerate}[label=(\roman*)]
\item For every subgroup $\Lambda\le G$ and every $q\in\N$,
  $\gb q\Lambda k=\bt{\descend\Lambda\partial}q$, where $\partial$ is the boundary of
  $\lin k{(\Cub R)_\bullet}$ and the descended complex lives on $\lin k{\lorb\Lambda{(\Cub R)_\bullet}}$.
\item Assume moreover (H2) and (H3), let $\Gamma'$ have finite index in $F$ and let $\Lambda\le G$ be a
  normal subgroup of finite index. Then for every $n\in\N$
  \[
  \bt{\descend\Lambda\partial^{\Cub R}}{n+3}=\bt{\descend\Lambda\partial^{\Sal}}{n+3},
  \]
  where $\partial^{\Cub R}$ and $\partial^{\Sal}$ are the boundaries of $\lin k{(\Cub R)_\bullet}$ and
  $\lin k{\Sal_\bullet}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) This is \cref{prop:group-homology} for the sets $\Xi_n=(\Cub R)_n$ and the boundary $\partial$. Its
hypotheses hold: $G$ acts freely on every $(\Cub R)_n$ (\cref{lem:cube-action}); $\partial$ is an
equivariant complex with $\aug\circ\partial_0=0$ ((P5) and (P6) of \cref{sec:precubical}); the vertex
$(1,1)$ shows $(\Cub R)_0\ne\emptyset$; and every augmentation-zero $0$-chain and every positive-degree
cycle is a boundary (\cref{prop:cube-acyclic}).

(ii) We use the maps $P_n$, $U_n$ and the identities (a) to (c) of the proof of
\cref{prop:cube-acyclic}. First, $P_n$ is $G$-equivariant, since $g\cdot x$ is horizontal if and only
if $x$ is. Second, $U_{n+1}$ is $G$-equivariant. Let $g=(u,\gamma)$. On a cube that is not horizontal
both $U_{n+1}(g_*\bas x)$ and $g_*U_{n+1}\bas x$ vanish. On a horizontal cube $\eta(t)=((a,t),\sigma)$ of
dimension $n+1$ we have $g\cdot\eta(t)=((u\,(\gamma\cdot a),\gamma t),\gamma\sigma)$; under (H1) the
sequence $\gamma\sigma$ is strictly decreasing, $\gamma t$ is a tree vertex for $\gamma\sigma$, and
$(\gamma t,i)$ is a tree edge for $\gamma\sigma$ if and only if $(t,i)$ is one for $\sigma$
((W2) of \cref{sec:faces-trees}). Hence $g\cdot\zeta(t,i)$, formed with $a,\sigma$, is the cube
$\zeta(\gamma t,i)$ formed with $u\,(\gamma\cdot a),\gamma\sigma$, and $g_*\circ\zeta_*=\zeta'_*\circ\gamma_*$,
where $\zeta'_*$ is formed with $u\,(\gamma\cdot a),\gamma\sigma$ and $\gamma_*$ is left translation on
$\lin k{F\times\nset r}$. Since $\sigma$ has length $n+1\ge1$,
$\chainbase(\gamma\sigma)=\gamma\,\chainbase(\sigma)$ (proof of \cref{lem:collapse}(iii)), and
$\fox(\gamma t)-\fox(\gamma\chainbase(\sigma))=\gamma_*(\fox(t)-\fox(\chainbase(\sigma)))$ by the product
rule of $\fox$. Together these give $U_{n+1}(g_*\bas{\eta(t)})=g_*U_{n+1}\bas{\eta(t)}$.

Let $m\in\N$. Descending the identities (a) at $m+2$, (b) at $m+1$ and (c) at $m+2$ to $\Lambda$-orbits
by (D4) of \cref{sec:carriers}, which is allowed because $P$, $\partial$, $U_{m+1}$, $U_{m+2}$,
$\liftc_{m+2}$ and $\collapse$ are equivariant (\cref{def:salvetti}, \cref{lem:collapse}(iii) and the
above), gives the three hypotheses of part (i) of Claim 2 in the proof of \cref{prop:cube-acyclic} at
$m+1$ for the descended complex $\descend\Lambda\partial^{\Cub R}$, the maps $\descend\Lambda\collapse$,
$\descend\Lambda P$, $\descend\Lambda\liftc$ and $\descend\Lambda U$. Hence $\descend\Lambda\collapse$ is
exact on its kernel at $m+2$, for every $m$. The sets $\lorb\Lambda{(\Cub R)_n}$ and
$\lorb\Lambda{\Sal_n}$ are finite: the $G$-orbit sets are finite (\cref{prop:finiteness}(iii),
\cref{lem:salvetti-free}(v)), and $\Lambda$ is normal of finite index ((D6) of \cref{sec:carriers}). The
descended collapse is a chain map (\cref{lem:collapse}(i), (D5) of \cref{sec:carriers}) and surjective
in every degree (\cref{lem:collapse}(ii), (D4) of \cref{sec:carriers}).
\Cref{lem:exact-kernel}(iii) at $n+2$, with exactness at $n+2$ and $n+3$, gives the claim.
\end{proof}

%% file: sections/growth.tex
This section proves the growth formula \cref{thm:growth}: for a normal subgroup $\Lambda$ of finite
index in $G=\Asd\sdp\Gamma'$, $N$ times the difference between the normalised group Betti number of
$\Lambda$ in degree $m+3$ and the normalised quotient Betti number of $L$ by $\LF\Lambda$ in degree
$m+2$ is at most a constant $\errC m$ independent of $\Lambda$, for every $N\in\N$ such that no
element $\inl(\ag s^{m'})$ with $0<m'<N$ lies in $\Lambda$. Along a residual chain $N$ can be taken arbitrarily large, which gives the
convergence of \cref{thm:growth}(ii) and clause (4) of \cref{thm:special}; the proof of
\cref{thm:special} closes the section. The chain of comparisons is: group homology of $\Lambda$ by the
cube complex $\Cub R$ (\cref{prop:subgroup-homology}(i)), the cube complex by the Salvetti cover in
degrees at least $3$ (\cref{prop:subgroup-homology}(ii)), the Salvetti boundary by the one-sided
boundary $\bdz$ through the twisting maps $\twist n$ (\cref{prop:twisting,prop:perturbation}) with
kernels bounded by \cref{prop:twist-kernel}, and the one-sided complex by the barycentric subdivision
(\cref{prop:orbit-decomposition}(viii), \cref{prop:ordered-subdivision}) with the normalisation of
\cref{lem:normalisation}.

Throughout, $F=\Fr r$ acts on $V$, $L$ is an $F$-invariant simplicial complex on $V$, (H1) holds,
$\Gamma'\le F$ and $G=\Asd\sdp\Gamma'$, acting on the cubes of the Salvetti cover $\Sal$ as in
\cref{def:salvetti}. For a set $Y$ we write $\card Y$ for its cardinality, with the convention that an
infinite cardinality is $0$.

\begin{theorem}\label{thm:growth}
Assume (H2) and (H3), let $\Gamma'$ have finite index in $F$, let $k$ be a field and $R,\Rz\in\N$ with
$\Rz\le R$ such that $\Rz$ bounds the edge lengths of $L$ (\cref{def:tree-set}). For $m\in\N$ put
\[
\errC m=(m+3)\,\card{\lorb G{\Sal_{m+3}}}+\max\bigl\{(m+2)\,\card{\lorb G{\Sal_{m+2}}},
(m+4)\,\card{\lorb G{\Sal_{m+4}}}\bigr\}\in\N .
\]
\begin{enumerate}[label=(\roman*)]
\item Let $\Lambda$ be a normal subgroup of $G$ of finite index and $N\in\N$ such that
  $\inl(\ag s^{m'})\notin\Lambda$ for every face $s$ of $L$ and every $m'\in\N$ with $0<m'<N$. Then for
  every $m\in\N$
  \[
  N\cdot\Bigl|\frac{\gb{m+3}\Lambda k}{\idx G\Lambda}
  -\frac{\qb L{\LF\Lambda}k{m+2}}{\idx{\Gamma'}{\inv\inr(\Lambda)}}\Bigr|\le\errC m ,
  \]
  where $\inv\inr(\Lambda)=\{\gamma\in\Gamma':\inr(\gamma)\in\Lambda\}$ and $\LF\Lambda$ is this
  subgroup regarded in $F$ (\cref{def:semidirect}).
\item If $\Gamma'$ is normal in $F$, then for every residual chain $(c_j)_{j\in\N}$ of $G$ and every
  $q\in\N$ with $q\ge3$
  \[
  \frac{\gb q{c_j}k}{\idx G{c_j}}-\frac{\qb L{\LF{(c_j)}}k{q-1}}{\idx{\Gamma'}{\inv\inr(c_j)}}
  \longrightarrow0\qquad(j\to\infty).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
Proof of (i). We write $\descend\Lambda f$ for descended maps (\cref{sec:carriers}), $\partial$ for the boundary of
$\lin k{\Sal_\bullet}$, $\bdz$ for the one-sided boundary and $\twist n$ for the twisting maps of
\cref{prop:twisting}, and $\partial^{\mathcal C}$ for the boundary of the ordered chain complex
$\lin k{\ChS L\bullet}$ (\cref{lem:cones}).

Finiteness. Every $\lorb G{\Sal_n}$ is finite (\cref{lem:salvetti-free}); hence every $\lorb\Lambda{\Sal_n}$
is finite ((D6) of \cref{sec:carriers}), and every $\lorb{\LF\Lambda}{\ChS Ln}$ is finite
(\cref{lem:normalisation}). Since $G$ acts freely on $\Sal_{n+1}$ (\cref{lem:salvetti-free}),
(D7) of \cref{sec:carriers} gives
\begin{equation*}\tag{C}
\card{\lorb\Lambda{\Sal_{n+1}}}=\idx G\Lambda\cdot\card{\lorb G{\Sal_{n+1}}}\qquad(n\in\N).
\end{equation*}

Three Betti number identities. By \cref{prop:ordered-subdivision}, applied to the torsion-free group $F$
acting freely on $V$,
\begin{equation*}\tag{B1}
\qb L{\LF\Lambda}k{m+2}=\bt{\descend{\LF\Lambda}\partial^{\mathcal C}}{m+2}.
\end{equation*}
By \cref{prop:subgroup-homology}(i) and (ii), with $R$ and $\Rz$,
\begin{equation*}\tag{B2}
\gb{m+3}\Lambda k=\bt{\descend\Lambda\partial}{m+3}.
\end{equation*}
By \cref{prop:orbit-decomposition}(viii) at $m+1$,
\begin{equation*}\tag{B3}
\bt{\descend\Lambda\bdz}{m+3}=\card{\lorb\Lambda{\Sal_0}}\cdot
\bt{\descend{\LF\Lambda}\partial^{\mathcal C}}{m+2}.
\end{equation*}

Perturbation. The maps $\twist n$ and $\bdz$ are $G$-equivariant (\cref{prop:twist-kernel}, \cref{prop:orbit-decomposition}(vii)), and so is $\partial$
(\cref{def:salvetti}),
so by (D4) of \cref{sec:carriers} and \cref{prop:twisting} the maps $D_n=\descend\Lambda\twist n$ satisfy
$D_n\circ\descend\Lambda\partial_n=\descend\Lambda\bdz_n\circ D_{n+1}$ for every $n$. Both
$\descend\Lambda\partial$ and $\descend\Lambda\bdz$ are complexes ((D5) of \cref{sec:carriers}), on the
finite-dimensional spaces $\lin k{\lorb\Lambda{\Sal_n}}$. With $\xi_n=\dim_k\ker D_n$,
\cref{prop:perturbation}(ii) at $m+2$ gives
\begin{equation*}\tag{P}
\bigl|\bt{\descend\Lambda\partial}{m+3}-\bt{\descend\Lambda\bdz}{m+3}\bigr|
\le \xi_{m+3}+\max\{\xi_{m+2},\xi_{m+4}\}.
\end{equation*}
By \cref{prop:twist-kernel} and (C), for every $n$,
\begin{equation*}\tag{K}
N\,\xi_{n+1}\le(n+1)\,\card{\lorb\Lambda{\Sal_{n+1}}}=(n+1)\,\idx G\Lambda\,\card{\lorb G{\Sal_{n+1}}}.
\end{equation*}
By (K) for $n=m+1$ and $n=m+3$, $N\max\{\xi_{m+2},\xi_{m+4}\}$ is at most $\idx G\Lambda$ times
$\max\{(m+2)\card{\lorb G{\Sal_{m+2}}},(m+4)\card{\lorb G{\Sal_{m+4}}}\}$, and adding (K) for $n=m+2$
gives
\begin{equation*}\tag{K'}
N\,(\xi_{m+3}+\max\{\xi_{m+2},\xi_{m+4}\})\le\idx G\Lambda\cdot\errC m .
\end{equation*}

Normalisation. Write $\beta=\qb L{\LF\Lambda}k{m+2}$ and $c=\card{\lorb\Lambda{\Sal_0}}$. We claim
\begin{equation*}\tag{N}
\frac{c\,\beta}{\idx G\Lambda}=\frac{\beta}{\idx{\Gamma'}{\inv\inr(\Lambda)}} .
\end{equation*}
By \cref{lem:normalisation}(i), $c\cdot\idx{\Gamma'}{\inv\inr(\Lambda)}=\idx G\Lambda$. Both indices
are positive, since $\Lambda$ and $\inv\inr(\Lambda)$ have finite index, and (N) follows.

Conclusion. By (N), (B1), (B3) and (B2),
\[
\frac{\gb{m+3}\Lambda k}{\idx G\Lambda}-\frac{\beta}{\idx{\Gamma'}{\inv\inr(\Lambda)}}
=\frac{\gb{m+3}\Lambda k-c\beta}{\idx G\Lambda}
=\frac{\bt{\descend\Lambda\partial}{m+3}-\bt{\descend\Lambda\bdz}{m+3}}{\idx G\Lambda}.
\]
Multiplying the absolute value by $N$ and using (P) and (K'),
\[
N\cdot\Bigl|\frac{\gb{m+3}\Lambda k}{\idx G\Lambda}
-\frac{\beta}{\idx{\Gamma'}{\inv\inr(\Lambda)}}\Bigr|
\le\frac{N\,(\xi_{m+3}+\max\{\xi_{m+2},\xi_{m+4}\})}{\idx G\Lambda}\le\errC m .
\]

Proof of (ii). Write $q=m+3$, so $q-1=m+2$.

Claim: for every $N\in\N$ there is $j_0$ such that for all $j\ge j_0$, all faces $s$ and all $m'$ with
$0<m'<N$, $\inl(\ag s^{m'})\notin c_j$. The set $\lorb{\Gamma'}{\faces L}$ of $\Gamma'$-orbits of faces is
finite ((Q4) of \cref{sec:faces-quotient}). For an orbit $o$ with representative $s_o=o_{\mathrm{out}}$ and
$0<m'<N$, the element $\inl(\ag{s_o}^{m'})$ is not $1$, since generators of a right-angled Artin group have
infinite order ((A6) of \cref{sec:raag}) and $\inl$ is injective; so it is not in $\bigcap_jc_j=\{1\}$, it
lies outside some $c_{j_1}$, and then outside every $c_j$ with $j\ge j_1$, because the chain decreases.
Taking for $j_0$ the maximum of $0$ and the finitely many indices $j_1$ so obtained, one for each pair
$(o,m')$, gives $j_0$ such that for $j\ge j_0$ no
$\inl(\ag{s_o}^{m'})$ lies in $c_j$. A general face $s$ is $\gamma s_o$ for its orbit $o$ and some
$\gamma\in\Gamma'$, and
\[
\inl(\ag s^{m'})=\inl\bigl(\gamma\cdot\ag{s_o}^{m'}\bigr)=\inr(\gamma)\,\inl(\ag{s_o}^{m'})\,\inv{\inr(\gamma)},
\]
by $\gamma\cdot\ag{s_o}=\ag{\gamma s_o}$ (\cref{def:subdivision-graph}) and the multiplication of $G$. If
$\inl(\ag s^{m'})\in c_j$, normality of $c_j$ gives $\inl(\ag{s_o}^{m'})\in c_j$; so for $j\ge j_0$ no
$\inl(\ag s^{m'})$ lies in $c_j$.

Let $\varepsilon>0$. Since $\errC m\ge0$, there is $N\in\N$ with $N>\errC m/\varepsilon$, so $N>0$ and
$\errC m<\varepsilon N$. Let $j_0$ be as in the claim for this $N$. For $j\ge j_0$ the subgroup $c_j$ is
normal of finite index, and \cref{thm:growth}(i) for $\Lambda=c_j$ and this $N$ gives
$N\cdot\abs{\delta_j}\le\errC m<\varepsilon N$ for the difference $\delta_j$ of (ii); hence
$\abs{\delta_j}<\varepsilon$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:special}}\label{sec:growth-proof}

\begin{proof}[Proof of \cref{thm:special}]
Let $\Rz$ be the constant of \cref{lem:R0}, which bounds the edge lengths of $L$ under (H1), (H2) and
(H3), and put $R=\Rz+1$ and
\[
S=\wball1{2(\Rz+1)+\Rz}\setminus\{1\}=\wball1{2R+\Rz}\setminus\{1\},
\]
a finite set (\cref{lem:word-balls}(ii)) with $1\notin S$. Let $\Gamma'$ be a normal subgroup of finite index
in $F=\Fr r$ and $G=\Asd\sdp\Gamma'$.

(1) Let $X=\Xq R{\Gamma'}$ and let $v$ be the image of the vertex $(1,1)$ of $\Cub R$. By
\cref{cor:quotient}, $X$ is nonpositively curved and compact, and, since $R\ge1$, it has dimension
$d+2$ whenever $r>0$ and $d+1$ is the largest cardinality of a face. Since $\Rz\le R$,
\cref{prop:pi1}(iv) gives that $X$ is connected and $G\cong\pio Xv$. Suppose $S\cap\Gamma'=\emptyset$.
We verify condition (D) of \cref{prop:special}. Let $\gamma\in\Gamma'$ and $t\in F$ with
$\wl{\inv t\gamma t}\le2R+\Rz$, and suppose $\gamma\ne1$. Then $u=\inv t\gamma t$ lies in $\Gamma'$,
because $\Gamma'$ is normal, $u\ne1$, and $\wl{\inv1u}=\wl u\le2R+\Rz$, so $u\in\wball1{2R+\Rz}$. Hence
$u\in S\cap\Gamma'$, a contradiction. So (D) holds, and $X$ is special by \cref{prop:special}.

(2) Let $(\Lambda_j)$ be a residual chain of $F$ with $\Lambda_j\le\Gamma'$. \Cref{prop:lifting}, with
the prime $2$, gives a residual chain $(c_j)$ of $G$ with $\inv\inr(c_j)=\Lambda_j\cap\Gamma'$, which is
$\Lambda_j$ as a subgroup of $\Gamma'$.

(3) Let $p$ be a prime and $(\Lambda_j)$ a residual chain of $F$ with $\Lambda_j\le\Gamma'$ and every
$\idx F{\Lambda_j}$ a power of $p$. \Cref{prop:lifting} with this $p$ gives $(c_j)$ as in (2) with every
$\idx G{c_j}$ a power of $p$.

(4) This is \cref{thm:growth}(ii) for $R=\Rz+1$ and $\Rz$.
\end{proof}

Finiteness of group homology. Let $L$ satisfy (H1), (H2) and (H3), let $\Gamma'$ have finite index in
$F$, let $\Lambda\le G$ have finite index, let $k$ be a field and $q\in\N$, and let $\Rz$ be the
constant of \cref{lem:R0}. Each step of the proof of \cref{prop:group-homology}, applied as in
\cref{prop:subgroup-homology}(i) with $R=\Rz$, is a chain homotopy equivalence or an isomorphism of
complexes, so it gives a linear isomorphism of homology and not only an equality of Betti numbers;
hence $\Hgr q\Lambda k$ is isomorphic to the homology in degree $q$ of the descended complex on
$\lin k{\lorb\Lambda{(\Cub\Rz)_\bullet}}$. The normal core $\Lambda_0=\bigcap_{g\in G}g\Lambda\inv g$ is
normal of finite index in $G$, since $\Lambda$ has finitely many conjugates, so every
$\lorb{\Lambda_0}{(\Cub\Rz)_n}$ is finite by \cref{prop:finiteness}(iii) and (D6) of
\cref{sec:carriers}, and it maps onto $\lorb\Lambda{(\Cub\Rz)_n}$. So the descended complex has
finite-dimensional spaces, and $\Hgr q\Lambda k$ is finite-dimensional.

%% file: sections/realisation.tex
This section realises the nullities of a matrix over the group algebra of a free group as quotient
Betti numbers of a simplicial complex of dimension $3$ on which the free group acts freely with finitely
many orbits of vertices. It begins with the nullities of matrices over group algebras; the
realisation is \cref{thm:matrix}, and in \cref{sec:chain} it provides the complex $L$ to which
\cref{thm:special} is applied.

\subsection{Nullities of matrices over group algebras}\label{sec:defs-nullity}

\begin{definition}\label{def:nullity}
Let $k$ be a field and $\Gamma$ a group. The group algebra $\GA k\Gamma$ is $\lin k\Gamma$ with the
convolution product, and for $m\in\GA k\Gamma$ and $\gamma\in\Gamma$ we write $m(\gamma)\in k$ for
the coefficient of $\gamma$. Let $I,J$ be sets with $J$ finite and let $M=(M_{ij})$ be an
$I\times J$ matrix with entries in $\GA k\Gamma$. For a normal subgroup $N$ of $\Gamma$, let
$\Mind MN$ be the linear map from the space of families $(f_j)_{j\in J}$ of functions
$f_j\colon\Gamma/N\to k$ to the space of families indexed by $I$ of such functions given by
\[
(\Mind MNf)_i(g)=\sum_{j\in J}\ \sum_{\gamma\in\Gamma}M_{ij}(\gamma)\,f_j(g\,\gamma N)\qquad
(i\in I,\ g\in\Gamma/N),
\]
where the inner sum is finite. The \emph{nullity} and the \emph{normalised nullity} of $M$ at $N$ are
\[
\nul(M,N)=\dim_k\ker\Mind MN\in\N,\qquad \nnul(M,N)=\nul(M,N)/\idx\Gamma N\in\R .
\]
\end{definition}

\begin{definition}\label{def:lueck-chains}
Let $k$ be a field, $\Gamma$ a group, $I,J$ sets with $J$ finite, $M$ an $I\times J$ matrix over
$\GA k\Gamma$ and $p\in\N$. A residual chain $c=(c_n)$ of $\Gamma$ in the sense of
\cref{def:residual-chain} is a \emph{$p$-chain} if $\idx\Gamma{c_n}$ is a power $p^e$, $e\in\N$, for
every $n$. For $\ell\in\R$, the normalised nullities of $M$ \emph{converge to $\ell$ along $c$} if
$\nnul(M,c_n)\to\ell$ as $n\to\infty$.
\end{definition}

\begin{definition}\label{def:counterexample}
Let $k$ be a field, $\Gamma$ a group, $I,J$ sets with $J$ finite, $M$ an $I\times J$ matrix over
$\GA k\Gamma$ and $p\in\N$. The matrix $M$ is a \emph{counterexample at $p$} if the following three
conditions hold.
\begin{enumerate}[label=(\alph*)]
\item There are a residual $p$-chain $c$ of $\Gamma$ and $\ell\in\R$ with $\ell\ge1$ such that the
  normalised nullities of $M$ converge to $\ell$ along $c$ and $\nnul(M,c_n)\ge1$ for every $n$.
\item There is a residual $p$-chain of $\Gamma$ along which the normalised nullities of $M$ converge
  to $0$.
\item For every real $\varepsilon>0$ there are a residual $p$-chain of $\Gamma$ and $\ell\in\R$ with
  $0<\ell<\varepsilon$ such that the normalised nullities of $M$ converge to $\ell$ along it.
\end{enumerate}
\end{definition}

\subsection{The realisation theorem}\label{sec:realisation-proof}

\begin{theorem}\label{thm:matrix}
Let $p$ be a prime, let $r,a,b\in\N$ with $b\ge1$, and let $M$ be an $\nset a\times\nset b$ matrix
with entries in $\GA{\Fp}{\Fr r}$. There are a set $V$, an action of $\Fr r$ on $V$ and an
$\Fr r$-invariant simplicial complex $L$ on $V$ such that (H1), (H2) and (H3) of
\cref{def:simplicial-complex} hold, the largest cardinality of a face of $L$ exists and equals
$4$, and there is $\chi\in\Z$ such that for every normal subgroup $N$ of finite index of $\Fr r$
\[
\qb LN{\Fp}3=\nul(M,N)\qquad\text{and}\qquad\qb LN{\Fp}2=\nul(M,N)+\chi\,\idx{\Fr r}N ,
\]
the second identity holding in $\Z$.
\end{theorem}

\begin{proof}[Sketch of the proof]
The matrix $M$ gives a system $A_M$ of three-term equations, one for every column $j$ and every
element of a finite set of at least two elements attached to $j$, so that $A_M$ has an equation as
$b\ge1$; it has finitely many unknowns, and its coefficients lie in the free group $\Fr{}(S_M)$ on the
finite set $S_M$ of elements of $\Fr r$ that occur in the entries of $M$. The system defines a
finite simplicial complex $K_A$ of dimension $3$ with a height function on its vertices: each equation
specifies a simplicial map into $K_A$ from a fixed finite complex of $74$ tetrahedra, the pair of pants,
whose three cuffs, each the four vertices of the boundary of a tetrahedron, map to the spheres indexed
by the three unknowns of the equation, with identifications permitted; every height-ordered tetrahedron of $K_A$ comes from exactly one equation and
one tetrahedron of the pants, and $K_A$ also contains further edges and triangles. A cocycle on the
edges of $K_A$ with values in $\Fr{}(S_M)$, composed with the homomorphism
$\psi_M\colon\Fr{}(S_M)\to\Fr r$ that sends a letter to the inverse of its group element, gives $L$ as
the cover of $K_A$ with vertex set $\Fr r\times\mathrm{Vert}(K_A)$, on which $\Fr r$ acts by left
multiplication on the first factor; this action is free with finitely many orbits, every vertex lies
in finitely many faces, and the largest face has $4$ elements.

Let $N$ be a normal subgroup of finite index of $\Fr r$ and $Q=\Fr r/N$. Because the heights are
injective on every face of $L$, the quotient Betti numbers of $L$ by $N$ are the Betti numbers of the
height-ordered simplices of the finite cover of $K_A$ associated to the homomorphism
$\varphi\colon\Fr{}(S_M)\to Q$ induced by $\psi_M$. In every finite cover associated to a
homomorphism $\varphi\colon\Fr{}(S_M)\to Q$ to a finite group, the third Betti number over $\Fp$ is the
dimension of the space of solutions of the equations of $A_M$ with the coefficients mapped to $Q$, and
the second Betti number is this dimension plus $\chi\,\card Q$, with $\chi\in\Z$ depending only on
$A_M$ and the field; the relative $3$-cycle of the pants, unique up to a scalar and with boundary the
alternating sum of its three cuffs, is what makes a $3$-cycle of the cover a solution. For
the homomorphism induced by $\psi_M$, the space of solutions has dimension $\nul(M,N)$, and
$\card Q=\idx{\Fr r}N$.
\end{proof}

%% file: sections/chain.tex
This section proves \cref{thm:chain}. Its input is a matrix over the group algebra of a free group
whose normalised nullities have different limits along two residual chains of $p$-power index
(\cref{thm:lueck}). \Cref{thm:matrix} turns the matrix into a complex $L$, \cref{thm:special} turns
$L$ into the fundamental group of a compact special cube complex, and clause~(4) of \cref{thm:special}
carries the two limits of normalised nullities to limits of normalised Betti numbers in degrees $4$
and $3$.

\begin{theorem}\label{thm:lueck}
For every prime $p$ and every field $k$ of characteristic $p$ there are $r,a,b\in\N$ and an
$\nset a\times\nset b$ matrix $M$ with entries in $\GA k{\Fr r}$ that is a counterexample at $p$ in the
sense of \cref{def:counterexample}.
\end{theorem}

This is \cite[Theorem~1.2]{Claude2026} for the limits; the termwise bound of
\cref{def:counterexample}(a) is part of the declaration \texttt{IsCounterexample} proved by
\texttt{Setting.exists\_counterexample}. Of the three conditions of \cref{def:counterexample}, the
proof of \cref{thm:chain} uses (a) and (b), and the proof of \cref{cor:quantitative} also uses (c).

\begin{lemma}\label{lem:lueck-monotone}
Let $\Gamma$ be a group, $k$ a field, $I,J$ sets with $J$ finite and $M$ an $I\times J$ matrix over
$\GA k\Gamma$.
\begin{enumerate}[label=(\roman*)]
\item $\nnul(M,N)\ge0$ for every normal subgroup $N$. If $N'\le N$ are normal subgroups and $N'$ has
  finite index, then $\nul(M,N)\le\nul(M,N')$.
\item Let $p$ be a prime, $k$ of characteristic $p$, $P$ a finite $p$-group and $\rho$ a representation
  of $P$ on a $k$-vector space $W$, with space of invariants $W^P$. If $W_0\le W$ is a subspace and
  $v\in W$ is a nonzero vector with $\rho(g)v\in W_0$ for all $g\in P$, then $W_0$ contains a nonzero
  invariant vector. If $W$ is finite-dimensional, then $\dim W\le\card P\cdot\dim W^P$.
\item Let $p$ be a prime and $k$ of characteristic $p$, and let $N'\le N$ be normal subgroups of
  $\Gamma$ with $N'$ of finite index. If $\idx N{N'}=p^e$ for some $e\in\N$, then
  $\nul(M,N')\le\idx N{N'}\,\nul(M,N)$ and $\nnul(M,N')\le\nnul(M,N)$. If $\idx\Gamma{N'}$ is a power of
  $p$, then $\nnul(M,N')\le\nnul(M,N)$.
\item Let $p$ be a prime and $N$, $K$ normal subgroups of $\Gamma$ whose indices are powers of $p$.
  Then $\idx\Gamma{N\cap K}$ is a power of $p$.
\item If $(c_n)$ is a residual chain of $\Gamma$ and $g\in\Gamma$, then there is $n_0$ such that for every
  $n\ge n_0$, $g\in c_n$ implies $g=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Nullities and indices are natural numbers. For the second claim, a family $f$ of functions on
$\Gamma/N$ in $\ker\Mind MN$ gives the family $f\circ\mathrm{pr}$ on $\Gamma/N'$, where
$\mathrm{pr}\colon\Gamma/N'\to\Gamma/N$ is the projection; it lies in $\ker\Mind M{N'}$, since
$(\Mind M{N'}(f\circ\mathrm{pr}))_i(g)=(\Mind MNf)_i(\mathrm{pr}(g))$, and $f\mapsto f\circ\mathrm{pr}$
is linear and injective because $\mathrm{pr}$ is surjective.

(ii) Let $B\subseteq W$ be the set of the vectors $\sum_{g\in P}\lambda_g\,\rho(g)v$ with
$\lambda_g$ in the prime field of $k$; it is a finite additive group containing $v$ and contained in
$W_0$, and $P$ acts on it by $\rho$, since $\rho(h)\sum_g\lambda_g\rho(g)v=\sum_g\lambda_{h^{-1}g}\rho(g)v$.
As $B$ is a finite group, $\card B\cdot v=0$, so $\card B=0$ in $k$ because $v\ne0$, that is, $p$
divides $\card B$. A $p$-group acting on a finite set whose cardinality is divisible by $p$ and that
has a fixed point, here $0$, has a second fixed point $w\ne0$; it is an invariant vector in $W_0$.
For the second claim choose a linear projection $\pi\colon W\to W^P$ that is the identity on $W^P$,
and let $R\colon W\to\Map(P,W^P)$, $R(v)(g)=\pi(\rho(g)v)$. The kernel of $R$ satisfies the
hypothesis on $W_0$ for each of its vectors: if $R(v)=0$, then $\pi(\rho(x)\rho(g)v)=\pi(\rho(xg)v)=0$ for
all $x$, so $R(\rho(g)v)=0$. If $\ker R$ contained a nonzero vector, the first claim would give a
nonzero invariant $w\in\ker R$, but then $0=R(w)(1)=\pi(w)=w$. So $R$ is injective, and
$\dim W\le\dim\Map(P,W^P)=\card P\cdot\dim W^P$.

(iii) The group $\Gamma/N'$ acts on $\ker\Mind M{N'}$ by translation, $(xf)_j(g)=f_j(x^{-1}g)$: the
defining sums of $\Mind M{N'}$ involve $f_j(g\gamma N')$, and translating $g$ on the left commutes with
this. Let $P$ be the image of $N$ in $\Gamma/N'$, a group of order $\idx N{N'}=p^e$, hence a $p$-group,
and $W=\ker\Mind M{N'}$, which is finite-dimensional. A $P$-invariant $f\in W$ is constant on the
fibres of $\Gamma/N'\to\Gamma/N$, so $f$ descends to a family $\bar f$ on $\Gamma/N$ in $\ker\Mind MN$,
by evaluating at representatives, and $f\mapsto\bar f$ is linear and injective. By (ii),
$\nul(M,N')=\dim W\le\card P\dim W^P\le\idx N{N'}\nul(M,N)$. Since $\idx\Gamma{N'}=\idx N{N'}\idx\Gamma N$
and these indices are positive, dividing by $\idx\Gamma{N'}$ gives $\nnul(M,N')\le\nnul(M,N)$. If
$\idx\Gamma{N'}=p^e$, then $\idx N{N'}$ divides $p^e$, so it is a power of $p$, and the first case
applies.

(iv) For a normal subgroup $N$ of finite index, $\idx\Gamma N$ is a power of $p$ if and only if
$\Gamma/N$ is a $p$-group, that is, if and only if every $g\in\Gamma$ has $g^{p^e}\in N$ for some $e$.
This criterion shows that $N\cap K$, the preimage of $N$ under the inclusion $K\to\Gamma$, has index a
power of $p$ in $K$, say $p^a$ (the index of $N\cap K$ in $K$ is finite as that of $N$ in $\Gamma$ is).
With $\idx\Gamma K=p^b$ we get $\idx\Gamma{N\cap K}=\idx K{N\cap K}\,\idx\Gamma K=p^{a+b}$.

(v) If $g\in c_n$ for every $n$, then $g\in\bigcap_nc_n=\{1\}$, and $n_0=0$ works. Otherwise
$g\notin c_{n_0}$ for some $n_0$, and then $g\notin c_n$ for $n\ge n_0$, since the chain is decreasing.
\end{proof}

For an $\Fr r$-invariant simplicial complex $L$ and $\Gamma'\le\Fr r$ let $G=\Asd\sdp\Gamma'$
(\cref{def:semidirect}); for a subgroup $Y\le G$, $\inv\inr(Y)\le\Gamma'$ is its preimage.

\subsection{Proof of the theorem}\label{sec:chain-proof}

\begin{proof}[Proof of \cref{thm:chain}]
Fix a prime $p$.

Step 1 (the matrix). \Cref{thm:lueck} with $k=\Fp$ gives $r,a,b\in\N$ and an
$\nset a\times\nset b$ matrix $M$ over $\GA{\Fp}{\Fr r}$ that is a counterexample at $p$. By (a) of
\cref{def:counterexample} there are a residual $p$-chain $(c_n)$ of $\Fr r$ and $\ell\ge1$ with
$\nnul(M,c_n)\to\ell$, and by (b) a residual $p$-chain $(c'_n)$ with $\nnul(M,c'_n)\to0$. Then $b\ge1$
and $r>0$. If $b=0$, the space of families indexed by $\nset0$ is zero, so every normalised nullity of
$M$ is $0$, the normalised nullities converge to $0$ along $(c_n)$, and $\ell=0$ by uniqueness of
limits. If $r=0$, every element of $\Fr0$ is $1$, by induction on words, so every subgroup of $\Fr0$
is the whole group, $c'_n=c_n$ for every $n$, and again $\ell=0$. Both contradict $\ell\ge1$.

Step 2 (the complex). \Cref{thm:matrix} gives $V$, an action of $\Fr r$ on $V$ and an
$\Fr r$-invariant simplicial complex $L$ on $V$ satisfying (H1), (H2), (H3), whose largest face
cardinality is $4$, and $\chi\in\Z$ with the two identities of \cref{thm:matrix} for every normal
subgroup of finite index.

Step 3 (the subgroup $\Gamma'$). \Cref{thm:special} for $L$ gives a finite set $S\subseteq\Fr r$
with $1\notin S$. By \cref{lem:lueck-monotone}(v), for every $s\in S$ there is $n_s$ such that for
$n\ge n_s$, $s\in c_n$ implies $s=1$; let $j_0$ be the maximum of $0$ and the numbers $n_s$. Then
$s\notin c_{j_0}$ for every $s\in S$: otherwise $s=1\in S$. Put $\Gamma'=c_{j_0}$, a normal subgroup of
finite index, $G=\Asd\sdp\Gamma'$ and $K=\idx{\Fr r}{\Gamma'}$, so $K\ge1$.

Step 4 (the cube complex). By \cref{thm:special}(1) for $\Gamma'$ there are a precubical set $X$
and $v\in X_0$ such that $X$ is compact and connected, $G\cong\pio Xv$, $X$ has dimension $3+2=5$
because $r>0$ and the largest face cardinality of $L$ is $4=3+1$, and $X$ is special because
$S\cap\Gamma'=\emptyset$.

Step 5 (two chains in $\Fr r$). Put $\Lambda_j=c_{j_0+j}$ and $\Lambda'_j=c_{j_0+j}\cap c'_{j_0+j}$.
Then $\Lambda'_j\le\Lambda_j\le\Gamma'$, the latter as the chain $(c_n)$ is decreasing. Both are residual
chains of $\Fr r$: their terms are normal of finite index, they are decreasing, and
$\bigcap_j\Lambda'_j\subseteq\bigcap_j\Lambda_j\subseteq\bigcap_nc_n=\{1\}$, since $\Lambda_n\le c_n$. The
indices of the $\Lambda_j$ are powers of $p$, and so are those of the $\Lambda'_j$, by
\cref{lem:lueck-monotone}(iv).

Step 6 (lifting). By \cref{thm:special}(3) there are residual chains $(U_j)$ and $(U'_j)$ of $G$
whose indices are powers of $p$, with $\inv\inr(U_j)=\Lambda_j$ and $\inv\inr(U'_j)=\Lambda'_j$ as
subgroups of $\Gamma'$. Put $W_j=U_j\cap U'_j$. This is a residual chain of $G$: its terms are normal of
finite index, it is decreasing, and $\bigcap_jW_j\subseteq\bigcap_jU_j=\{1\}$. Its indices are powers
of $p$ by \cref{lem:lueck-monotone}(iv), $W_j\le U_j$, and
$\inv\inr(W_j)=\Lambda_j\cap\Lambda'_j=\Lambda'_j$.

Step 7 (normalised nullities). $\nnul(M,\Lambda_j)\to\ell$, as $(\Lambda_j)$ is a tail of $(c_n)$.
By \cref{lem:lueck-monotone}(i) and (iii), the latter applied to $\Lambda'_j\le c'_{j_0+j}$ with
$\idx{\Fr r}{\Lambda'_j}$ a power of $p$,
$0\le\nnul(M,\Lambda'_j)\le\nnul(M,c'_{j_0+j})$; the right side tends to $0$, so
$\nnul(M,\Lambda'_j)\to0$.

Step 8 (the transfer). Let $(Y_j)$ be a residual chain of $G$ and $(\Xi_j)$ a residual chain of
$\Fr r$ with $\Xi_j\le\Gamma'$ and $\inv\inr(Y_j)=\Xi_j$, as subgroups of $\Gamma'$, for every $j$. Fix
$j$. The subgroup $\LF{(Y_j)}$ of $\Fr r$ is $\Xi_j$, and $\idx{\Gamma'}{\inv\inr(Y_j)}=\idx{\Gamma'}{\Xi_j}$;
put $R_j=\idx{\Gamma'}{\Xi_j}$, which is positive, so that $\idx{\Fr r}{\Xi_j}=R_jK$ and
$\nul(M,\Xi_j)/R_j=K\,\nnul(M,\Xi_j)$. As $\Xi_j$ is normal of finite index, the two identities of
Step~2 give
\[
\frac{\qb L{\Xi_j}{\Fp}3}{R_j}=\frac{\nul(M,\Xi_j)}{R_j}=K\,\nnul(M,\Xi_j),\qquad
\frac{\qb L{\Xi_j}{\Fp}2}{R_j}=\frac{\nul(M,\Xi_j)+\chi R_jK}{R_j}=K\bigl(\nnul(M,\Xi_j)+\chi\bigr).
\]
So \cref{thm:special}(4) for the chain $(Y_j)$, the field $\Fp$ and $q=4$, $q=3$ says
\begin{equation*}\tag{T1}
\frac{\gb4{Y_j}{\Fp}}{\idx G{Y_j}}-K\,\nnul(M,\Xi_j)\to0,\qquad
\frac{\gb3{Y_j}{\Fp}}{\idx G{Y_j}}-K\bigl(\nnul(M,\Xi_j)+\chi\bigr)\to0 ,
\end{equation*}
and, adding the convergent sequences $K\nnul(M,\Xi_j)$ and $K(\nnul(M,\Xi_j)+\chi)$,
\begin{equation*}\tag{T2}
\text{if }\nnul(M,\Xi_j)\to\nu_0\in\R,\text{ then }\frac{\gb4{Y_j}{\Fp}}{\idx G{Y_j}}\to K\nu_0
\text{ and }\frac{\gb3{Y_j}{\Fp}}{\idx G{Y_j}}\to K(\nu_0+\chi).
\end{equation*}
By (T2) for $(U_j)$ and $(\Lambda_j)$, and for $(W_j)$ and $(\Lambda'_j)$, with Step~7,
\[
\frac{\gb4{U_j}{\Fp}}{\idx G{U_j}}\to K\ell,\quad\frac{\gb4{W_j}{\Fp}}{\idx G{W_j}}\to K\cdot0=0,\quad
\frac{\gb3{U_j}{\Fp}}{\idx G{U_j}}\to K(\ell+\chi),\quad\frac{\gb3{W_j}{\Fp}}{\idx G{W_j}}\to K(0+\chi).
\]
Here $K\ell>0$ since $K\ge1$ and $\ell\ge1$. If the two limits in degree $3$ were equal, then $K\ell=0$.
Hence $X$, $v$, the group $G$ with $G\cong\pio Xv$ and the residual chains $(U_j)$ and $(W_j)$, in this
order, have all the properties claimed in \cref{thm:chain}: $W_j\le U_j$, all indices are powers of
$p$, the limit in degree $4$ is $K\ell>0$ along $(U_j)$ and $0$ along $(W_j)$, and the limits in degree
$3$ are $K(\ell+\chi)\ne K\chi$.
\end{proof}

\subsection{Proofs of the corollaries}\label{sec:chain-corollaries}

\begin{proof}[Proof of \cref{cor:quantitative}]
There are $r,a,b\in\N$, an $\nset a\times\nset b$ matrix $M$ over $\GA{\Fp}{\Fr r}$ that is a
counterexample at $p$, a residual $p$-chain $(c_n)$ of $\Fr r$ and $\ell\ge6$ with
$\nnul(M,c_n)\to\ell$. Indeed, the matrix $M_0$ from which \cref{thm:lueck} is obtained has entries in the
group algebra over the field with $p^6$ elements of a group $H\cong\Fr r$, it is a counterexample at
$p$, and its normalised nullities converge to some $\ell_0\ge1$ along a residual $p$-chain of $H$.
Writing every entry in a basis of that field over $\Fp$ and transporting along $H\cong\Fr r$ gives a
matrix $M$ over $\GA{\Fp}{\Fr r}$ whose nullity at every normal subgroup of finite index is $6$ times
that of $M_0$ at the corresponding subgroup of $H$. So $M$ is a counterexample at $p$, and its
normalised nullities converge to $\ell=6\ell_0\ge6$ along the corresponding chain.

We run the proof of \cref{thm:chain} with this $M$ and this chain $(c_n)$ in Step~1, and let
$\Gamma'=c_{j_0}$, $K$, $G$, $X$, $v$, $\chi$ and the chains $(U_j)$, $(W_j)$ be those of that proof.

(i) Take $c_j=U_j$, $c'_j=W_j$ and $L_0=\ell$. Then $K\ge1$, $L_0\ge6$, and the four limits are those
of Step~8. The numbers $\gb3{W_j}\Fp/\idx G{W_j}$ are nonnegative, so their limit $K\chi$ is
nonnegative, and $\chi\ge0$ because $K>0$. Finally $KL_0\ge6K\ge6$, and
$K(L_0+\chi)-K\chi=KL_0-0$ holds identically.

(ii) Let $\varepsilon>0$. By (c) of \cref{def:counterexample} applied to $\varepsilon/K$ there are a
residual $p$-chain $(c''_n)$ of $\Fr r$ and $L''$ with $0<L''<\varepsilon/K$ and
$\nnul(M,c''_n)\to L''$. Put $\Xi_j=c''_j\cap\Gamma'$. This is a residual chain of $\Fr r$, as in
Step~5, with $\Xi_j\le\Gamma'$, and its indices are powers of $p$ by \cref{lem:lueck-monotone}(iv),
since those of $c''_j$ and of $\Gamma'=c_{j_0}$ are. For $j\le j'$, $\Xi_{j'}\le\Xi_j$, so
$\nnul(M,\Xi_{j'})\le\nnul(M,\Xi_j)$ by \cref{lem:lueck-monotone}(iii); the sequence $\nnul(M,\Xi_j)$ is
decreasing and bounded below by $0$, so it converges to its infimum $\nu_0$. For every $j$,
$\nnul(M,\Xi_j)\le\nnul(M,c''_j)$ by \cref{lem:lueck-monotone}(iii). Moreover
$\nul(M,c''_j)\le\nul(M,\Xi_j)$ by \cref{lem:lueck-monotone}(i), and
$\idx{\Fr r}{\Xi_j}\le\idx{\Fr r}{c''_j}\,K$ for the intersection of two subgroups of finite index, so
$\nnul(M,c''_j)/K\le\nnul(M,\Xi_j)$. Passing to the limit, $L''/K\le\nu_0\le L''$; in particular
$\nu_0>0$. By \cref{thm:special}(3) there is a residual chain $(Y_j)$ of $G$ whose indices are powers of
$p$, with $\inv\inr(Y_j)=\Xi_j$ as subgroups of $\Gamma'$, and by (T2) in Step~8,
$\gb4{Y_j}\Fp/\idx G{Y_j}\to K\nu_0$. Here $0<K\nu_0\le KL''<\varepsilon$.

(iii) By (ii) for $\varepsilon=1$ there are a residual chain $(c_j)$ of $G$ with $\idx G{c_j}$ a power
of $p$ for every $j$ and $L$ with $0<L<1$ and $\gb4{c_j}\Fp/\idx G{c_j}\to L$; no integer lies strictly
between $0$ and $1$.
\end{proof}

\begin{proof}[Proof of the statement after \cref{cor:quantitative}]
Let $C\in\R$. We run the proof of \cref{thm:chain} with $j_0$ in Step~3 taken so large that also
$\idx{\Fr r}{c_{j_0}}\ge C$. This is possible because $\idx{\Fr r}{c_n}\to\infty$: since $r>0$,
$\Fr r$ is infinite; for distinct $g_1,\dots,g_m\in\Fr r$, \cref{lem:lueck-monotone}(v) applied to the
finitely many elements $\inv{g_i}g_{i'}$ with $i\ne i'$ gives $n_0$ such that for $n\ge n_0$ none of them
lies in $c_n$, so that $g_1,\dots,g_m$ lie in distinct cosets of $c_n$ and $\idx{\Fr r}{c_n}\ge m$.
Then $K\ge C$, and with $c_j=U_j$, $c'_j=W_j$ and $L_0=\ell\ge1$ the proof of (i) gives the four
limits, $K\ge1$ and $\chi\ge0$, and $KL_0\ge K\ge C$.
\end{proof}

\begin{proof}[Proof of \cref{cor:transfer}]
\Cref{thm:matrix} gives $V$, an action of $\Fr r$ on $V$, an $\Fr r$-invariant simplicial complex $L$
satisfying (H1), (H2) and (H3) whose largest face cardinality is $4$, and $\chi\in\Z$ with the two
identities of \cref{thm:matrix}. \Cref{thm:special} for $L$ gives $S$. Let $\Gamma'$ be a normal
subgroup of finite index with $S\cap\Gamma'=\emptyset$ and $K=\idx{\Fr r}{\Gamma'}$. Clause (1) of
\cref{thm:special} gives $X$ and $v$ with $X$ special, compact and connected, $G\cong\pio Xv$, and of
dimension $3+2=5$ if $r>0$. For a residual chain $(\Xi_j)$ as in (2), clause (3) of
\cref{thm:special} gives the residual chain $(Y_j)$ with $\inv\inr(Y_j)=\Xi_j$ and indices powers of
$p$. The computation of Step~8 of the proof of \cref{thm:chain} uses only the identities of
\cref{thm:matrix} and clause (4) of \cref{thm:special}, so it applies to $L$, $\chi$, $\Gamma'$ and
these chains, and (T1) is the claim.
\end{proof}

\begin{proof}[Proof of the statement after \cref{cor:transfer}]
As the proof of \cref{cor:transfer}, with clause (2) of \cref{thm:special} in place of clause (3).
\end{proof}

%% file: leanmap.tex
\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:chain}] \path{thm_main}, \path{Statements.ChainDependence}, \path{chainDependence}, \path{R0224}, in \path{P0037/Theorems.lean}, \path{B0096/Statements/Main.lean}, \path{B0096/ChainDependence.lean}, \path{B0096/Verify.lean}
\item[\cref{thm:special}] \path{thm_specialRealisation}, \path{SpecialRealisation}, \path{specialRealisation}, in \path{P0037/Theorems.lean}, \path{B0096/SpecialRealisation.lean}
\item[\cref{cor:quantitative}] \path{cor_application}, \path{tendsto_sub_of_lift}, \path{tendsto_of_lift}, in \path{P0037/Application.lean}, \path{P0037/Transfer.lean}
\item[\cref{cor:transfer}] \path{cor_transfer}, \path{tendsto_sub_of_lift}, in \path{P0037/Transfer.lean}
\item[\cref{def:graded}] \path{cycles}, \path{betti}, \path{IsComplex}, in \path{B0096/Homology/Basic.lean}
\item[\cref{def:word-ball}] \path{wordBall}, in \path{B0096/FreeGroup/Length.lean}
\item[\cref{def:betti}] \path{groupBetti}, \path{groupHomology}, in \path{B0096/Statements/Main.lean}, \path{Mathlib/RepresentationTheory/Homological/GroupHomology/Basic.lean}
\item[\cref{def:residual-chain}] \path{IsResidualChain}, in \path{B0096/Statements/Main.lean}
\item[\cref{def:precubical}] \path{PrecubicalSet}, in \path{B0096/Statements/Main.lean}
\item[\cref{def:germ}] \path{PrecubicalSet.edgeAt}, \path{PrecubicalSet.germ}, \path{PrecubicalSet.germVertex}, in \path{B0096/Statements/Main.lean}
\item[\cref{def:npc}] \path{PrecubicalSet.IsNonpositivelyCurved}, in \path{B0096/Statements/Main.lean}
\item[\cref{def:special}] \path{PrecubicalSet.IsOpposite}, \path{PrecubicalSet.Parallel}, \path{PrecubicalSet.IsSpecial}, in \path{B0096/Statements/Main.lean}
\item[\cref{def:compact}] \path{PrecubicalSet.IsCompact}, \path{PrecubicalSet.HasDimension}, in \path{B0096/Statements/Main.lean}
\item[\cref{def:fundamental-group}] \path{PrecubicalSet.Vertex}, \path{PrecubicalSet.vertexObj}, \path{PrecubicalSet.edgeHom}, \path{PrecubicalSet.face_face_zero}, \path{PrecubicalSet.SquareRel}, \path{PrecubicalSet.pointObj}, \path{PrecubicalSet.FundamentalGroup}, \path{PrecubicalSet.IsConnected}, in \path{B0096/Statements/Main.lean}
\item[\cref{def:simplicial-complex}] \path{AbstractSimplicialComplex}, \path{PreAbstractSimplicialComplex}, \path{IsInvariant}, \path{SpecialRealisation}, in \path{Mathlib/AlgebraicTopology/SimplicialComplex/Basic.lean}, \path{B0096/SimplicialComplex/Basic.lean}, \path{B0096/SpecialRealisation.lean}
\item[\cref{def:orbit-coordinate}] \path{orbitCoordinate}, in \path{B0096/GroupAction/Coordinate.lean}
\item[\cref{def:quotient-betti}] \path{OrderedSimplex}, \path{OrderedSimplex.face}, \path{orbitSetoid}, \path{QuotientSimplex}, \path{QuotientSimplex.face}, \path{quotientBoundary}, \path{quotientCycles}, \path{quotientBetti}, \path{orbitSetoid_iff}, \path{quotientSimplexEquiv}, in \path{B0096/SimplicialComplex/Basic.lean}, \path{B0096/Homology/Subdivision.lean}
\item[\cref{def:chain-set}] \path{chainSet}, \path{chainAction}, in \path{B0096/Homology/Subdivision.lean}
\item[\cref{def:raag}] \path{commutatorRelators}, \path{RightAngledArtinGroup}, \path{RightAngledArtinGroup.ofIso}, \path{RightAngledArtinGroup.autHom}, in \path{B0096/ArtinGroup/Defs.lean}
\item[\cref{def:subdivision-graph}] \path{subdivisionGraph}, \path{subdivisionAut}, \path{artinAction}, in \path{B0096/SimplicialComplex/Basic.lean}
\item[\cref{def:semidirect}] \path{SemidirectGroup}, \path{chainSubgroup}, in \path{B0096/Construction/Complex.lean}, \path{B0096/Construction/Induction.lean}
\item[\cref{def:chain-map}] \path{IsChainMap}, \path{IsExactOnKernelAt}, in \path{B0096/Homology/Basic.lean}
\item[\cref{lem:rank}] \path{finrank_map_mkQ_add_finrank}, \path{finrank_range_le_finrank_range_comp_add}, \path{finrank_ker_comp_le}, \path{cycles_zero}, \path{cycles_succ}, \path{IsComplex.apply}, \path{IsComplex.range_le_cycles}, \path{betti_add_finrank_range}, \path{finrank_cycles_succ}, \path{betti_zero_eq}, \path{betti_succ_eq}, in \path{B0096/Homology/Basic.lean}
\item[\cref{prop:perturbation}] \path{finrank_range_sub_le}, \path{betti_succ_sub_le}, \path{abs_betti_succ_sub_le_max}, in \path{P0037/Constants.lean}
\item[\cref{lem:exact-kernel}] \path{IsChainMap.apply}, \path{IsChainMap.mem_cycles}, \path{IsChainMap.cycles_le_range}, \path{IsChainMap.betti_eq}, in \path{B0096/Homology/Basic.lean}
\item[\cref{def:homotopy}] \path{IsChainHomotopy}, in \path{B0096/Homology/Homotopy.lean}
\item[\cref{lem:homotopy}] \path{IsChainMap.range_le_comap}, \path{IsChainMap.homologyMap}, \path{IsChainMap.homologyMap_mk}, \path{homologyMap_comp_eq_id}, \path{betti_eq_of_homotopyEquiv}, \path{betti_eq_of_linearEquiv}, in \path{B0096/Homology/Homotopy.lean}
\item[\cref{lem:powers-shift}] \path{piSubmoduleEquiv}, \path{finrank_pi_const}, \path{finrank_range_compLeft}, \path{isComplex_compLeft}, \path{betti_compLeft}, \path{compLeft_piSingle}, \path{betti_shift}, in \path{B0096/Homology/Copies.lean}, \path{B0096/Construction/Formula.lean}
\item[\cref{lem:cones}] \path{val_succAbove}, \path{succAbove_comp_succAbove}, \path{IsFaceClosed}, \path{simplexFace}, \path{orderedBoundary}, \path{orderedBoundary_single}, \path{sum_sum_simplexFace}, \path{orderedBoundary_comp}, \path{isComplex_orderedBoundary}, \path{simplexFace_smul}, \path{isEquivariant_orderedBoundary}, \path{augmentation_orderedBoundary_zero}, \path{coneMap}, \path{coneMap_single}, \path{cons_comp_succAbove_zero}, \path{cons_comp_succAbove_succ}, \path{cons_comp_succAbove_one}, \path{orderedBoundary_coneMap_single}, \path{orderedBoundary_coneMap_single_zero}, \path{isAcyclicCarrier_of_cone}, \path{coneMap_single_of_not_mem}, \path{cons_self_comp_succAbove_zero}, \path{isAcyclicCarrier_of_strictCone}, \path{betti_descend_eq_of_carriers}, \path{exists_carried_chainMap}, \path{exists_carried_homotopy}, \path{exists_equivariant_lift}, \path{exists_seq_of_step}, \path{orbitRepresentative}, \path{orbitRepresentative_smul}, \path{exists_smul_orbitRepresentative}, \path{augmentation_single}, \path{augmentation_actionMap}, \path{piece_mono}, \path{single_mem_piece}, \path{actionMap_mem_piece}, \path{IsCarried.map_mem}, \path{linearMap_ext_single}, in \path{B0096/Homology/Ordered.lean}, \path{B0096/Homology/Carriers.lean}
\item[\cref{prop:ordered-subdivision}] \path{orderedSet}, \path{isFaceClosed_orderedSet}, \path{orderedAction}, \path{faceAction}, \path{imageFace}, \path{isAcyclicCarrier_ordered}, \path{isFaceClosed_chainSet}, \path{mem_chainSet}, \path{smul_finset_lt_smul_finset_iff}, \path{chainAction}, \path{isAcyclicCarrier_chain}, \path{eq_one_of_smul_finset_eq}, \path{chain_free}, \path{ordered_free}, \path{orderedSimplexEquiv}, \path{orbitSetoid_iff}, \path{quotientSimplexEquiv}, \path{quotientBetti_eq_betti}, \path{quotientBetti_eq_betti_ordered}, \path{quotientBetti_eq_betti_chain}, in \path{B0096/Homology/Subdivision.lean}
\item[\cref{prop:group-homology}] \path{finrank_groupHomology_eq_betti}, \path{finrank_quotient_codRestrict}, \path{finrank_groupHomology}, \path{inhomogeneous_d_single}, \path{barSet}, \path{mem_barSet}, \path{isFaceClosed_barSet}, \path{barSet_smul_apply}, \path{bar_free}, \path{isEquivariant_barBoundary}, \path{isAcyclicCarrier_bar}, \path{barQuotientEquiv}, \path{barQuotientEquiv_apply}, \path{barQuotientEquiv_tail}, \path{barQuotientEquiv_contractNth}, \path{barQuotientEquiv_comm}, \path{mem_piece_unit}, \path{betti_descend_top_eq}, in \path{B0096/Homology/GroupHomology.lean}
\item[\cref{thm:residually-p}] \path{exists_normal_pPower_not_mem}, in \path{B0096/ArtinGroup/ResiduallyP.lean}
\item[\cref{lem:word-balls}] \path{wordBall}, \path{mem_wordBall}, \path{mem_wordBall_self}, \path{norm_inv_mul_comm}, \path{norm_inv_mul_le}, \path{mul_mem_wordBall_iff}, \path{wordBall_finite}, \path{edgeSpan}, \path{edgeSpan_mono}, \path{edge_mem_edgeSpan}, \path{single_sub_single_mem_edgeSpan_of_prefix}, \path{single_sub_single_mem_edgeSpan}, \path{orbitCoordinate}, \path{orbitCoordinate_smul_out}, \path{mk_smul_eq}, \path{inv_orbitCoordinate_smul}, \path{orbitCoordinate_eq}, \path{orbitCoordinate_smul}, \path{orbitCoordinate_out}, in \path{B0096/FreeGroup/Length.lean}, \path{B0096/GroupAction/Coordinate.lean}
\item[\cref{lem:labelling}] \path{PrecubicalSet.Parallel.label_eq}, \path{PrecubicalSet.isSpecial_of_labelling}, in \path{B0096/Cubical/Special.lean}
\item[\cref{prop:covering}] \path{PrecubicalSet.IsLocalIso}, \path{PrecubicalSet.IsLocalIso.germ_unique}, \path{PrecubicalSet.IsLocalIso.exists_germ}, \path{PrecubicalSet.IsLocalIso.exists_lift}, \path{PrecubicalSet.IsLocalIso.germ_eq_iff}, \path{PrecubicalSet.isNonpositivelyCurved_of_isLocalIso}, \path{PrecubicalSet.IsEquivariantFace}, \path{PrecubicalSet.quotient}, \path{PrecubicalSet.quotientMap}, \path{PrecubicalSet.quotient_face_mk}, \path{PrecubicalSet.vertexAt_smul}, \path{PrecubicalSet.smul_eq_self_of_free}, \path{PrecubicalSet.isLocalIso_quotientMap}, \path{PrecubicalSet.isCompact_quotient}, \path{PrecubicalSet.hasDimension_quotient}, \path{freeGroupoid_lift_map_of}, \path{inv_eq_of_eq}, \path{eqToHom_singleObj}, \path{PrecubicalSet.edgeClass}, \path{PrecubicalSet.vertexOf}, \path{PrecubicalSet.pointObj_vertexOf}, \path{PrecubicalSet.vertexOf_pointObj}, \path{PrecubicalSet.IsSimplyConnected}, \path{PrecubicalSet.edgeClass_congr}, \path{PrecubicalSet.hom_induction}, \path{PrecubicalSet.square_eq}, \path{PrecubicalSet.edgePrefunctor}, \path{PrecubicalSet.freeGroupoid_lift_edgeHom}, \path{PrecubicalSet.liftGroupoid}, \path{PrecubicalSet.liftGroupoid_obj}, \path{PrecubicalSet.liftGroupoid_map_edgeClass}, \path{PrecubicalSet.Hom.groupoidMap}, \path{PrecubicalSet.Hom.groupoidMap_obj}, \path{PrecubicalSet.Hom.groupoidMap_edgeClass}, \path{PrecubicalSet.coordinate}, \path{PrecubicalSet.coordinate_smul_out}, \path{PrecubicalSet.mk_smul}, \path{PrecubicalSet.coordinate_eq}, \path{PrecubicalSet.coordinate_smul}, \path{PrecubicalSet.coordinate_out}, \path{PrecubicalSet.edgeElement}, \path{PrecubicalSet.edgeElement_mk}, \path{PrecubicalSet.coveringFunctor}, \path{PrecubicalSet.coveringFunctor_edgeClass}, \path{PrecubicalSet.coveringFunctor_map_groupoidMap_edgeClass}, \path{PrecubicalSet.coveringFunctor_map_groupoidMap}, \path{PrecubicalSet.exists_lift_hom}, \path{PrecubicalSet.coveringHom}, \path{PrecubicalSet.isConnected_quotient}, \path{PrecubicalSet.coveringHom_injective}, \path{PrecubicalSet.coveringHom_surjective}, \path{PrecubicalSet.nonempty_mulEquiv_fundamentalGroup}, \path{PrecubicalSet.Vertex}, \path{PrecubicalSet.vertexObj}, \path{PrecubicalSet.edgeHom}, \path{PrecubicalSet.SquareRel}, \path{PrecubicalSet.pointObj}, \path{PrecubicalSet.FundamentalGroup}, \path{PrecubicalSet.IsConnected}, \path{groupoid_inv_comp_assoc}, \path{groupoid_comp_inv_assoc}, \path{groupoid_inv_eq_of_comp_eq_id}, \path{groupoid_inv_comp}, \path{groupoid_inv_eqToHom}, \path{nonempty_hom_of_surjective}, \path{eqToHom_comp_groupoid_inv}, \path{exists_canonical_path}, in \path{B0096/Cubical/Quotient.lean}, \path{B0096/Cubical/Covering.lean}, \path{B0096/Statements/Main.lean}, \path{B0096/Groupoid/CanonicalPath.lean}
\item[\cref{lem:separation}] \path{finite_setOf_adj}, \path{finite_setOf_faceSmul}, \path{exists_finset_quotientGraphMap_ne_one}, in \path{B0096/Construction/Chains.lean}
\item[\cref{def:tree-set}] \path{treeSet}, in \path{B0096/Construction/Tree.lean}
\item[\cref{lem:R0}] \path{exists_edgeLength_bound}, in \path{B0096/Construction/Tree.lean}
\item[\cref{lem:tree-diameter}] \path{norm_le_of_mem_treeSet}, \path{single_sub_mem_edgeSpan_treeSet}, in \path{B0096/Construction/Tree.lean}
\item[\cref{def:cube-complex}] \path{LabelPrecedes}, \path{LabelPrecedes.irrefl}, \path{cubeGenerator}, \path{IsComplexCube}, \path{eq_of_inr_of_inr}, \path{snd_mul_cond_inl}, \path{snd_mul_cond_inr}, \path{isComplexCube_face}, \path{commute_cubeGenerator}, \path{cubeComplex}, in \path{B0096/Construction/Complex.lean}
\item[\cref{lem:cube-action}] \path{labelSmul}, \path{vertexSmul}, \path{vertexSmul_one}, \path{vertexSmul_mul}, \path{vertexSmul_mul_cubeGenerator}, \path{isComplexCube_smul}, \path{labelSmul_one}, \path{labelSmul_mul}, \path{cubeAction}, \path{cubeAction_smul_val}, \path{isEquivariantFace_cubeComplex}, \path{cubeAction_free}, \path{cube_free}, \path{cubeMulAction}, \path{cube_smul_val}, \path{cube_face_smul}, \path{cubeSmul}, \path{quotientComplex}, \path{quotientComplexMap}, \path{quotientComplexMap_surjective}, \path{quotientComplexMap_eq_iff}, \path{face_cubeSmul}, in \path{B0096/Construction/Complex.lean}, \path{B0096/Construction/Homology.lean}, \path{B0096/Construction/Collapse.lean}, \path{B0096/Construction/Special.lean}
\item[\cref{prop:npc}] \path{labelRank}, \path{strictAnti_labelRank}, \path{list_prod_ofFn_eq_of_eq_one}, \path{list_prod_ofFn_eq_one}, \path{labelRank_lt_of_precedes}, \path{snd_cond_inl}, \path{snd_cond_inr}, \path{snd_list_prod_ofFn}, \path{cubeComplex_label_germ}, \path{cubeComplex_vertexAt}, \path{cubeComplex_germVertex}, \path{cubeComplex_cube_zero_ext}, \path{cubeComplex_germ_ext}, \path{cubeComplex_germ_injective}, \path{cubeComplex_square_germs}, \path{cubeComplex_eq_of_range_germ}, \path{cubeComplex_precedes_of_ne}, \path{cubeComplex_exists_cube}, \path{cubeComplex_flag}, \path{isNonpositivelyCurved_cubeComplex}, in \path{B0096/Construction/Finiteness.lean}, \path{B0096/Construction/Curvature.lean}
\item[\cref{prop:finiteness}] \path{labelRank_le}, \path{isEmpty_cube}, \path{finite_orbits}, \path{nonempty_cube_top}, \path{exists_card_le}, \path{finite_cube_orbits}, in \path{B0096/Construction/Finiteness.lean}, \path{B0096/Construction/Special.lean}, \path{B0096/Construction/Homology.lean}
\item[\cref{cor:quotient}] \path{isNonpositivelyCurved_quotientComplex}, \path{isCompact_quotientComplex}, \path{hasDimension_quotientComplex}, in \path{B0096/Construction/Special.lean}
\item[\cref{prop:pi1}] \path{PrecubicalSet.isConnected_and_isSimplyConnected_of_paths}, \path{mem_of_mem_edgeSpan}, \path{cubeVertex}, \path{vertexPoint}, \path{cubeVertex_eq}, \path{source_eq}, \path{target_eq}, \path{fin_one_lt}, \path{horizontalEdge}, \path{verticalEdge}, \path{horizontalStep}, \path{verticalStep}, \path{squareHV}, \path{squareHH}, \path{horizontalStep_comp_verticalStep}, \path{horizontalStep_comp_horizontalStep}, \path{exists_tree_path}, \path{eqToHom_comp_groupoid_inv_family}, \path{lift_of_eq_mk}, \path{isConnected_and_isSimplyConnected_cubeComplex}, \path{isConnected_quotientComplex}, \path{nonempty_mulEquiv_fundamentalGroup_quotientComplex}, in \path{B0096/Construction/FundamentalGroup.lean}
\item[\cref{prop:special}] \path{edgeDatum}, \path{datumSmul}, \path{datumSmul_one}, \path{datumSmul_mul}, \path{datumOrbit}, \path{datumOrbit_eq_iff}, \path{edgeDatum_cubeSmul}, \path{edgeLabel}, \path{edgeLabel_app}, \path{edgeDatum_face_one}, \path{edgeDatum_face_zero}, \path{edgeDatum_face_false}, \path{inv_mul_mem_treeSet}, \path{eq_of_mem_treeSet}, \path{cubeComplex_edge_eq}, \path{pair_cases}, \path{cubeComplex_exists_square}, \path{edgeLabel_face}, \path{edgeLabel_face_ne}, \path{edgeLabel_injective}, \path{exists_square_quotientComplex}, \path{isSpecial_quotientComplex}, in \path{B0096/Construction/Special.lean}
\item[\cref{prop:lifting}] \path{countable_of_finite_orbits}, \path{exists_residualChain}, in \path{B0096/Construction/Chains.lean}
\item[\cref{def:salvetti}] \path{commute_of_strictAnti}, \path{salvettiComplex}, \path{salvettiComplex_face}, \path{salvetti_face_smul}, \path{isEquivariant_salvetti}, \path{subdivisionGraph_adj_iff}, \path{salvettiSmul}, \path{salvettiSmul_one}, \path{salvettiSmul_mul}, \path{salvettiMulAction}, \path{salvetti_face_smul'}, \path{isEquivariant_salvettiBoundary}, in \path{B0096/Construction/Salvetti.lean}, \path{B0096/Construction/Collapse.lean}
\item[\cref{prop:salvetti-acyclic}] \path{salvetti_exists_boundary}, \path{salvetti_exists_boundary_zero}, \path{map_mem_supported}, \path{eq_of_supported}, \path{mem_supported_mono}, \path{eq_zero_of_mem_supported}, \path{cubicalBoundary_mem_supported}, \path{exists_maximal_mem}, \path{chainSupport}, \path{face_mem_chainSupport}, \path{cubicalBoundary_mem_chainSupport}, \path{IsAcyclicOn}, \path{strictAnti_cons}, \path{prependCube}, \path{belowSet}, \path{prepend}, \path{prepend_single}, \path{rightMulCube}, \path{rightMulCube_one}, \path{shiftFace}, \path{shiftFace_single}, \path{face_zero_prependCube}, \path{face_succ_prependCube}, \path{cubicalBoundary_prepend}, \path{startSet}, \path{prependCube_face_zero}, \path{face_zero_lt}, \path{prepend_mapDomain}, \path{mapDomain_prepend}, \path{prepend_mem_startSet}, \path{prepend_mem_chainSupport}, \path{shiftFace_mem_chainSupport}, \path{isAcyclicOn_step}, \path{actionMap_one'}, \path{vertexCube}, \path{vertexCube_injective}, \path{edgeCube}, \path{edgeCube_eq}, \path{smul_edgeCube}, \path{face_edgeCube}, \path{cubicalBoundary_edgeCube}, \path{strictAnti_pair}, \path{squareCube}, \path{cubicalBoundary_squareCube}, \path{wordMap}, \path{wordMap_of}, \path{wordMap_mem_range}, \path{exists_wordMap_eq}, \path{wordMap_eq_one_iff}, \path{edgeMap}, \path{vertexMap}, \path{edgeMap_single}, \path{cubicalBoundary_edgeMap}, \path{edgeMap_leftTranslation}, \path{fullSupport}, \path{actionMap_mem_fullSupport}, \path{boundarySpace}, \path{actionMap_mem_boundarySpace}, \path{foxSubgroup}, \path{relator_mem_foxSubgroup}, \path{exists_boundary_of_fullSupport}, \path{actionMap_mem_chainSupport}, \path{cond_mem_range}, \path{isAcyclicOn_of_fullSupport}, \path{isAcyclicOn_finset}, \path{vertexCube_eq}, in \path{B0096/Construction/Salvetti.lean}
\item[\cref{prop:twisting}] \path{faceBoundary}, \path{faceBoundary_single}, \path{sum_sum_face}, \path{faceBoundary_comp}, \path{prod_ofFn_eq_mul}, \path{comp_prod_ofFn}, \path{shiftCube}, \path{shiftCube_comm}, \path{face_false_shiftCube}, \path{face_false_shiftCube_self}, \path{shiftMap}, \path{faceMap}, \path{twistMap}, \path{commute_shiftMap}, \path{faceMap_comp_shiftMap}, \path{cubicalBoundary_eq_sum}, \path{faceBoundary_eq_sum}, \path{twistMap_comp_cubicalBoundary}, in \path{B0096/Construction/Twisting.lean}
\item[\cref{def:collapse}] \path{getLeft_eq_of_eq_inl}, \path{IsHorizontal}, \path{strictAnti_getLeft}, \path{toSalvetti}, \path{collapse}, \path{collapse_single_of_isHorizontal}, \path{collapse_single_of_not_isHorizontal}, \path{faceCoordinate}, \path{faceRepresentative}, \path{faceSmul_faceCoordinate}, \path{faceVertex}, \path{faceVertex_mem}, \path{baseVertex}, \path{baseVertex_mem}, \path{basePoint}, \path{basePoint_mem}, \path{chainBase}, \path{chainBase_mem}, \path{liftCube}, \path{isHorizontal_liftCube}, \path{toSalvetti_liftCube}, \path{liftMap}, in \path{B0096/Construction/Collapse.lean}
\item[\cref{lem:collapse}] \path{isHorizontal_face}, \path{toSalvetti_face}, \path{exists_eq_inr_of_not_isHorizontal}, \path{isHorizontal_of_inr}, \path{not_isHorizontal_face}, \path{toSalvetti_face_inr}, \path{collapse_comp_cubicalBoundary}, \path{collapse_liftMap}, \path{collapse_surjective}, \path{faceRepresentative_faceSmul}, \path{faceCoordinate_faceSmul}, \path{baseVertex_faceSmul}, \path{basePoint_faceSmul}, \path{chainBase_faceSmul}, \path{isEquivariant_cubeBoundary}, \path{isHorizontal_smul}, \path{toSalvetti_smul}, \path{isEquivariant_collapse}, \path{liftCube_smul}, \path{isEquivariant_liftMap}, \path{liftCube_injective}, in \path{B0096/Construction/Collapse.lean}, \path{B0096/Construction/Homology.lean}
\item[\cref{prop:cube-acyclic}] \path{IsTreeVertex}, \path{IsTreeEdge}, \path{horizontalCube}, \path{verticalLabels}, \path{verticalLabels_last}, \path{verticalLabels_castSucc}, \path{verticalCube}, \path{isHorizontal_horizontalCube}, \path{verticalCube_last}, \path{not_isHorizontal_verticalCube}, \path{isTreeVertex_fst}, \path{isTreeVertex_snd}, \path{isTreeVertex_end}, \path{face_last_verticalCube}, \path{not_isHorizontal_face_verticalCube}, \path{horizontalProjection}, \path{horizontalProjection_single_of_isHorizontal}, \path{horizontalProjection_single_of_not_isHorizontal}, \path{vertexLift}, \path{edgeLift}, \path{vertexLift_single}, \path{edgeLift_single}, \path{edgeLift_single_of_not}, \path{horizontalProjection_boundary_verticalCube}, \path{horizontalProjection_boundary_edgeLift}, \path{collapse_edgeLift}, \path{verticalMap}, \path{verticalMap_horizontalCube}, \path{verticalMap_single_of_not_isHorizontal}, \path{eq_horizontalCube}, \path{exists_eq_verticalCube}, \path{isTreeVertex_chainBase}, \path{liftCube_toSalvetti}, \path{neg_one_pow_smul_smul}, \path{foxDerivative_sub_mem}, \path{horizontalProjection_boundary_verticalMap}, \path{verticalMap_horizontalProjection_boundary}, \path{collapse_verticalMap}, \path{horizontalProjection_zero}, \path{isExactOnKernelAt_collapse}, \path{cube_exists_boundary}, \path{augmentation_collapse}, \path{cube_exists_boundary_zero}, in \path{B0096/Construction/Acyclicity.lean}
\item[\cref{lem:salvetti-free}] \path{salvetti_free}, \path{chain_free_zero}, \path{chainOfCube}, \path{card_salvetti_orbits_one}, \path{finite_salvetti_orbits_zero}, \path{finite_salvetti_orbits}, in \path{B0096/Construction/Limit.lean}, \path{B0096/Construction/Homology.lean}
\item[\cref{prop:orbit-decomposition}] \path{chainSubgroup}, \path{pairCube}, \path{smul_pairCube}, \path{conj_inr_mem}, \path{mk_pairCube_smul}, \path{eq_of_smul_vertexCube}, \path{inducedMap}, \path{inducedMap_bijective}, \path{inducedEquiv}, \path{inducedEquiv_face}, \path{inducedLinearEquiv}, \path{inducedLinearEquiv_single}, \path{chainMulAction}, \path{finite_succ_orbits}, \path{isEquivariant_chainBoundary}, \path{inducedLinearEquiv_boundary}, \path{betti_faceBoundary_descend}, \path{isEquivariant_faceBoundary}, in \path{B0096/Construction/Induction.lean}, \path{B0096/Construction/Formula.lean}, \path{B0096/Construction/Comparison.lean}
\item[\cref{lem:normalisation}] \path{card_vertex_orbits_mul_index_eq}, \path{finite_chain_orbits}, in \path{P0037/Corollaries.lean}, \path{B0096/Construction/Limit.lean}
\item[\cref{prop:twist-kernel}] \path{isEquivariant_shiftMap}, \path{isEquivariant_twistMap}, \path{finrank_ker_descend_twistMap_le}, \path{finrank_ker_lmapDomain_sub_one_le}, \path{finrank_ker_list_prod_le}, \path{isEquivariant_list_prod}, \path{descend_list_prod}, \path{isEquivariant_sub_one}, \path{descend_sub_one}, \path{shiftCube_smul}, \path{shiftPerm}, \path{shiftPerm_pow}, \path{orbitShift}, \path{orbitShift_mk}, \path{orbitShift_pow_mk}, \path{descend_shiftMap}, \path{inl_pow_mem}, in \path{B0096/Construction/Comparison.lean}
\item[\cref{prop:subgroup-homology}] \path{strictAnti_faceSmul}, \path{isTreeVertex_smul}, \path{isTreeEdge_smul_iff}, \path{smul_horizontalCube}, \path{smul_verticalCube}, \path{edgeLift_leftTranslation}, \path{isEquivariant_horizontalProjection}, \path{isEquivariant_verticalMap}, \path{baseCube}, \path{groupBetti_eq_betti}, \path{isExactOnKernelAt_descend}, \path{betti_descend_collapse}, in \path{B0096/Construction/Homology.lean}
\item[\cref{thm:growth}] \path{abs_groupBetti_sub_le_max}, \path{tendsto_groupBetti_sub}, in \path{P0037/Constants.lean}, \path{B0096/Construction/Limit.lean}
\item[\cref{def:nullity}] \path{inducedMap}, \path{nullity}, \path{normalizedNullity}, in \path{Lueck/Definitions/Approximation.lean}
\item[\cref{def:lueck-chains}] \path{ResidualChain}, \path{HasLimit}, \path{HasPowerIndex}, \path{ResidualChain.IsPChain}, in \path{Lueck/Definitions/Approximation.lean}
\item[\cref{def:counterexample}] \path{IsCounterexample}, in \path{Lueck/Theorem.lean}
\item[\cref{thm:matrix}] \path{exists_realisation}, in \path{B0096/Realisation/Quotient.lean}
\item[\cref{thm:lueck}] \path{Setting.ofPrime}, \path{Setting.exists_counterexample}, \path{IsCounterexample}, in \path{Lueck/Theorem.lean}
\item[\cref{lem:lueck-monotone}] \path{normalizedNullity_nonneg}, \path{nullity_mono}, \path{index_cast_pos}, \path{exists_fixed_ne_zero}, \path{finrank_le_card_mul_finrank_invariants}, \path{translate}, \path{nullity_le_relIndex_mul}, \path{normalizedNullity_le}, \path{normalizedNullity_le_of_hasPowerIndex}, \path{card_map_mk'}, \path{HasPowerIndex.finiteIndex}, \path{HasPowerIndex.iff_pow_mem}, \path{HasPowerIndex.pow_mem}, \path{HasPowerIndex.comap}, \path{HasPowerIndex.inf}, \path{ResidualChain.eventually_eq_one}, in \path{Lueck/Nullity/Basic.lean}, \path{Lueck/Background/PGroups.lean}, \path{Lueck/Nullity/Monotone.lean}, \path{Lueck/Nullity/Chains.lean}
\end{itemize}
\end{small}

%% file: refs.bib
@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{ClareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, batch B0096 at commit ae1c4ba1},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{li2026math,
  author    = {Yifeng Li},
  title     = {{yifen9/math}},
  howpublished = {GitHub repository},
  year      = {2026},
  url       = {https://github.com/yifen9/math}
}

@article{HaglundWise2008,
  author       = {Haglund, Fr{\'e}d{\'e}ric and Wise, Daniel T.},
  title        = {Special cube complexes},
  journaltitle = {Geometric and Functional Analysis},
  volume       = {17},
  number       = {5},
  pages        = {1551--1620},
  date         = {2008},
  doi          = {10.1007/s00039-007-0629-4}
}

@article{AvramidiOkunSchreve2021,
  author       = {Avramidi, Grigori and Okun, Boris and Schreve, Kevin},
  title        = {Mod $p$ and torsion homology growth in nonpositive curvature},
  journaltitle = {Inventiones Mathematicae},
  volume       = {226},
  number       = {3},
  pages        = {711--723},
  date         = {2021},
  doi          = {10.1007/s00222-021-01057-x},
  eprint       = {2003.01020v3},
  eprinttype   = {arXiv},
  eprintclass  = {math.GR}
}

@article{AvramidiOkunSchreve2024,
  author       = {Avramidi, Grigori and Okun, Boris and Schreve, Kevin},
  title        = {Homology growth, hyperbolization, and fibering},
  journaltitle = {Geometric and Functional Analysis},
  volume       = {34},
  number       = {2},
  pages        = {303--376},
  date         = {2024},
  doi          = {10.1007/s00039-024-00667-w},
  eprint       = {2301.06112v2},
  eprinttype   = {arXiv},
  eprintclass  = {math.GT}
}

@article{FisherHughesLeary2024,
  author       = {Fisher, Sam P. and Hughes, Sam and Leary, Ian J.},
  title        = {Homological growth of {A}rtin kernels in positive characteristic},
  journaltitle = {Mathematische Annalen},
  volume       = {389},
  number       = {1},
  pages        = {819--843},
  date         = {2024},
  doi          = {10.1007/s00208-023-02663-1},
  eprint       = {2212.03187v2},
  eprinttype   = {arXiv},
  eprintclass  = {math.GR}
}

@incollection{KirsteinKremerLueck2025,
  author       = {Kirstein, Dominik and Kremer, Christian and L{\"u}ck, Wolfgang},
  title        = {Some problems and conjectures about {$L^2$}-invariants},
  booktitle    = {Geometry and Topology of Aspherical Manifolds},
  series       = {Contemporary Mathematics},
  volume       = {816},
  publisher    = {American Mathematical Society},
  location     = {Providence, RI},
  pages        = {3--43},
  date         = {2025},
  doi          = {10.1090/conm/816/16349},
  eprint       = {2311.17830v1},
  eprinttype   = {arXiv},
  eprintclass  = {math.AT}
}

@online{AvramidiLueck2026,
  author       = {Avramidi, Grigori and L{\"u}ck, Wolfgang},
  title        = {{$L^2$}-{B}etti numbers in prime characteristic and a conjecture of {W}ise},
  date         = {2026},
  eprint       = {2602.04655v2},
  eprinttype   = {arXiv},
  eprintclass  = {math.AT}
}

@misc{Claude2026,
  author       = {{Claude}},
  title        = {L{\"u}ck Approximation Fails in Positive Characteristic},
  howpublished = {Note 000195 of the GitHub repository \href{https://github.com/anthropics/crypto-notes/tree/a9d52cd52f439085d5bcb306a8c318cd258878e9/notes/000195-lueck-approximation-fails}{anthropics/crypto-notes} at commit a9d52cd52f43},
  date         = {2026-12-22}
}

@misc{Li2026Kazhdan,
  author       = {Li, Yifeng},
  title        = {Chain-dependent mod~$p$ ranks in {K}azhdan groups},
  howpublished = {Zenodo},
  date         = {2026},
  doi          = {10.5281/zenodo.25616210}
}

@article{KrophollerMartino2016,
  author       = {Kropholler, Peter H. and Martino, Armando},
  title        = {Graph-wreath products and finiteness conditions},
  journaltitle = {Journal of Pure and Applied Algebra},
  volume       = {220},
  number       = {1},
  pages        = {422--434},
  date         = {2016},
  doi          = {10.1016/j.jpaa.2015.07.001},
  eprint       = {1407.0302v5},
  eprinttype   = {arXiv},
  eprintclass  = {math.GR}
}

@article{OkunSchreve2024,
  author       = {Okun, Boris and Schreve, Kevin},
  title        = {Torsion invariants of complexes of groups},
  journaltitle = {Duke Mathematical Journal},
  volume       = {173},
  number       = {2},
  pages        = {391--418},
  date         = {2024},
  doi          = {10.1215/00127094-2023-0024},
  eprint       = {2108.08892v2},
  eprinttype   = {arXiv}
}

@article{PapadimaSuciu2009,
  author       = {Papadima, Stefan and Suciu, Alexander I.},
  title        = {Toric complexes and {A}rtin kernels},
  journaltitle = {Advances in Mathematics},
  volume       = {220},
  number       = {2},
  pages        = {441--477},
  date         = {2009},
  doi          = {10.1016/j.aim.2008.09.008},
  eprint       = {0801.3626},
  eprinttype   = {arXiv}
}

@article{Toinet2013,
  author       = {Toinet, Emmanuel},
  title        = {Conjugacy $p$-separability of right-angled {A}rtin groups and applications},
  journaltitle = {Groups, Geometry, and Dynamics},
  volume       = {7},
  number       = {3},
  pages        = {751--790},
  date         = {2013},
  doi          = {10.4171/ggd/205},
  eprint       = {1009.3859},
  eprinttype   = {arXiv}
}

@article{BLLS2014,
  author       = {Bergeron, Nicolas and Linnell, Peter and L{\"u}ck, Wolfgang and Sauer, Roman},
  title        = {On the growth of {B}etti numbers in $p$-adic analytic towers},
  journaltitle = {Groups, Geometry, and Dynamics},
  volume       = {8},
  number       = {2},
  pages        = {311--329},
  date         = {2014},
  doi          = {10.4171/GGD/227},
  eprint       = {1204.3298},
  eprinttype   = {arXiv}
}

@article{ErshovLueck2014,
  author       = {Ershov, Mikhail and L{\"u}ck, Wolfgang},
  title        = {The first {$L^2$}-{B}etti number and approximation in arbitrary characteristic},
  journaltitle = {Documenta Mathematica},
  volume       = {19},
  pages        = {313--331},
  date         = {2014},
  doi          = {10.4171/dm/448},
  eprint       = {1206.0474},
  eprinttype   = {arXiv}
}

@online{Kionke2017,
  author       = {Kionke, Steffen},
  title        = {The growth of {B}etti numbers and approximation theorems},
  date         = {2017},
  eprint       = {1709.00769},
  eprinttype   = {arXiv}
}
